\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{booktabs,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Nonuniqueness of site percolation on nonamenable quasi-transitive graphs},pdfauthor={Yan Ru Pei},pdfkeywords={site percolation, nonuniqueness, nonamenable graphs, quasi-transitive graphs, Benjamini--Schramm conjecture, operator norm}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}

\newcommand{\cD}{\mathcal D}

\newcommand{\cN}{\mathcal N}

\newcommand{\cW}{\mathcal W}
\newcommand{\lr}{\leftrightarrow}
\newcommand{\nlr}{\mathrel{\not\leftrightarrow}}

\newcommand{\ptwo}{p_{2\to2}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Nb}{\mathrm{Nb}}
\newcommand{\Adj}{\mathrm{Adj}}
\newcommand{\piv}{\mathrm{piv}}
\newcommand{\dpiv}{\operatorname{diam}_{\mathrm{piv}}}
\newcommand{\rpiv}{\operatorname{rad}_{\mathrm{piv}}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Hang}{\operatorname{Hang}}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\tn}[1]{\textup{TN(#1)}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Stab}{Stab}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\setlist{itemsep=1pt,topsep=3pt}

\title{Nonuniqueness of site percolation\\on nonamenable quasi-transitive graphs}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
Benjamini and Schramm conjectured in 1996 that site percolation on every nonamenable quasi-transitive
graph has $p_c<p_u$. We prove this in Hutchcroft's operator form: for Bernoulli site percolation on
every connected, locally finite, nonamenable quasi-transitive graph, the critical two-point operator is
bounded on $\ell^2$, $p_c<p_{2\to2}\le p_u$, and in the standard monotone coupling infinitely many
infinite clusters coexist at every parameter of a nondegenerate interval. Since bond percolation is site
percolation on the line graph, this contains OpenAI's recent bond theorem. For unimodular automorphism
groups we adapt OpenAI's proof: cut vertices replace bridges, a pruning lemma handles retained contact
vertices, a rejection step controls the junctions created by opening a vertex, and pivotal corridors
become induced paths. For nonunimodular groups we extend Tran and Nguyen's site argument from
vertex-transitive to quasi-transitive graphs.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The site form of the Benjamini--Schramm conjecture}

Let $G=(V,E)$ be an infinite, connected, locally finite graph. In \emph{Bernoulli site percolation}
with parameter $p\in[0,1]$, each vertex is \emph{open} independently with probability $p$ and
\emph{closed} otherwise; $\Pp_p$ denotes the law. The open cluster $C_x$ of a vertex $x$ is the set
of vertices joined to $x$ by a path all of whose vertices, endpoints included, are open; in particular
$C_x=\varnothing$ when $x$ is closed. Write $x\lr y$ when $y\in C_x$, and let $N_\infty$ be the
number of infinite open clusters. The two thresholds of the phase diagram are
\[
p_c(G)=\inf\{p\in[0,1]:\Pp_p(N_\infty\ge1)>0\},\qquad
p_u(G)=\inf\{p\in[0,1]:\Pp_p(N_\infty=1)=1\}.
\]
The graph is \emph{quasi-transitive} if $\Aut(G)$ has finitely many orbits on $V$, and then its
degrees are bounded; $d$ denotes the maximal degree. For finite nonempty $A\subset V$ let
$\partial A=\{v\in V\setminus A:v\sim a\text{ for some }a\in A\}$ be the outer vertex boundary, and put
\[
h_V(G)=\inf_{0<|A|<\infty}\frac{|\partial A|}{|A|}.
\]
The graph is \emph{nonamenable} if $h_V(G)>0$; for bounded degree this is equivalent to positivity of
the edge isoperimetric constant.

Benjamini and Schramm's paper on percolation beyond $\Z^d$ is written for site percolation:
``Throughout the paper, site percolation is discussed. Except when dealing with planar graphs, the
results and questions remain equally valid, with only minor modifications, for bond percolation''
\cite[p.~72]{BS96}. Their Cheeger constant is $h_V$, defined with the vertex boundary
\cite[p.~73]{BS96}, and their nonuniqueness conjecture reads
\begin{quote}
``Conjecture 6 Assume that the almost transitive graph $G$ has positive Cheeger constant. Then
$p_c(G)<p_u(G)$.'' \cite[p.~76]{BS96}
\end{quote}
where almost transitive means quasi-transitive \cite[p.~72]{BS96}. On amenable quasi-transitive
graphs the infinite cluster is unique whenever it exists, by the argument of Burton and
Keane~\cite{BK89}, as noted in~\cite[p.~76]{BS96}, so $p_c=p_u$ there; the conjecture asserts that
nonamenability alone produces a nonuniqueness phase.

We study the stronger operator form of Hutchcroft~\cite[Proposition~2.3 and Conjecture~6.1]{Hut19}. Let
$T_p(x,y)=\Pp_p(x\lr y)$ be the two-point kernel; for site percolation $T_p(x,x)=p$. Equip $V$ with
counting measure, let $T_p$ act on finitely supported functions by $(T_pf)(x)=\sum_yT_p(x,y)f(y)$,
and put
\[
\ptwo(G)=\sup\{p\in[0,1]:T_p\text{ extends to a bounded operator on }\ell^2(V)\}.
\]
For bond percolation the conjecture, together with the strict operator gap $p_c<\ptwo$, was recently
proved on every nonamenable quasi-transitive graph in a manuscript released by
OpenAI~\cite{OAINU}. That theorem does not give the site form.
The site form is the more general one: bond percolation on a graph $H$ is site percolation on its line
graph, which is quasi-transitive and nonamenable when $H$ is (Appendix~\ref{app:bond}), so a site
theorem implies the corresponding bond theorem; no reduction in the other direction is available.

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $G$ be an infinite, connected, locally finite, quasi-transitive graph with $h_V(G)>0$. For
Bernoulli site percolation on $G$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $\sup_{0\le p<p_c}\norm{T_p}_{2\to2}=\norm{T_{p_c}}_{2\to2}<\infty$;
\item $p_c(G)<\ptwo(G)\le p_u(G)$;
\item there are $p_c<p_1<p_2<1$ such that, in the coupling by independent uniform vertex labels,
almost surely there are infinitely many infinite clusters simultaneously for every $p\in[p_1,p_2]$.
\end{enumerate}
\end{theorem}

Loops and multiple edges are allowed: site percolation depends only on adjacency
(Section~\ref{sec:conventions}). In the coupling of~(3), each vertex $v$ carries an independent
uniform label $U_v\in[0,1]$, and $v$ is open at parameter $p$ when $U_v\le p$.

\begin{corollary}\label{cor:bond}
Let $G$ be an infinite, connected, locally finite, quasi-transitive graph with $h_V(G)>0$. Then the
conclusions \textup{(1)--(3)} of Theorem~\ref{thm:main} hold for Bernoulli bond percolation on $G$,
with uniform labels on the edges in~\textup{(3)}. That is, Theorem~\ref{thm:main} contains the bond
theorem~\cite[Theorem~1.1]{OAINU}.
\end{corollary}

Corollary~\ref{cor:bond} follows from Theorem~\ref{thm:main} applied to the line graph $L(G)$. With $d$
the maximal number of edges at a vertex of $G$, the graph $L(G)$ is quasi-transitive with $h_V(L(G))\ge
h_V(G)/d$; the open site clusters of $L(G)$ are the edge sets of the bond clusters of $G$ with at
least one edge; and, with the vertex--edge incidence
kernel $B$, $T^{\mathrm{bond}}_p\le I+B\,T^{\mathrm{site},L(G)}_pB^*$ entrywise and
$\norm B^2\le2d$. The proof is in Appendix~\ref{app:bond}.

\subsection{Relation to earlier work}\label{sec:earlier}

\paragraph{Site percolation.} The site inequality $p_c<p_u$ was known under hypotheses beyond
nonamenability. Benjamini and Schramm proved $0<p_c<p_u<1$ for site and bond percolation on
one-ended nonamenable transitive planar graphs~\cite[Theorem~1.1]{BS01}, after Lalley's work on site
percolation on Fuchsian groups~\cite{Lal98}. Schonmann's theorem~\cite{Sch01} gives
$p_c^{\mathrm{site}}<p_u^{\mathrm{site}}$ on transitive graphs of degree $d$ with
$h_V(G)/d\ge1/\sqrt2$~\cite[Corollary~7.39(ii)]{LP16}; the vertex-isoperimetric constant $\Phi_V$
of~\cite[p.~180]{LP16}, with unit weights, is $h_V$. Czajkowski proved a
nonuniqueness phase for bond and site percolation on reflection groups of some polyhedra in
$\mathbb H^3$~\cite{Cza13}. Li proved site nonuniqueness for properly embedded planar graphs of minimum
degree at least seven~\cite{Li23} and under an end-structure hypothesis for planar graphs~\cite{Li26}.
For vertex-transitive graphs with nonunimodular automorphism group, Tran and Nguyen proved the site
tilted-threshold separation $p_c<p_c(\lambda)$~\cite[Proposition~5.5]{TN26}, where $p_c(\lambda)$ is the
supremum of the parameters at which the tilted susceptibility $\sum_xT_p(u,x)\Delta(u,x)^\lambda$, with
$\Delta$ the modular function, is bounded in $u$ (Section~\ref{sec:assembly}). Together with Hutchcroft's operator
argument this gives the conclusions (1)--(2) of Theorem~\ref{thm:main} for those graphs
(Proposition~\ref{prop:vt}). We are not aware of an earlier statement of $p_c<p_u$ for site percolation
on all nonamenable quasi-transitive graphs.

\paragraph{The bond theorem.} The unimodular case of Theorem~\ref{thm:main} follows the architecture
of~\cite{OAINU}, described in Section~\ref{sec:ideas}. Every result whose proof changes for sites is
stated here and each changed step is proved; steps that carry over are cited by their number
in~\cite{OAINU}, and Appendix~\ref{app:table} lists the correspondence. In the nonunimodular
case,~\cite{OAINU} uses Hutchcroft's bond theorem $p_c<p_{q\to q}$~\cite[Theorem~2.9]{Hut19}, where
$p_{q\to q}$ is the $\ell^q$ analogue of $\ptwo$; it rests on the bond tilted-susceptibility theory
of~\cite{HutNU}. For sites we replace it by a quasi-transitive form of Tran and Nguyen's site
argument~\cite[Section~5]{TN26}.

\paragraph{Known components.} Three of the conclusions are known or routine.
The inequality $\ptwo\le p_u$ holds because uniqueness forces $T_p(x,y)\ge\theta^2$ by Harris's
inequality~\cite[Lemma~2.4]{OAINU}, \cite[p.~269]{LP16}, \cite[Proposition~1.3]{Li23}. The coupled
interval is a consequence of the simultaneous phase theorem of H\"aggstr\"om, Peres and
Schonmann~\cite[Theorem~1.3]{HPS99}, whose results are stated for bond percolation with the remark
``All our results and proofs may be adapted to site percolation as well''~\cite[Section~1]{HPS99};
we include the direct proof of~\cite[Proposition~9.3]{OAINU} for sites
(Proposition~\ref{prop:coupled}). The supremum identity in~(1) is monotone convergence. Critical
finiteness, the absence of an infinite cluster at $p_c$, is the site theorem of the companion
paper~\cite[Theorem~1.1(2)]{Pei26b}, whose nonunimodular part~\cite[Theorem~1.2]{Pei26b} is also
used in the nonunimodular case (Appendix~\ref{app:b8}).

\paragraph{Unrefereed inputs.} The nonunimodular case of Theorem~\ref{thm:main} depends on Tran and
Nguyen's arXiv preprint~\cite{TN26}, posted in September 2026 and not refereed. We reuse the arguments
of its Section~5, change the steps listed in Appendix~\ref{app:b8} and prove each replacement, and use
the other steps as written. The unimodular case does not use~\cite{TN26}. Both cases use~\cite{OAINU},
which is also unrefereed, and the companion paper~\cite{Pei26b}, also a preprint.

\subsection{Ideas of the proof}\label{sec:ideas}

The theorem reduces to bounding $T_{p_c}$: sprinkling then gives $p_c<\ptwo$, and the remaining
conclusions follow from the known components above (Section~\ref{sec:assembly}). After the passage to
the underlying simple graph, we split according to whether $\Aut(G)$ is unimodular.

\paragraph{The unimodular case: the architecture of~\cite{OAINU}.} We first describe the bond argument in
its own terms. Fix a cap $M$; the open cluster of a vertex $x$ is \emph{capped} if it has at most $M$
vertices. In a connected piece of a cluster, the \emph{pivotal distance} between two vertices is the
number of bridges separating them, and a capped cluster is \emph{good} if, whenever a set of its vertices
is deleted, every remaining piece has pivotal diameter at most $KM^\tau$, where $K$ is the number of open
edges from the piece to the deleted set and $\tau$ is slightly larger than $1/2$. A \emph{local endpoint map}
is a randomized rule that reads the configuration near $x$ and either fails or outputs a vertex $y$ of
the capped good cluster of $x$ in a fixed orbit; it is measured by its success probability $u$ and by
the norm $r$ of its \emph{endpoint kernel} $K(x,y)=\Pp(\text{output }y\mid\text{success at }x)$. Suppose
that the critical moment $\E_{p_c}|C_o|^\alpha$ at a vertex $o$, averaged over the finitely many vertex
types, is infinite for some $0<\alpha<1/2$. Then an \emph{amplification} combines $k$ independent copies
of a map into a new one. A chain of $k$ old steps runs from a vertex $z$ into the cluster $A$ of the root
$x$, and the \emph{switching} splices the chain into $A$ step by step: each step takes the piece of its
own cluster, in its own independent configuration, that hangs off the current root set, and joins it to
that set through a contact edge, the \emph{seam}, by exchanging the bits of the two configurations on a
mask. The \emph{inverse} of the switching locates the seams among the separating bridges of the output
cluster by a code of gaps, which goodness keeps short, and undoes the exchanges; a second-moment bound
undoes two inverses at once. Iterating the amplification produces maps whose endpoint kernels become
dispersive much faster than their success probability decays or their cap grows. Run just below $p_c$
in a \emph{deleted domain}, the complement of an independent cluster, such a map contradicts the
divergent moment. The resulting fractional moments give an almost linear susceptibility bound and a
subpower bound for the triangle trace, and a deformation of $T_p$, which penalizes connections forced
through a \emph{corridor} of pivotal edges, the loop erasure of a random-walk path, shows that $T_p$ cannot blow up at
$p_c$.

\paragraph{What changes for sites.} Each bond-specific object changes for sites, and five changes carry
new ideas.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \emph{Cut vertices in place of bridges.} For sites an open edge cannot be closed independently of
its endpoints, so the separating objects are the cut vertices of a piece, its pivotal sites, and
pivotal distance counts separating cut vertices. Its triangle inequality carries an extra $+1$, which
costs only constants (Section~\ref{sec:goodness}).

\item \emph{Pruning a retained contact.} To prove goodness,~\cite{OAINU} closes all but one contact
edge of a bad piece $B$, so that $B$ hangs from the rest of the cluster by a single edge and the
pivotal distances inside $B$ persist in the modified cluster. For sites the retained object is a contact vertex $a$, which
may have several neighbours in $B$; if $B$ is a path and $a$ is adjacent to both ends, $B\cup\{a\}$ is
a cycle with no cut vertices at all. We also close all but one neighbour $b^*$ of $a$ in $B$, and a
Voronoi-cell argument chooses $b^*$ so that the pivotal distance drops by at most a factor $2d$
(Lemma~\ref{lem:pruning}).

\item \emph{Junction rejection.} For bonds, opening a contact edge joins exactly two clusters. For
sites the seam is a closed vertex on the boundary of the root set, and opening it attaches every open
component adjacent to it, up to $d-1$ foreign branches. We reject the splice unless every neighbour of
the seam outside the closed neighbourhoods of the current root set and of the inserted piece is closed
(Section~\ref{sec:switching}). These rejection bits have not been read before, so each step costs at
most a factor $(1-p_c)^{d-1}$; this cost is linear in the number of steps in the exponent and is
absorbed by the amplification, while the inverse of the switching stays unambiguous.

\item \emph{Joint restoration in the second moment.} The second-moment bound of~\cite{OAINU} undoes two
switchings whose inserted pieces are far apart, and uses that removing both inserted parts, the sets
hanging at the two first seams, leaves a connected set containing the root. For bonds the two first
seams are bridges, and this holds. For sites they are cut vertices, which can lie on one cycle through
the root, and removing both hanging sets can disconnect the root's set. We record the two seams and
their neighbourhoods in the remaining set, at a polynomial cost, and replay the switching from a
possibly disconnected set (Lemma~\ref{lem:second-moment}). The root cluster of the remaining set can then
be much smaller than that set, so a lower size window used in~\cite{OAINU} is lost; a second-moment bound at the
scales selected in Lemma~\ref{lem:scales} replaces it.

\item \emph{Induced corridors.} The deformation penalizes connections for which every vertex of a
prescribed corridor is pivotal. For sites a corridor must be an induced path with closed blockers
around it, since a chord or an open neighbour would bypass its pivotal vertices. We take the greedy
shortcut of the loop erasure of the random-walk path, which is induced, and its interior is entered and
left only through its two endpoints (Lemma~\ref{lem:isolation}). When a connection through a corridor is
split into two legs at the corridor, the corridors whose interior meets the first one or its endpoints
form a new class, of bounded total weight (Lemma~\ref{lem:legs}).
\end{enumerate}

The other changes are local: in the site Russo identity in operator norm, the derivative of $T_p$ is a
sum over closed pivotal sites, which splits into a contact kernel $|\partial C_x\cap\partial C_y|$ and a
remainder bounded by $(1-p)I+\Adj\,T_p+T_p\Adj$ (Lemma~\ref{lem:russo}); deleted domains become
$V\setminus\Nb[A]$ with $\Nb[A]=A\cup\partial A$; and several constants depend on the degree.

\paragraph{The nonunimodular case.} Hutchcroft's operator argument bounds $\norm{T_p}$ by the tilted
susceptibility $\sup_u\sum_xT_p(u,x)\Delta(u,x)^{1/2}$; the argument is model-free
(Section~\ref{sec:cocycle-main}). It therefore suffices to show that the site tilted susceptibility is
finite slightly above $p_c$. Tran and Nguyen proved this for vertex-transitive
graphs~\cite[Proposition~5.5]{TN26}. Their argument uses transitivity in many places: neighbours one
layer up or down in height, where the height of $z$ relative to $v$ is $\log\Delta(v,z)$; constants
uniform in the root; and transports at a fixed root. On a quasi-transitive graph such neighbours need
not exist, for instance at pendant vertices, and lower bounds uniform in the root fail at
\emph{plateau} vertices, whose neighbours all have the same height. We replace these uses by monotone
paths with length bounds, connectors that end in a prescribed orbit, a tilted mass transport averaged
over a random root, comparisons between orbits, and a transfer of peak estimates to a \emph{sloped}
vertex (Section~\ref{sec:b8-devices}). The decisive step is the quasi-transitive form of the surgery
inequality~\cite[(5.76)]{TN26}, the site analogue of~\cite[Lemma~6.4]{HutNU}, which we apply at a sloped
vertex (Proposition~\ref{prop:DT}).

\subsection{Organization}

Section~\ref{sec:prelim} fixes conventions and states the site tools, whose proofs are in
Appendix~\ref{app:tools}. Section~\ref{sec:assembly} proves Theorem~\ref{thm:main} from two case
theorems, Theorem~\ref{thm:unimod} (unimodular) and Theorem~\ref{thm:b8} (nonunimodular); the proof of
Corollary~\ref{cor:bond} is in Appendix~\ref{app:bond}. Sections~\ref{sec:goodness}--\ref{sec:critical}
prove Theorem~\ref{thm:unimod}: good critical clusters with the pruning lemma, the amplification with
junction rejection and joint restoration in the second moment, and the critical bound with induced
corridors. The routine site adaptations of~\cite{OAINU} used there are proved in
Appendices~\ref{app:goodness}, \ref{app:amplification} and~\ref{app:critical}.
Section~\ref{sec:nonunimod} proves Theorem~\ref{thm:b8}; the vertex-transitive deduction is in
Appendix~\ref{app:cocycle}, and the proofs of the devices and the change list against~\cite[Section~5]{TN26}
are in Appendix~\ref{app:b8}. Appendix~\ref{app:table} lists the correspondence with the numbered
statements of~\cite{OAINU}. Section~\ref{sec:discussion} records where the hypotheses enter.

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}\label{sec:conventions}

\paragraph{Reduction to a simple graph.} Site percolation on a graph with loops or multiple edges is
site percolation on its underlying simple graph $G_s$, which has the same vertex set and in which
$x\sim y$ if and only if $x\ne y$ are joined by at least one edge. The graph $G_s$ is infinite,
connected and locally finite; $\Aut(G)$ acts on $V$ through a subgroup of $\Aut(G_s)$, so $G_s$ is
quasi-transitive; and vertex boundaries, hence $h_V$, are unchanged. All site quantities
($p_c$, $p_u$, $\ptwo$, $T_p$ and the label coupling) coincide for $G$ and $G_s$. Unless stated
otherwise, \emph{graphs are simple from now on}, $d<\infty$ bounds the degrees, and unimodularity
refers to $\Aut(G_s)$. In contrast with~\cite[Lemma~2.1]{OAINU}, which subdivides multiple edges for
bond percolation, simplification adds no new sites.

\paragraph{Site notation.} A configuration is $\omega\in\{0,1\}^V$, with $1$ meaning open, and
$\Pp_p$ is the product Bernoulli($p$) law. Domains are vertex sets $D\subseteq V$ with their induced
graphs. The cluster $C_x^D$ is the set of vertices joined to $x$ by an open path inside $D$; it is
\emph{empty when $x$ is closed or $x\notin D$}. Put $C_x=C_x^V$, $s_x=|C_x|$ and
$T_p^D(x,y)=\Pp_p(y\in C_x^D)$, so $T_p(x,x)=p$. For $A\subseteq V$, $\partial A$ is the outer vertex
boundary, $\Nb[A]=A\cup\partial A$, $N(z)$ is the set of neighbours of $z$, and $\Nb[z]=\Nb[\{z\}]=
N(z)\cup\{z\}$. Inside a domain $D$, for $W\subseteq D$, put $\partial_DW=\partial W\cap D$ and
$\Nb_D[W]=W\cup\partial_DW$.
Every vertex of $\partial C_x$ is closed, and adjacent open vertices share a cluster. $\Adj$ is the
adjacency kernel. For a closed vertex $v$ put
\[
\widehat C_v=\{v\}\cup\bigcup_{a\sim v}C_a,
\]
the cluster of $v$ after opening it. If $C^{(1)},\dots,C^{(m)}$, $m\le d$, are the distinct open
clusters adjacent to a closed $v$, with sizes $n_i$, put $N_v=\sum_in_i=|\widehat C_v|-1$ and
$Q_v=\sum_{i\ne j}n_in_j$, a sum over ordered pairs.

We use the constants
\begin{equation}\label{eq:constants}
\kappa_p=\Bigl(\frac{1+d}{p}\Bigr)^2,\qquad C_{\mathrm{del}}(p)=\frac1p+d,\qquad
c_{\mathrm{nb}}(p)=1+\frac dp+\frac{d^2}{p^2},
\end{equation}
all bounded on $p\ge p_c/2$, and two consequences of Harris's inequality. (H1) If $z\sim a$ with
$a,z\in D$, then $p\,T_p^D(v,z)\le T_p^D(v,a)$, since $\{v\lr z\text{ in }D\}\cap\{a\text{ open}\}
\subseteq\{v\lr a\text{ in }D\}$; iterating, $p^lT_p^D(v,z)\le T_p^D(v,a)$ when $z$ and $a$ are
joined by a path of length $l$ in $D$. (H2) $\delta_{wy}\le T_p(w,y)/p$, since $T_p(y,y)=p$.
Consequently, entrywise,
\begin{equation}\label{eq:H}
I+\Adj\,T_p\le\frac{1+d}{p}\,T_p,\qquad I+T_p\Adj\le\frac{1+d}{p}\,T_p.
\end{equation}

Kernel facts from~\cite[Section~2]{OAINU}: if $|A(x,y)|\le B(x,y)$ with $B$ nonnegative and bounded,
then $\norm A\le\norm B$; if all row and column sums of $B\ge0$ are at most $b$, then $\norm B\le b$.

\subsection{Types, mass transport, trace and walk}\label{sec:types}

In the unimodular case we use the type averages of~\cite[Section~2.3]{OAINU}. Let
$\Gamma=\Aut(G)$ be unimodular, with vertex orbits $O_1,\dots,O_{h_0}$ and representatives
$o_1,\dots,o_{h_0}$. With a fixed Haar measure on $\Gamma$, put
\[
\sigma_i=\frac{\operatorname{vol}(\Gamma_{o_i})^{-1}}{\sum_j\operatorname{vol}(\Gamma_{o_j})^{-1}},
\qquad[F(o)]=\sum_{i=1}^{h_0}\sigma_iF(o_i),\qquad c_\sigma=(\min_i\sigma_i)^{-1}.
\]
A bracket $[F(o)]$ around a function of the root $o$ always denotes this finite type average; brackets
after $\E_p$ are ordinary expectation brackets. Operator norms, adjoints and positivity refer to
counting-measure $\ell^2(V)$. Let $P$ be the symmetric lazy walk, $P(x,y)=1/(2d)$ for $x\sim y$ and
$P(x,x)=1-\deg(x)/(2d)$. We use the following statements of the unrefereed preprint~\cite{OAINU} (Section~\ref{sec:earlier}) as
stated; they concern
only the graph, invariant operators, or finite product measures.

\begin{lemma}[{\cite[Lemma~2.7]{OAINU}}]\label{lem:MTP}
For every invariant nonnegative function $m$ on ordered vertex pairs,
$\bigl[\sum_ym(o,y)\bigr]=\bigl[\sum_xm(x,o)\bigr]$. The identity also applies to the expectation of
a covariant random mass and to absolutely summable signed or complex masses. In particular, an
invariant stochastic kernel on a single orbit has column sums one.
\end{lemma}

\begin{lemma}[{\cite[Lemma~2.8]{OAINU}}]\label{lem:trace}
For a bounded invariant operator $S$, $\tr S=[S(o,o)]$ is a positive normalized trace: $\tr I=1$ and
$\tr(AB)=\tr(BA)$ for bounded invariant $A,B$. If $A$ is positive semidefinite, invariant and
bounded, and $B=B^*$ is invariant and bounded, then $|\tr(BA)|\le\norm B\tr A$ and
$A(x,x)\le c_\sigma\tr A$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~2.9]{OAINU}}]\label{lem:walk}
$P$ is positive semidefinite and $\rho:=\norm P<1$. Its projection onto the vertex types is an
irreducible lazy finite Markov chain, and there are $c_*>0$ and $l_0<\infty$ with
$\sum_{y\in O_j}P^l(x,y)\ge c_*$ for every $x\in V$, $j\le h_0$ and $l\ge l_0$.
\end{lemma}

The bound $\rho<1$ is where nonamenability enters the unimodular argument; Section~\ref{sec:discussion}
lists its uses.

\subsection{Site tools}\label{sec:tools}

The following site forms of the preliminary lemmas of~\cite[Section~2]{OAINU} are proved in
Appendix~\ref{app:tools}. They are routine adaptations, except that the Russo identity acquires a
remainder term. Lemma~\ref{lem:crit-finite} holds on every graph of Theorem~\ref{thm:main}; the
others are stated where they are used. Put $\chi_x(p)=\E_ps_x$ and $\chi_{\max}(p)=\sup_x\chi_x(p)$,
and, when $\Aut(G)$ is unimodular, $\chi(p)=[\chi_o(p)]$.

\begin{lemma}[Critical finiteness]\label{lem:crit-finite}
Let $G$ be as in Theorem~\ref{thm:main}, simple. Then $0<p_c<1$, and at $p_c$ all open clusters are
finite almost surely, simultaneously at every vertex and in every induced subgraph under restriction
of the full configuration.
\end{lemma}

The lower bound is path counting, the upper bound a Peierls argument with the closed outer vertex
boundary, and finiteness at $p_c$ is~\cite[Theorem~1.1(2)]{Pei26b}, since $h_V>0$ forces exponential
growth.

\begin{lemma}[Association, disjoint witnesses, tree bound]\label{lem:tools}
Increasing nonnegative functions of the site bits are positively correlated, and increasing events
with disjoint finite open witnesses satisfy the van den Berg--Kesten inequality. For all $x,y,z$ and
every domain $D$,
\begin{equation}\label{eq:tree}
\Pp_p(x\lr y,\ x\lr z\text{ in }D)\le\kappa_p\sum_wT_p^D(x,w)T_p^D(w,y)T_p^D(w,z).
\end{equation}
In particular $\E_ps_x^2\le\kappa_p\chi_{\max}(p)^3$.
\end{lemma}

\begin{lemma}[{Threshold order; site form of~\cite[Lemma~2.4]{OAINU}}]\label{lem:threshold-order}
For every infinite, connected, locally finite, quasi-transitive graph, $\ptwo\le p_u$ for site
percolation.
\end{lemma}

\begin{lemma}[{Subcritical finiteness and type comparison; site form of~\cite[Lemma~2.10]{OAINU}}]
\label{lem:sharpness}
Let $\Aut(G)$ be unimodular. For $p<p_c$: $\chi_{\max}(p)<\infty$, $\sup_x\E_ps_x^2\le\kappa_p
\chi_{\max}(p)^3$ and $\chi_{\max}\le c_\sigma\chi$. There is $c>0$ with $\chi_x(p)\ge c\chi(p)$ for all
$x$ and $p_c/2\le p<p_c$. The kernel $T_p$ is symmetric, positive semidefinite and bounded, with
$\norm{T_p}\le\chi_{\max}(p)$.
\end{lemma}

Finiteness of $\chi_{\max}$ below $p_c$ is site sharpness on quasi-transitive
graphs~\cite[Theorem~2]{AV08}, where~\cite[Lemma~2.10]{OAINU} uses the bond argument of~\cite{DT16};
the other assertions are proved in Appendix~\ref{app:tools}.

\begin{lemma}[{Russo identities in operator norm; site form of~\cite[Lemma~2.11]{OAINU}}]
\label{lem:russo}
Let $\Aut(G)$ be unimodular. The map $p\mapsto T_p$ is locally absolutely continuous in operator norm
on $(0,p_c)$, and so is $\chi$. For almost every $p\in(0,p_c)$,
\begin{equation}\label{eq:russo-a}
(1-p)\,T_p'(x,y)=\sum_v\Pp_p\bigl(v\text{ closed},\ x\in\widehat C_v,\ y\in\widehat C_v,\ x\nlr y\bigr),
\end{equation}
equivalently $(1-p)T_p'=K^c_p+R_p$ with the nonnegative symmetric invariant kernels
\[
K^c_p(x,y)=\E_p\bigl[k_s(C_x,C_y);\ x,y\text{ open},\ C_x\ne C_y\bigr],\qquad k_s(A,B)=|\partial A\cap
\partial B|,
\]
$R_p(x,y)=\Pp_p(x\text{ closed},\ y\in\widehat C_x)+\Pp_p(y\text{ closed},\ x\in\widehat C_y)$ for
$x\ne y$, and $R_p(x,x)=1-p$. Moreover, entrywise,
\begin{equation}\label{eq:russo-b}
0\le R_p\le(1-p)I+\Adj\,T_p+T_p\Adj,\qquad(1-p)T_p'\le(I+T_p\Adj)(I+\Adj\,T_p),
\end{equation}
and
\begin{equation}\label{eq:russo-c}
(1-p)\chi'=\bigl[\E_p\1\{o\text{ closed}\}(1+2N_o+Q_o)\bigr].
\end{equation}
With $\Psi(p)=\chi^{-2}\bigl[\E_p\1\{o\text{ closed}\}Q_o\bigr]$,
\begin{equation}\label{eq:russo-d}
(1-p)\chi'\ge\chi^2\Psi(p),\qquad(1-p)\chi'\le\chi^2\Psi(p)+1+2d\chi_{\max}.
\end{equation}
\end{lemma}

The pointwise identity~\eqref{eq:russo-a} is the site Russo formula combined with the identity
\[
\Pp(v\text{ pivotal})=(1-p)^{-1}\Pp(v\text{ closed and pivotal}),
\]
as in the proof
of~\cite[Proposition~19]{AV08} and in~\cite[Auxiliary Lemma~5.A]{TN26}. The new feature is the
remainder $R_p$, from the pivotal sites $v\in\{x,y\}$. In~\cite{OAINU} the Russo identity enters only
the proof of Proposition~\ref{prop:moments}, which needs the lower bound in~\eqref{eq:russo-d} and local
absolute continuity, and the proof of Proposition~\ref{prop:trace}, which
needs~\eqref{eq:russo-a}--\eqref{eq:russo-b}; there the remainder contributes at most a constant
multiple of the triangle trace (Section~\ref{sec:moments}). In~\cite{OAINU}, $D(p)$ denotes the bond
analogue of $\Psi(p)$.

\begin{lemma}[{Sprinkling; site form of~\cite[Lemma~2.12]{OAINU}}]\label{lem:sprinkling}
For $0\le p,a\le1$, entrywise,
\begin{equation}\label{eq:sprinkling}
T_{p+(1-p)a}\le T_p+\sum_{j\ge1}a^j(I+T_p\Adj)\bigl[\Adj(I+T_p\Adj)\bigr]^{j-1}(I+\Adj\,T_p).
\end{equation}
If $T_p$ is bounded and $ad(1+d\norm{T_p})<1$, the left side is bounded. In particular, if $p_c<1$,
boundedness of $T_{p_c}$ implies $p_c<\ptwo$.
\end{lemma}

\begin{lemma}[{Monotone passage; site form of~\cite[Lemma~9.2]{OAINU}}]\label{lem:passage}
Let $G$ be an infinite locally finite graph, let $p_*\in(0,1]$, and let $T_p$ be the Bernoulli site
two-point kernel of $G$ at parameter $p$. Then $T_{p_*}$ is bounded on counting-measure $\ell^2(V)$ if and only if
$\sup_{0\le p<p_*}\norm{T_p}_{2\to2}<\infty$. In that case the supremum equals $\norm{T_{p_*}}_{2\to2}$.
\end{lemma}

\begin{proposition}[{One coupling for an interval; site form of~\cite[Proposition~9.3]{OAINU}}]
\label{prop:coupled}
Let $G$ be infinite, connected, locally finite and quasi-transitive. Suppose that
$p_c<p_1<p_2<1$ and that $T_{p_2}$ is bounded on $\ell^2(V)$. In the coupling by independent uniform
labels on the vertices, almost surely there are infinitely many infinite clusters simultaneously at
every $p\in[p_1,p_2]$.
\end{proposition}

As noted in Section~\ref{sec:earlier}, Proposition~\ref{prop:coupled} also follows
from~\cite[Theorem~1.3]{HPS99} with its remark on site percolation, once $p_c<p_u$ is known.

\section{Proof of Theorem~\ref{thm:main} from the two cases}\label{sec:assembly}

The proof rests on two theorems, one for each type of automorphism group. The first is the site
form of~\cite[Theorem~2.6]{OAINU}, proved in Sections~\ref{sec:goodness}--\ref{sec:critical}.

\begin{theorem}[Critical boundedness for a unimodular action]\label{thm:unimod}
Let $G$ be an infinite, connected, locally finite, simple, quasi-transitive graph with $h_V(G)>0$. If
$\Aut(G)$ is unimodular, then for Bernoulli site percolation $\norm{T_{p_c}}_{2\to2}<\infty$.
\end{theorem}

The second is proved in Section~\ref{sec:nonunimod}. Let $\Delta$ be Hutchcroft's modular function of
$\Gamma=\Aut(G)$~\cite[Section~2.1]{HutNU}, and for Bernoulli site percolation put
\[
\chi_{p,\lambda}(u)=\sum_xT_p(u,x)\Delta(u,x)^\lambda,\qquad
p_c(\lambda)=\sup\Bigl\{p:\sup_u\chi_{p,\lambda}(u)<\infty\Bigr\},
\]
and $p_t(G,\Gamma)=\sup\{p:\sup_u\chi_{p,\lambda}(u)<\infty\text{ for some }\lambda\in\R\}$.

\begin{theorem}\label{thm:b8}
Let $G$ be an infinite, connected, locally finite, quasi-transitive graph such that $\Gamma=\Aut(G)$
is nonunimodular. For Bernoulli site percolation:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $p_c<p_c(\lambda)\le p_c(1/2)=p_t(G,\Gamma)$ for every $0<\lambda<1$;
\item $\norm{T_p}_{2\to2}\le\sup_u\chi_{p,\lambda}(u)$ for every $p$ and $\lambda$; hence
$p_c<p_t(G,\Gamma)\le\ptwo\le p_u$;
\item $\norm{T_{p_c}}_{2\to2}\le\sup_u\chi_{p_c,1/2}(u)<\infty$, and $\sup_{p<p_c}\norm{T_p}_{2\to2}=
\norm{T_{p_c}}_{2\to2}$.
\end{enumerate}
Vertex-transitivity is neither assumed nor excluded.
\end{theorem}

For vertex-transitive $G$, Theorem~\ref{thm:b8} is the combination of~\cite[Proposition~5.5]{TN26}
with Hutchcroft's operator bound (Proposition~\ref{prop:vt}). The nonunimodular case uses no
nonamenability hypothesis, since a nonunimodular automorphism group forces nonamenability
(Section~\ref{sec:b8-setting}).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Section~\ref{sec:conventions} we may assume that $G=G_s$ is simple. We split according to whether
$\Aut(G)$ is unimodular; the two cases are exhaustive.

\emph{$\Aut(G)$ unimodular.} Theorem~\ref{thm:unimod} gives $\norm{T_{p_c}}<\infty$. By
Lemma~\ref{lem:crit-finite}, $p_c<1$, so Lemma~\ref{lem:sprinkling} at $p=p_c$ with
$0<a<(d(1+d\norm{T_{p_c}}))^{-1}$ gives a bounded $T_{p_2}$ at $p_2:=p_c+(1-p_c)a\in(p_c,1)$; hence
$p_c<\ptwo$. Lemma~\ref{lem:threshold-order} gives $\ptwo\le p_u$, and Lemma~\ref{lem:passage} with
$p_*=p_c$ gives the supremum identity. This proves (1) and (2). For (3), choose $p_1\in(p_c,p_2)$ and
apply Proposition~\ref{prop:coupled}.

\emph{$\Aut(G)$ nonunimodular.} Theorem~\ref{thm:b8}(2)--(3) gives
$p_c<p_t(G,\Aut G)\le\ptwo\le p_u$, $\norm{T_{p_c}}<\infty$ and
$\sup_{p<p_c}\norm{T_p}=\norm{T_{p_c}}$, which are (1) and (2). For (3), pick $p_2\in(p_c,\ptwo)$. Then
$T_{p_2}$ is bounded, because the parameters with bounded $T_p$ form a downward interval by entrywise
domination~\cite[Lemma~2.4]{OAINU}; and $p_2<\ptwo\le p_u\le1$. Take $p_1\in(p_c,p_2)$ and apply
Proposition~\ref{prop:coupled}.
\end{proof}

\section{Good critical clusters}\label{sec:goodness}

The local endpoint maps of Section~\ref{sec:amplification} splice pieces cut from capped critical
clusters, and the inverse of each splice must locate its seam among the separating vertices of the
output cluster. This section proves the site form of~\cite[Proposition~3.2]{OAINU}: outside a
stretched-exponentially small event, every piece left after a deletion from a capped critical cluster
has few separating cut vertices relative to its number of contacts. Throughout, $G$ is simple,
infinite, connected, locally finite and quasi-transitive with $h_V(G)>0$, and $p=p_c$. No
unimodularity is used in this section.

\subsection{Cut vertices and good clusters}

For sites, an open edge between two open vertices cannot be closed independently, so the bridges
of~\cite[Definition~3.1]{OAINU} are replaced by cut vertices.

\begin{definition}[Site pivotal distance and good clusters]\label{def:good}
Let $H$ be a finite connected set of open vertices, with its induced graph. A \emph{cut vertex
separating $x$ from $y$} is a vertex $z\in H\setminus\{x,y\}$ such that $x$ and $y$ lie in different
components of $H\setminus\{z\}$. Let $\piv_H(x,y)$ be the number of such $z$, and put
$\dpiv(H)=\max_{x,y\in H}\piv_H(x,y)$ and $\rpiv(H,x)=\max_{y\in H}\piv_H(x,y)$.

Fix $0<\eps<1/2$ and put $\tau=1/2+\eps$. A finite open cluster $C$ with $|C|\le M$ is \emph{good for cap
$M$} if the following holds for every $A\subseteq C$: for every open component $B$ of $C\setminus A$,
let $K$ be the number of graph edges between $B$ and $A$; whenever $K\ge1$,
\[
\dpiv(B)\le K\,M^\tau,
\]
with the pivotal distance computed inside $B$.
\end{definition}

An open component is a connected component of the induced graph on $C\setminus A$. Since $C$ is open,
every edge between $B$ and $A$ joins two open vertices, so $K$ is the site reading of the number of
open edges from $B$ to $A$ in~\cite[Definition~3.1]{OAINU}. Call a vertex of $C\setminus B$ adjacent
to $B$ a \emph{contact} of $B$. Every contact lies in $A$, the set $\partial B\cap C$ is exactly the
set of contacts, every vertex of $\partial B\setminus C$ is closed, and with $k$ the number of
contacts, $k\le K\le dk$. If $C$ is connected and $A\ne\varnothing$, then $K\ge1$ for every component
$B$, and $C_x=\varnothing$ is good.

\begin{lemma}[Elementary facts]\label{lem:cut}
Let $H$ be finite and connected, and $x,y,w\in H$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \textup{(Order.)} The cut vertices separating $x$ from $y$ lie on every $x$--$y$ path in $H$, and
they occur in the same order on every simple $x$--$y$ path. More generally, for $x$ and a nonempty set
$Y\subseteq H\setminus\{x\}$, the vertices $z\in H\setminus\{x\}$ that meet every path from $x$ to $Y$
($z\in Y$ allowed) occur in one order along every simple path from $x$ to a fixed $y\in Y$.
\item \textup{(Triangle inequality.)} $\piv_H(x,y)\le\piv_H(x,w)+\piv_H(w,y)+1$.
\item \textup{(Deletion.)} If $R\subseteq H$ and $x,y$ lie in one component $H''$ of $H\setminus R$,
then every cut vertex of $H$ separating $x$ from $y$ that is not in $R$ lies in $H''$ and separates $x$
from $y$ in $H''$. Hence $\piv_{H''}(x,y)\ge\piv_H(x,y)-|R|$.
\item \textup{(Separated indices.)} If $z_1,\dots,z_m$ are the cut vertices separating $x$ from $y$,
listed in the order of~\textup{(1)}, then $\piv_H(z_t,z_{t'})\ge|t-t'|-1$.
\item $\piv_H(x,y)\le|H|-2$ when $|H|\ge2$, so $\dpiv(H)\le|H|-1$.
\end{enumerate}
\end{lemma}

The proofs are short graph arguments (Appendix~\ref{app:cut}). The $+1$ in~(2) is absent for bridges,
since an edge separating $x$ from $y$ separates $x$ from $w$ or $w$ from $y$; it costs only constants
below.

\begin{proposition}[{Good critical clusters; site form of~\cite[Proposition~3.2]{OAINU}}]
\label{prop:good}
For each $\eps\in(0,1/2)$, uniformly in $x$ and for all sufficiently large $M$,
\[
\Pp_{p_c}(s_x\le M,\ C_x\text{ not good for cap }M)\le e^{-M^\eps}.
\]
The event that $s_x\le M$ and $C_x$ is good for cap $M$ is determined by the site bits in the
deterministic ball $B(x,M)$. The constants depend only on $d$, $p_c$ and $\eps$.
\end{proposition}

\subsection{Marked pivotal moments and the radius tail}

The probabilistic input is the site form of the marked-cluster estimate of~\cite[Lemmas~3.3
and~3.4]{OAINU}. In a deterministic domain $D\ni x$, mark vertices independently with probability
$h\in(0,1/2]$, independently of $\omega$, and let $E=E(D,x,h)$ be the event that $C_x^D$ contains a
mark; it requires $x$ to be open. A vertex is \emph{pivotal for $E$} if changing its state changes
$\1_E$, with the marks and all other bits fixed. Let $N_{\mathrm{piv}}$ be the number of open pivotal
vertices \emph{other than $x$}. On $E$ the root $x$ is always an open pivotal, since closing it
empties $C_x^D$; excluding it makes the recursion below a recursion of the same quantity. On $E$, an
open $v\ne x$ is pivotal if and only if every path in $C_x^D$ from $x$ to a mark meets $v$, so by
Lemma~\ref{lem:cut}(1), with $Y$ the set of marks, the open non-root pivotals are linearly ordered
from $x$ toward the marks. (If $x$ itself is marked there are no open non-root pivotals, since closing
any $v\ne x$ leaves $x$ marked, and the ordering is vacuous.)

\begin{lemma}[{Site marked pivotal moments; site form of~\cite[Lemma~3.3]{OAINU}}]\label{lem:marked}
There is a constant $C$, depending only on $d$ and $p_c$, such that, with
$A_h=C\sqrt{\log(1/h)/h}\ge1$, for every domain $D$, every $x\in D$, every integer $i\ge0$ and every
$r\ge0$,
\[
\E\Bigl[\binom{N_{\mathrm{piv}}}{i}\1_E\Bigr]\le A_h^i\,\Pp(E),\qquad
\Pp(E,\ N_{\mathrm{piv}}\ge r)\le2\Pp(E)e^{-r/(4A_h)}.
\]
\end{lemma}

The proof (Appendix~\ref{app:marked}) follows~\cite{OAINU}: an exploration score bounds the first
moment, through Hoeffding's lemma and the identity $\E[Z\1_E]=(1-p_c)\E[(N_{\mathrm{piv}}+\1_E)\1_E]$,
and an exact recursion over the first pivotal gives the higher binomial moments. For sites the
recursion removes the root cluster with the first pivotal $v$ closed, $W=C_x^{D\setminus\{v\}}$, and
continues in the exterior domain $(D\setminus\Nb_D[W])\cup\{v\}$ rooted at $v$; there is no separate
factor $p_c$, since the openness of $v$ is part of the continued event. Also $\Pp(E)\ge p_ch$ in place
of $h$, as $x$ must be open.

\begin{lemma}[{Site radius tail; site form of~\cite[Lemma~3.4]{OAINU}}]\label{lem:radius}
Fix $\eps\in(0,1/2)$ and $\kappa_0\in(0,1]$. There are $c>0$ and $M_0$, depending only on $d$,
$p_c$, $\eps$ and $\kappa_0$, such that, uniformly in $x$, for all $M\ge M_0$ and all real $\kappa$ with
$\kappa_0\le\kappa\le M^{1-\tau}$,
\[
\Pp_{p_c}\bigl(s_x\le M,\ \rpiv(C_x,x)\ge\kappa M^\tau/2\bigr)\le\exp\bigl(-c\kappa^2M^{2\eps}/\log M\bigr).
\]
\end{lemma}

For integers $1\le\kappa\le M^{1-\tau}$ this is the bound of~\cite[Lemma~3.4]{OAINU}, with the
bridge replaced by a cut vertex; it follows from Lemma~\ref{lem:marked} with a single mark at a witness $y$
(Appendix~\ref{app:marked}). The real range $\kappa\ge\kappa_0$, used with $\kappa_0=1/(2d)$ below,
changes only $M_0$ and $c$.

\subsection{Pruning at a retained contact}

The bond proof keeps one open contact edge from the rest of the root cluster into a bad piece $B$;
then $B$ has one attachment, and its bridge tree embeds isometrically~\cite[Section~3]{OAINU}. For
sites the retained object is a contact vertex $a$, which may have several neighbours in $B$ and so
short-circuit the cut vertices of $B$: if $B$ is a path and $a$ is adjacent to both of its ends, then
$B\cup\{a\}$ is a cycle, with no cut vertices at all. We therefore also close all but one neighbour of
$a$ in $B$. The next lemma shows that the kept neighbour can be chosen so that the pivotal distance
drops by at most a factor $2d$.

\begin{lemma}[Pruning]\label{lem:pruning}
Let $B$ be a finite connected graph with $\dpiv(B)=\mathsf D$, and let $N\subseteq B$ be nonempty with
$|N|\le d$. Then there are $b^*\in N$ and $v\in B$ with the following property. Put
$R=N\setminus\{b^*\}$, and let $B''$ be the component of $b^*$ in $B\setminus R$. Then $v\in B''$ and
\[
\piv_{B''}(b^*,v)\ge\frac{\mathsf D}{2d}-d-\frac12.
\]
\end{lemma}

\begin{proof}
For $u\in B$ let $n(u)$ be a vertex of $N$ nearest to $u$ in the graph distance of $B$, ties broken by
a fixed order, and put $V_b=\{u\in B:n(u)=b\}$ for $b\in N$. These Voronoi cells partition $B$.

(i) \emph{Each $u\in V_b$ lies in the component of $b$ in $B\setminus(N\setminus\{b\})$.} If $u\in N$
then $n(u)=u$, so $u=b$. Otherwise take a geodesic in $B$ from $u$ to $b$, of length
$\operatorname{dist}(u,N)$. A vertex $q\ne b$ on it lying in $N$ would satisfy
$\operatorname{dist}(u,q)<\operatorname{dist}(u,b)$, which is impossible. So the geodesic avoids
$N\setminus\{b\}$.

(ii) \emph{Some cell contains a far vertex.} Put $L=\max_{b\in N}\max_{u\in V_b}\piv_B(b,u)$. Choose a
pair $(u_0,w_0)$ with $\piv_B(u_0,w_0)=\mathsf D$, and list its separating cut vertices
$z_1,\dots,z_{\mathsf D}$ in the order of Lemma~\ref{lem:cut}(1). If $z_t,z_{t'}\in V_b$, then by
Lemma~\ref{lem:cut}(4) and~(2),
\[
|t-t'|-1\le\piv_B(z_t,z_{t'})\le\piv_B(z_t,b)+\piv_B(b,z_{t'})+1\le2L+1.
\]
So the indices $t$ with $z_t\in V_b$ lie in an interval of length at most $2L+2$, and each cell
contains at most $2L+3$ of the $z_t$. The at most $d$ cells contain all $\mathsf D$ of them, so
$\mathsf D\le d(2L+3)$, that is, $L\ge\mathsf D/(2d)-3/2$.

(iii) \emph{Deleting $R$.} Choose $(b^*,v)$ with $v\in V_{b^*}$ and $\piv_B(b^*,v)=L$, by a fixed
order. By (i), $v\in B''$. By Lemma~\ref{lem:cut}(3) with $|R|\le d-1$,
$\piv_{B''}(b^*,v)\ge L-(d-1)\ge\mathsf D/(2d)-d-1/2$.
\end{proof}

The lemma is deterministic, so $(b^*,v,R)$ is a fixed function of $(B,N)$; it uses no randomness, no
independence and no group action.

\subsection{Proof of Proposition~\ref{prop:good}: the modified configuration}\label{sec:good-proof}

Fix $\eps\in(0,1/2)$; constants depend only on $d$, $p_c$ and $\eps$. Take $M$ so large that
$M^\tau\ge4d^2$. Let $\mathrm{Bad}=\{s_x\le M,\ C_x\text{ not good for cap }M\}$; on $\mathrm{Bad}$, $x$ is
open. Choose a witnessing pair $(A,B)$ by a fixed finite ordering: $A\subseteq C_x$, $B$ an open
component of $C_x\setminus A$ with $K\ge1$ graph edges to $A$, and $\mathsf D:=\dpiv(B)>KM^\tau$. Since
$\mathsf D\le|B|-1<M$ (Lemma~\ref{lem:cut}(5)), $K<M^{1-\tau}$. The proof closes a set $J$ of open
vertices of $C_x$, chosen by fixed rules, and shows that the resulting configuration $\omega'$ has a
pivotal radius of order $\mathsf D$; a Peierls-type count then compares with Lemma~\ref{lem:radius}.
\begin{itemize}
\item \emph{Case 1, $x\in B$.} $J$ is the set of all contacts of $B$. In $\omega'$ every vertex of
$\partial B$ is closed, so $C'_x=B$. A diameter pair of $B$ and Lemma~\ref{lem:cut}(2) give
$\rpiv(C'_x,x)\ge(\mathsf D-1)/2$.
\item \emph{Case 2, $x\notin B$.} Take a simple open path $\gamma$ in $C_x$ from $x$ to $B$, by a fixed
ordering. Its vertex just before its first vertex in $B$ is a contact, so $\gamma$ meets the set of
contacts; let $a$ be the \emph{first} contact on $\gamma$ ($a=x$ is possible). Put $N=N(a)\cap B$, which
is nonempty with $|N|\le d$, and apply Lemma~\ref{lem:pruning} to $(B,N)$, obtaining $b^*$, $v$,
$R=N\setminus\{b^*\}$ and $B''$. Let $J$ consist of all contacts other than $a$, together with $R$.
\end{itemize}
In Case~2 the following hold (Appendix~\ref{app:good-proof}).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{good:a} $\gamma$ from $x$ to $a$ is open in $\omega'$.
\item\label{good:b} In $\omega'$, the only open vertex outside $B''$ with a neighbour in $B''$ is $a$, and the
only neighbour of $a$ in $B''$ is $b^*$.
\item\label{good:c} Hence every cut vertex of $B''$ separating $b^*$ from $v$, and $b^*$ itself, separate
$x$ from $v$ in $C'_x$, and Lemma~\ref{lem:pruning} gives $\rpiv(C'_x,x)\ge\mathsf D/(2d)-d+1/2$.
\end{enumerate}
Closing only shrinks clusters, and $\mathsf D>KM^\tau\ge4d^2$, so in both cases $\omega'$ lies in the
radius-tail event
\[
O_K:=\{s_x\le M,\ \rpiv(C_x,x)\ge\kappa M^\tau/2\},\qquad\kappa=K/(2d),\quad1/(2d)\le\kappa\le M^{1-\tau}.
\]
Appendix~\ref{app:good-proof} completes the proof by counting. Let $\mathrm{Bad}_K$ be the part of
$\mathrm{Bad}$ whose witness has count $K$. The configuration $\omega$ is $\omega'$ with at most $K+d$
vertices of $C_x$ reopened, and these can be listed one at a time as neighbours of the growing root
cluster, so each $\omega'$ has at most $(K+d+1)(dM)^{K+d}$ preimages in $\mathrm{Bad}_K$. With
$\vartheta=\max\{1,p_c/(1-p_c)\}$, a pointwise comparison on the finite product of the bits in $B(x,M)$
gives $\Pp(\mathrm{Bad}_K)\le(K+d+1)(dM)^{K+d}\vartheta^{K+d}\,\Pp(O_K)$. Lemma~\ref{lem:radius} with
$\kappa_0=1/(2d)$ and a sum over the fewer than $M$ values of $K$ give $\Pp(\mathrm{Bad})\le e^{-M^\eps}$
for all sufficiently large $M$, uniformly in $x$, and a breadth-first exploration of $C_x$ stopped after
more than $M$ open vertices gives locality.

Compared with~\cite{OAINU}, Case~1 closes the $k\le K$ contact vertices in place of the open contact
edges. Case~2 replaces retention of the first contact edge entering $B$ by retention of the
first contact vertex $a$ on $\gamma$, closure of $a$'s other neighbours in $B$, and the choice of $b^*$
by Lemma~\ref{lem:pruning}. This loses the factor $2d$ in the radius, absorbed by the real range of
Lemma~\ref{lem:radius}, and adds at most $d-1$ changed vertices, absorbed in the summation. The
sequential listing of the reopened vertices replaces the observation of~\cite[Section~3]{OAINU} that
every changed edge is incident to $B\subseteq C'_x$: after pruning, $B\setminus B''$ and some contacts can
leave $C'_x$.

\section{Amplification of local endpoint maps}\label{sec:amplification}

This section proves the site form of~\cite[Proposition~4.3]{OAINU}: a heavy tail of the critical
cluster size yields local rules whose endpoint kernels are dispersive much faster than their success
probability decays or their cap grows. Throughout, $G$ is simple, infinite, connected, locally finite
and quasi-transitive with $h_V(G)>0$, $\Gamma=\Aut(G)$ is unimodular, and percolation has parameter
$p_c$, with $0<p_c<1$ by Lemma~\ref{lem:crit-finite}. Put
\[
c_0:=(1-p_c)^{d-1}\in(0,1).
\]
Suppose that
\begin{equation}\label{eq:heavy}
[\E_{p_c}s_o^\alpha]=\infty\qquad\text{for some }0<\alpha<\tfrac12,
\end{equation}
and choose $\beta>\alpha$ and $\eps>0$ so that, with $\tau=\frac12+\eps$, $\beta+\tau<1$, as
in~\cite[Section~4]{OAINU}. Goodness (Definition~\ref{def:good}) always uses this $\tau$, and enters only
through the inequality $\dpiv(B)\le KM^\tau$, in Lemma~\ref{lem:coding}.

\subsection{Local endpoint maps}\label{sec:maps}

\begin{lemma}[{Selection of an orbit; site form of~\cite[Lemma~4.1]{OAINU}}]\label{lem:scales}
There are a vertex orbit $O$, a constant $c>0$ and an unbounded sequence $\cN$ of dyadic integers such
that, for $n=2^j\in\cN$ and $\pi=[\Pp_{p_c}(n\le s_o<2n)]$,
\begin{equation}\label{eq:scales}
\begin{array}{@{}l@{\qquad}r@{}l@{\qquad}l@{}}
\textup{(a)}&\pi&{}\ge n^{-\beta},&\\[2pt]
\textup{(b)}&[\Pp_{p_c}(n/2\le s_o<2n)]&{}\le(1+2^\beta)\pi,&\\[2pt]
\textup{(c)}&\E_{p_c}\bigl[|C_x\cap O|\1\{n\le s_x<2n\}\bigr]&{}\ge cn\pi&(x\in O),\\[2pt]
\textup{(d)}&[\Pp_{p_c}(2^i\le s_o<2^{i+1})]&{}\le2^{\beta(j-i)}\pi&(0\le i\le j),\\[2pt]
\textup{(e)}&\E_{p_c}[s_x^2;\ 1\le s_x<2n]&{}\le C_On^2\pi&(x\in O),
\end{array}
\end{equation}
where~\textup{(e)} follows from~\textup{(d)}, with $C_O=4/(\sigma_O(1-2^{\beta-2}))$ and $\sigma_O$ the type
weight of $O$. The orbit and the sequence can be kept fixed throughout the amplification.
\end{lemma}

Bounds~(a)--(c) are those of~\cite[Lemma~4.1]{OAINU}, with $s_o=0$ when $o$ is closed. Bounds~(d)
and~(e) are new. The proof selects $\cN$ among the record indices $j$ of $j\mapsto2^{\beta j}\pi_j$,
where $\pi_j=[\Pp_{p_c}(2^j\le s_o<2^{j+1})]$, that is, $2^{\beta i}\pi_i<2^{\beta j}\pi_j$ for all
$i<j$; this gives~(d), whose case $i=j-1$ gives~(b). We call the $n\in\cN$ \emph{record scales}. The
second-moment bound~(e) at record scales is used only in Lemma~\ref{lem:second-moment}, to replace a
lower size window that the site argument loses. Both are proved in Appendix~\ref{app:amp-routine}.

\begin{definition}[{Local endpoint map; site form of~\cite[Definition~4.2]{OAINU}}]\label{def:map}
A \emph{local endpoint map} on an orbit $O$ is a randomized rule at each $x\in O$ that reads site bits
in a deterministic finite ball about $x$ and uses auxiliary randomness independent of those bits. Its
conditional rules are covariant under $\Aut(G)$. The rule either fails or outputs $y\in C_x\cap O$. A
map with integer cap $M$ is required, on every successful input pattern, to have $s_x\le M$ and $C_x$
good for cap $M$. Write $u>0$ for its success probability and
\[
K(x,y)=\Pp(\text{output }y\mid\text{success at }x),\quad r=\norm K,\quad U=\log(1/u),\quad m=\log M,
\quad H=\log(1/r).
\]
All probabilities include the auxiliary randomness, and the norm is on counting-measure $\ell^2(O)$.
\end{definition}

The definition is read with two conventions, which hold for every map constructed below. (i) A
successful input pattern is a pattern of the read bits together with an auxiliary outcome on which the
rule succeeds, and the guarantees $y\in C_x\cap O$, $s_x\le M$ and goodness hold for every
configuration agreeing with the pattern on the read ball; they are properties of the pattern, since
$\{s_x\le M,\ C_x\text{ good},\ y\in C_x\}$ is determined by the bits within distance $M$ of $x$. (ii)
The rule is a fixed probability kernel from read-bit patterns to outcomes, realized with auxiliary
uniforms whose law does not depend on $p$. Invariance makes $u$ independent of $x\in O$; $K$ has row
sums one and, by Lemma~\ref{lem:MTP} restricted to $O\times O$, column sums one; so $0<r\le1$.

\begin{proposition}[{Efficient site endpoint maps; site form of~\cite[Proposition~4.3]{OAINU}}]
\label{prop:efficient}
Under~\eqref{eq:heavy}, for every $\eta>0$ there is a local endpoint map on the orbit $O$ of
Lemma~\ref{lem:scales}, with $M\ge2$ and $H>1$, such that
\[
\frac{U+m}{H}<\eta.
\]
Moreover the maps can be chosen so that $H\to\infty$. Their radii are finite, but need not be bounded
uniformly over the construction.
\end{proposition}

The proof follows~\cite[Section~4]{OAINU}: a starting map from a random walk with $H$ as large as
desired (Lemma~\ref{lem:initial}), an amplification step built from $k$ old steps by splicing
(Lemma~\ref{lem:step}), and an iteration whose parameter order makes $(U+m)/H$ decrease geometrically.
The site changes are in the splicing step, Sections~\ref{sec:switching}--\ref{sec:second-moment}; the
starting map, the step and the iteration are adapted in Appendix~\ref{app:amp-routine}.

\begin{lemma}[{Starting map; site form of~\cite[Lemma~4.4]{OAINU}}]\label{lem:initial}
For every $H_0$ there is a site local endpoint map on $O$ with $H>H_0$, with cap as large as
prescribed.
\end{lemma}

\subsection{The experiment and the site switching procedure}\label{sec:switching}

Fix an old map with parameters $(u,M,r)$, an integer $k\ge1$, and $n\in\cN$ with $kM\le n/2$. The
seeds are as in~\cite[Section~4.2]{OAINU}: old-map seeds, independent continuous priorities on the
edges of $G$ ordering contact lists, and a uniform $V_i\in[0,1]$ for each index $1\le i\le k$. Ties
have probability zero and are rejected.

For fixed $x,z\in O$, require in a distinguished site field $\omega$ that $A=C_x(\omega)$ satisfies
$n\le|A|<2n$, so that $x$ is $\omega$-open. Independently, start at $z$ and take $k$ old-map steps, with new
independent site fields and new seeds for each step. List a successful chain in reverse order,
$y_0,y_1,\dots,y_k=z$; let $E_i$ be the field used for the step from $y_i$, with output $y_{i-1}$, and
$C_i=C_{y_i}(E_i)$, which contains $y_i$ and $y_{i-1}$, has $|C_i|\le M$ and is good for cap $M$.
Require $y_0\in A$. The experiment has mass $1/n$ if all this holds \emph{and all rejection tests
below pass}, and zero otherwise.

Start with $S=A$ and no index selected. An index is \emph{eligible} if it exceeds every index already
selected. While $z\notin S$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{Selection.} Select the largest eligible $i$ with $C_i\cap\Nb[S]\ne\varnothing$.
\item \emph{Piece.} In the \emph{standard case} $y_i\notin\Nb[S]$, let $Y_i$ be the component of $y_i$
in the $E_i$-open subgraph induced by $V\setminus\Nb[S]$; let $W_i$ be the set of $E_i$-open vertices of
$\partial S$ adjacent to $Y_i$; and let the \emph{contact list} be the $K_i$ graph edges between $Y_i$
and $W_i$, ordered by priority. Choose the contact edge of rank $\lceil K_iV_i\rceil$, write it
$\{w_i,b_i\}$ with $w_i\in W_i$ and $b_i\in Y_i$, and call $w_i$ the \emph{seam}. In the
\emph{degenerate case} $y_i\in\partial S$, which is possible only for $i=k$ (Lemma~\ref{lem:splicing}),
put $w_k=z$ and $Y_k=\varnothing$; no uniform is used.
\item \emph{Junction rejection.} Put $R_i=N(w_i)\setminus(\Nb[S]\cup\Nb[Y_i])$, with
$\Nb[\varnothing]=\varnothing$. Reject, with mass zero, unless every vertex of $R_i$ is closed in the
current $\omega$.
\item \emph{Exchange.} Exchange the current $\omega$ and $E_i$ bits on the mask
$\mathrm{Mask}_i=\{w_i\}\cup(\Nb[Y_i]\setminus\Nb[S])$.
\item Set $S\leftarrow S\cup\{w_i\}\cup Y_i$, and call $P_i=\{w_i\}\cup Y_i$ the \emph{inserted piece}.
\end{enumerate}

Opening a closed seam $w$ attaches every currently open component adjacent to $w$, up to $d-1$
foreign branches; this is the junction problem. Steps~(3)--(4) force the new root cluster to be exactly
$S\cup P_i$: the mask makes $Y_i$ open and its outer boundary off $\Nb[S]$ closed, both from $E_i$, and
the rejection set $R_i$ covers every other neighbour of $w_i$ off $\Nb[S]$, whatever its $E_i$-state.
The rejection set must include $E_i$-closed neighbours of $w_i$ off $\Nb[S]\cup\Nb[Y_i]$ too, since they
are outside the mask and an $\omega$-open one would attach. The set $R_i$ is not exchanged at its own step; it
meets later masks only at the next seam, whose input bit the inverse restores by undoing that mask, so
the inverse has no ambiguity there.

\begin{lemma}[{Geometry of the site switching procedure; site form of~\cite[Lemma~4.5]{OAINU}}]
\label{lem:splicing}
Every step is well defined, with $K_i\ge1$ in the standard case. If the step's rejection test passes,
its effect on the distinguished root cluster is exactly $S\mapsto S\cup\{w_i\}\cup Y_i$, and $w_i$ is a
cut vertex of the new root cluster separating $S$ from $Y_i$. The selected indices increase. Let
$i_1<\dots<i_m$ be the selected indices and $S_j$ the set before the $j$-th selection, $S_1=A$. Then
every later piece avoids the closed neighbourhood of every earlier set: $P_{i_{j'}}\cap\Nb[S_j]=
\varnothing$ for $j'>j$, and $Y_{i_j}\cap\Nb[S_j]=\varnothing$. Consequently $w_{i_j}$ is the only vertex
of $C'\setminus S_j$ adjacent to $S_j$, where $C'=C_x(\omega')$ is the final root cluster, so
\[
S_j=\text{the component of }x\text{ in }C'\setminus\{w_{i_j}\};
\]
for $j<m$, and for $j=m$ in the standard case, $w_{i_j}$ separates $x$ from $z$ in $C'$. In the
degenerate case $w_{i_m}=z$. Finally
\begin{equation}\label{eq:support}
z\in C_x(\omega'),\qquad s_x(\omega')\le M'=2n+kM.
\end{equation}
\end{lemma}

Lemma~\ref{lem:splicing} is proved in Appendix~\ref{app:amp-switch}, by induction over the steps. Before
each step the current root set $S$ is the open cluster of $x$ in the current distinguished field. After a
passed rejection test and the exchange, the outer boundary of $S\cup\{w_i\}\cup Y_i$ lies in
$(\partial S\setminus\{w_i\})\cup(\partial Y_i\setminus\Nb[S])\cup R_i$, which is closed, so the new root
cluster is exactly $S\cup\{w_i\}\cup Y_i$. Maximality of the selected index keeps every later piece
outside the closed neighbourhood of every earlier set. The same induction shows that the rejection bits
are fresh: $R_i\subseteq V\setminus\Nb[S]$, while every earlier mask and rejection set lies in $\Nb[S]$,
so no $\omega$-bit of $V\setminus\Nb[S]$ has been read.

Thus $C'$ is a chain $A-w_{i_1}-Y_{i_1}-w_{i_2}-\cdots-w_{i_m}-Y_{i_m}$ in which each set is
adjacent to the earlier ones only through the next seam; $w_{i_{j+1}}$ may be adjacent to $w_{i_j}$ or
to vertices of $Y_{i_j}$, but to nothing in $S_j$.

\subsection{Inverse codes}\label{sec:coding}

For $c\in C'\setminus\{x\}$ let $X(c)$ be the component of $x$ in $C'\setminus\{c\}$ and
$\Hang(c)=C'\setminus X(c)$, the \emph{hanging set} at $c$. It contains $c$, and $c$ is its only vertex
adjacent to $X(c)$, so $c$ is determined by $\Hang(c)$.

\begin{lemma}[{Inverse codes and contact probabilities; site form of~\cite[Lemma~4.6]{OAINU}}]
\label{lem:coding}
Fix the output fields, $x$, $z$, the old-map seeds and the priorities. Let $C'=C_x(\omega')$, and let
$\Lambda=(\lambda_0,\lambda_1,\dots,\lambda_q)$ be the list with $\lambda_0=z$ followed by the cut
vertices of $C'$ separating $x$ from $z$, ordered from $z$ toward $x$. A valid switching input is
specified by its set of selected indices and positive gaps locating the selected seams in $\Lambda$.
Each fixed code determines at most one input bit tuple, without using the uniforms $V_i$. After
integrating those uniforms, the total mass of valid codes is at most
\begin{equation}\label{eq:W}
W^k,\qquad W=1+\sum_{l=1}^M\min\Bigl\{1,\frac{4dM^\tau}{l}\Bigr\}\le CM^\tau\log M\quad(M\ge2).
\end{equation}
\end{lemma}

The proof (Appendix~\ref{app:amp-switch}) reads the seams off the hanging sets. By
Lemma~\ref{lem:splicing}, $\Hang(w_{i_j})=C'\setminus S_j$, so the seams occur in $\Lambda$ in the order
$w_{i_m},\dots,w_{i_1}$, and from a code one recovers the sets $S_j$, the pieces and the masks, undoes
the exchanges in reverse order and replays the procedure. Goodness of the old cluster $C_{i_j}$, with
deleted set $C_{i_j}\cap\Nb[S_j]$, gives the gap bound $l_j\le3+K_{i_j}M^\tau$; this is the only place
where goodness enters. The prescribed seam is an endpoint of at most $\min\{d,K_{i_j}\}$ contact edges,
so the uniform $V_{i_j}$ lies in a set of measure at most $\min\{1,d/K_{i_j}\}\le\min\{1,4dM^\tau/l_j\}$,
and summing over codes gives~\eqref{eq:W}.

\subsection{The load and its mean}\label{sec:load}

All comparisons are made on finite bit spaces, by conditioning on the bits outside a deterministic ball
about $x$ that contains every query, mask and rejection set of every successful experiment at $(x,z)$,
as in~\cite[Section~4.3]{OAINU} (Appendix~\ref{app:amp-switch}). At fixed seeds an exchange swaps bits
between equally distributed i.i.d.\ fields on a common mask, and rejection changes no bit; so the number
of open bits is preserved, and each successful input tuple and its output have the same product
probability. With the injective inverse at a fixed code (Lemma~\ref{lem:coding}), define, for a single
reference i.i.d.\ distinguished site field $\omega'$, $L_x(z,\omega')$ as $1/n$ times the sum over codes of
the valid-code indicators, integrated over reference i.i.d.\ auxiliary output fields and all seeds,
including the $V_i$. This is the density of the switched mass at $z$ relative to the law of $\omega'$,
and by~\eqref{eq:W}, $0\le L_x(z,\omega')\le W^k/n$. It vanishes unless~\eqref{eq:support} holds, and it
is a covariant function of $\omega'$ in the ball of radius $M'$ about $x$ (Appendix~\ref{app:amp-switch}).
Put $L=\sum_{z\in O}L_x(z,\omega')$ and $b_0=\E L$. As in~\cite{OAINU}, the reference product law is not
a claim about the law of the actual output of a switch.

\begin{lemma}[{Mean load with junction rejection; site form of~\cite[Lemma~4.7]{OAINU}}]
\label{lem:mean}
Let $F(x,z)=\E L_x(z,\omega')$, $B_n(x,y)=\Pp_{p_c}(y\in C_x,\ n\le s_x<2n)$ and
$F_0(x,z)=(u^k/n)\sum_{y\in O}B_n(x,y)K^k(z,y)$, the bond formula of~\cite[Lemma~4.7]{OAINU}. Then,
entrywise and for the row sum $b_0$ of $F$, which is constant on $O$,
\[
c_0^kF_0\le F\le F_0,\qquad cc_0^k\pi u^k\le b_0\le C\pi u^k,\qquad\norm{F/b_0}\le c_0^{-k}r^k.
\]
\end{lemma}

Dropping the rejection tests gives the bond formula, so $F\le F_0$. The lower bound $F\ge c_0^kF_0$ is
new: conditionally on the root cluster $A$, the old chain with its fields and the seeds, and on the event
that the earlier tests pass, the rejection sets of the selected steps are determined, lie outside
$\Nb[A]$ and outside all earlier masks, and have at most $d-1$ vertices each, so all tests pass with conditional probability at least $(1-p_c)^{(d-1)k}=c_0^k$. The
row-sum and norm bounds then follow as in~\cite[Lemma~4.7]{OAINU}. The proof is in
Appendix~\ref{app:amp-switch}.

\subsection{The second moment and joint restoration}\label{sec:second-moment}

The second-moment bound of~\cite[Lemma~4.8]{OAINU} undoes two switching inverses at once. For two
inverses whose inserted pieces are far apart, it uses that removing two disjoint hanging components
from the root cluster leaves a connected set containing $x$. For bonds the first seams are bridges and
this holds. For sites it fails: if $c^1$ and $c^2$ lie far apart on a cycle of $C'$ through $x$, each
carrying its pieces, removing both hanging sets cuts the cycle. We record the two seams and their
neighbourhoods in the remaining set, which costs a polynomial factor, and replay the switching from a
set rather than a connected cluster.

\begin{lemma}[{Second moment; site form of~\cite[Lemma~4.8]{OAINU}}]\label{lem:second-moment}
There is a fixed polynomial $\cQ(k,M)\ge1$, for example a large graph-dependent multiple of
$1+\nu+\nu^2+d^2\nu^3+4^d\nu^4$ with $\nu=kM$, such that
\begin{equation}\label{eq:second-moment}
\E L^2\le \cQ(k,M)\,\pi u^{2k}\qquad\text{whenever }kM\le n/2\text{ and }n\ge(W/u)^k.
\end{equation}
\end{lemma}

\paragraph{Outline of the proof of Lemma~\ref{lem:second-moment}.} Expand $L^2$ with a common reference field $\omega'$ and two independent families of auxiliary output
fields and seeds; a summand is a pair of valid coded inverses with endpoints $z_1,z_2$. For a switching
inverse put $B=\Hang(w_{i_1})=C'\setminus A=P_{i_1}\cup\dots\cup P_{i_m}$ (Lemma~\ref{lem:splicing}); it
contains its endpoint and has $|B|\le \nu$. There are three classes.

\emph{Class~1} (at least one inverse makes no switch) is verbatim from~\cite[Lemma~4.8]{OAINU} and
contributes at most $C\pi u^{2k}$. \emph{Class~2} (both switch, and $B^1,B^2$ are nested or at graph
distance at most $2$) is a counting bound: hanging sets are nested or disjoint, so, given the first
inverse, the second endpoint takes at most $\nu+\nu^2+d^2\nu^3$ values, each of integrated mass at most
$W^k/n$, and the class contributes at most $C(\nu+\nu^2+d^2\nu^3)\pi u^{2k}$. Both are proved in
Appendix~\ref{app:amp-second}. The site change is in Class~3.

\emph{Class 3: both switch, and $\operatorname{dist}(B^1,B^2)\ge3$, that is, $\Nb[B^1]\cap\Nb[B^2]=
\varnothing$.}

\emph{Locality of each inverse.} Every vertex that inverse $a$ exchanges, $\mathrm{Mask}^a:=
\bigcup_j\mathrm{Mask}^a_{i_j}$, every rejection set, every contact set $W^a_j$ and every contact edge
lies in $\Nb[B^a]$, because $w^a_j,Y^a_j\subseteq B^a$. So the two mask collections are disjoint,
including their seams and rejection sets.

\emph{Joint restoration.} Let $\omega^a$, with restored auxiliary family $E^a$, be the input of inverse $a$
alone, so that $C_x(\omega^a)=A^a=C'\setminus B^a$, $n\le|A^a|<2n$, and all of $\partial A^a$ is
$\omega^a$-closed. Write $c^a=w^a_{i_1}$ for the first seam of inverse $a$, so that $B^a=\Hang(c^a)$ and
$c^a\in\partial A^a$. Undo both inverses (the masks are disjoint, so the order is irrelevant), and call
the result $\omega_{00}$; it equals $\omega^1$ off $\mathrm{Mask}^2$ and $\omega^2$ off $\mathrm{Mask}^1$. Put
$A_{00}:=C'\setminus(B^1\cup B^2)=A^1\setminus B^2$, so $|A_{00}|<2n$. The set $A_{00}$ need not be
connected. What survives is the following.

\begin{enumerate}[label=\textup{(J\arabic*)},leftmargin=2.6em]
\item \emph{$A_{00}$ is a union of $\omega_{00}$-clusters; $A_x:=C_x(\omega_{00})$ is its component containing
$x$, and every other component is adjacent to $c^1$ or $c^2$.} We have $\mathrm{Mask}^a\cap A^a=
\varnothing$, since each $\mathrm{Mask}^a_{i_j}$ misses $S^a_j\supseteq A^a$; so $A_{00}$ is
$\omega_{00}$-open, as $\omega_{00}=\omega'$ there. A vertex of $\partial A_{00}$ inside $C'$ is $c^1$ or $c^2$, the only
vertex of $B^a$ adjacent to $X(c^a)\supseteq A_{00}$; and $c^a\in\partial A^a$ is $\omega^a$-closed and not in
$\mathrm{Mask}^b$ for $b\ne a$, so it is $\omega_{00}$-closed. A vertex $y\in\partial A_{00}\setminus C'$ is
in $\partial A^1\cap\partial A^2$; if $y\in\mathrm{Mask}^a$, then $y\notin\mathrm{Mask}^b$ and
$\omega_{00}(y)=\omega^a(y)$ is closed; if $y$ is in neither mask, $\omega_{00}(y)=\omega'(y)$ is closed. So $\partial A_{00}$
is $\omega_{00}$-closed. A component of $A_{00}$ not containing $x$ has a neighbour in $C'\setminus A_{00}=
B^1\cup B^2$, as $C'$ is connected, hence is adjacent to $c^1$ or $c^2$.
\item \emph{$c^a\in\partial A_x$.} Since $\Hang(c^1)\cap \Hang(c^2)=\varnothing$, $c^1\notin \Hang(c^2)$, so some
$x$--$c^1$ path $\gamma$ in $C'$ avoids $c^2$; it stays in $X(c^2)$, and before its first visit to $c^1$
it stays in $X(c^1)$. So the part of $\gamma$ before $c^1$ is a connected subset of
$X(c^1)\cap X(c^2)=A_{00}$ containing $x$; it lies in $A_x$, and its last vertex is adjacent to $c^1$.
Likewise for $c^2$.
\item \emph{Recovering $A_{00}$ with bounded extra data.} By (J1),
$A_{00}=A_x\cup\bigcup_{y\in N^1\cup N^2}C_y(\omega_{00})$ with $N^a:=N(c^a)\cap A_{00}$. Record the extra
datum $\xi=(c^1,c^2,N^1,N^2)$. The seam $c^a$ lies in the first selected old cluster of chain $a$, hence
in its trajectory union $T^a$, with $|T^a|\le \nu$, which is computable from the restored chain, and
$N^a\subseteq N(c^a)$ has at most $2^d$ values. So, given the restored tuple, $\xi$ takes at most
$4^d\nu^2$ values, and $(\omega_{00},\xi)$ determines $A_{00}$.
\end{enumerate}

Appendix~\ref{app:amp-second} completes Class~3. Run virtually from the \emph{set} $S_0=A_{00}$ with the
field $\omega_{00}$, the switching procedure reproduces both original runs step by step, because, by
distance $3$, a vertex of $\Nb[B^1]$ is neither in $B^2$ nor adjacent to it. So the joint
undo, together with the datum $\xi$ of~(J3), is injective, and the map to $(\omega_{00},E^1,E^2)$ is at most
$4^d\nu^2$-to-one. By~(J2) each restored trajectory hits $\Nb[C_x(\omega_{00})]$, and the trajectory-hit
bound of~\cite[Lemma~4.8]{OAINU}, with the record-scale bound~(e) of Lemma~\ref{lem:scales} in place of the
lost lower size window, bounds Class~3 by $C4^d\nu^4\pi u^{2k}$. Summing the three classes
gives~\eqref{eq:second-moment} with $\cQ(k,M)=C(1+\nu+\nu^2+d^2\nu^3+4^d\nu^4)$.

The extra factor $4^d\nu^4$ is polynomial in $\nu=kM$, hence $O_M(\log(k+1))$ after taking logarithms, and
it is absorbed exactly as the bond term $\nu^3$ is.

\subsection{One amplification step}

\begin{lemma}[{One amplification step; site form of~\cite[Lemma~4.9]{OAINU}}]\label{lem:step}
Fix an old map. For $n\in\cN$ tending to infinity and $k=O(\log n)$ with $kM\le n/2$ and
$n\ge(W/u)^k$, there is, for all sufficiently large such $n$, a new site local endpoint map with
\[
u'\ge c'c_0^{2k}\pi/\cQ(k,M),\qquad r'\le2c_0^{-k}r^k,\qquad M'=2n+kM.
\]
The threshold for $n$ may depend on the fixed old map.
\end{lemma}

Lemma~\ref{lem:step} truncates $L$ at a multiple of $\cQ(k,M)u^kc_0^{-k}$ using
Lemmas~\ref{lem:mean} and~\ref{lem:second-moment}, discards root clusters that are not good for cap
$M'$, which costs relative mass $\cQ(k,M)c_0^{-2k}n^\beta e^{-(M')^\eps}\to0$ because $c_0^{-2k}=n^{O(1)}$
for $k=O(\log n)$, and outputs $z$ with probability $L_x(z,\omega')$ divided by the truncation level. The
junction cost enters as $c_0^{2k}$ in $u'$ and $c_0^{-k}$ in $r'$; both are linear in $k$ in the
exponent, and in the iteration of Proposition~\ref{prop:efficient} they are absorbed by keeping
$t=U+(\tau+\xi)m$ and $H$ above fixed multiples of $\log(1/c_0)$. Neither touches $\beta+\tau<1$. The proofs
of Lemma~\ref{lem:step} and Proposition~\ref{prop:efficient} are in Appendix~\ref{app:amp-routine}.

\section{Critical boundedness for a unimodular action}\label{sec:critical}

This section proves Theorem~\ref{thm:unimod}. It follows~\cite[Sections~5--9]{OAINU}. The efficient
maps of Proposition~\ref{prop:efficient} give critical fractional moments, hence an almost linear
susceptibility bound and a subpower bound for the triangle trace; a deformation of $T_p$ by pivotal
corridors then contradicts unboundedness of $T_{p_c}$. Section~\ref{sec:moments} states the site
forms of the moment and trace estimates, whose proofs are routine adaptations given in
Appendix~\ref{app:critical}. The new ingredient is the site corridor, Sections~\ref{sec:corridors}
and~\ref{sec:legs}. Throughout, $G$ is simple, infinite, connected, locally finite and
quasi-transitive with $h_V(G)>0$, and $\Aut(G)$ is unimodular.

\subsection{Moments, susceptibility and the triangle trace}\label{sec:moments}

\begin{proposition}[{Critical fractional moments; site form of~\cite[Proposition~5.3]{OAINU}}]
\label{prop:moments}
For every $0<\alpha<1/2$, $\sup_v\E_{p_c}s_v^\alpha<\infty$.
\end{proposition}

The proof is by contradiction with~\eqref{eq:heavy}, and uses Proposition~\ref{prop:efficient}
only through four properties of its maps: success implies an output $y\in C_x\cap O$ with $s_x\le M$;
locality; covariance; and the efficiency inequality. A map is run at $p$ slightly below $p_c$, in the
deleted domain $V\setminus\Nb[A]$ of an independent size-biased cluster $A=C_x$. Its small norm sends
endpoint mass outside $\Nb[A]$, and comparing the susceptibility of that domain with $\chi$ bounds $\Psi(p)$
from below by $c_\gamma\chi^{-\gamma}$ for every $\gamma>0$, so that the inequality $(1-p)\chi'\ge
\chi^2\Psi(p)$ of Lemma~\ref{lem:russo} gives $\chi'\ge c\chi^{2-\gamma}$;
an exploration comparison with critical percolation then contradicts~\eqref{eq:heavy}. For sites,
removing $\Nb[A]$ rather than $A$ makes the exterior bits fresh, and the upper bound for the
deleted-domain potential costs a factor $d$, from the at most $d$ clusters adjacent to a closed vertex
of $\partial A$ (Appendix~\ref{app:moments}).

\begin{proposition}[{Almost linear susceptibility; site form of~\cite[Proposition~5.5]{OAINU}}]
\label{prop:susceptibility}
For every $\eta>0$ there is $C_\eta$ with $\chi_{\max}(p)\le C_\eta(p_c-p)^{-1-\eta}$ for
$0\le p<p_c$.
\end{proposition}

This is the decision-tree argument of~\cite[Proposition~5.5]{OAINU}, with the covariance bound
\cite[Lemma~5.4]{OAINU} for an arbitrary finite product law and an exploration by site queries, whose
revealment is at most $(d+2)C_an^{-a}$ by Proposition~\ref{prop:moments}.

Write $T=T_p$, $m_p=\norm{T_p}$ and $a_j=\tr T^j$.

\begin{proposition}[{Subpower triangle growth; site form of~\cite[Proposition~6.2]{OAINU}}]
\label{prop:trace}
For every $\eta>0$, $a_3(p)\le C_\eta(p_c-p)^{-\eta}$ for $p_c/2\le p<p_c$.
\end{proposition}

The proof (Appendix~\ref{app:trace}) differentiates $a_3$ by Lemma~\ref{lem:russo}. The contact term
is controlled, as in~\cite[Lemma~6.1]{OAINU}, by comparing a full and an exterior exploration score of
one cluster; for sites their difference is exactly $-p\,k_s(A,C_v)$, that is, $-p$ times the number of
common boundary vertices, all of which are closed. The remainder contributes $3\tr(T^2R_p)\le
C\,a_3$, by Lemma~\ref{lem:trace} and $a_2\le a_3/p$, and adds a bounded coefficient to the
differential inequality; and $a_3\ge p^3$ replaces $a_3\ge1$.

\subsection{Induced corridors}\label{sec:corridors}

Fix $p_c/2\le p<p_c$, $q=1-p$ and $k\ge3$, and write $T_0=T_p$, $m_0=\norm{T_0}$, $\chi_0=\chi(p)$ and
$\chi_0^+=\max_x\E_ps_x$, as in~\cite[Section~7]{OAINU}. The deformation of~\cite{OAINU} penalizes a
connection whenever it must traverse an isolated open corridor, a path specified by the loop erasure of
a raw walk path whose edges are all pivotal. For sites the corridor is a set of pivotal vertices. A
chord between two of its vertices, or an open neighbour of one of them, would let a connection bypass
the vertices in between, so the corridor must be an induced path surrounded by closed vertices. We
obtain an induced path by shortcutting the loop erasure greedily.

\begin{definition}[{Site templates; replaces~\cite[Definition~7.1]{OAINU}}]\label{def:templates}
\leavevmode
\begin{itemize}
\item A \emph{raw path} $w=(w_0,\dots,w_k)$ is a $k$-step path of $P$, with base $u=w_0$, endpoint
$v=w_k$ and probability $\mu_u(w)=\prod_{i<k}P(w_i,w_{i+1})$, as in~\cite[Definition~7.1]{OAINU}.
\item Let $\lambda_w$ be its chronological loop erasure, with holding steps removed. Its \emph{greedy
shortcut} $\gamma_w=(g_0=u,g_1,\dots,g_\ell=v)$ is defined by $i_0=0$ and
$i_{t+1}=\max\{j>i_t:\lambda_w(j)\sim\lambda_w(i_t)\}$, $g_t=\lambda_w(i_t)$. Then $\gamma_w$ is an
\emph{induced} path: if $g_s\sim g_t$ with $t\ge s+2$, the maximality at step $s$ is contradicted. Its
vertices form a subset of the vertex set $\cW(w)$ of the raw path.
\item $\ell_w$ is the length of $\gamma_w$ and $I_w=\{g_1,\dots,g_{\ell-1}\}$ its interior, so
$u,v\notin I_w$. The raw path is retained as a \emph{template} if and only if $\ell_w\ge3$.
\item The \emph{blockers} are $B_w=N(I_w)\setminus\gamma_w$, with $b_w=|B_w|$. The weight is
$c(w)=\mu_u(w)\,p^{-|I_w|}q^{-b_w}$.
\item A template is \emph{eligible} in a domain $D$ if $\gamma_w\subseteq D$. A blocker outside $D$
counts as closed (absent).
\item For $x,y\in D$ connected in $D$, $N^D_{xy}$ is the sum of $c(w)$ over eligible templates such
that $x,y\notin I_w$, every vertex of $I_w$ is open and pivotal for $x\lr y$ in $D$ (closing it
destroys the connection), and every blocker is closed or absent. Put $N^D_{xy}=0$ on disconnection.
\item As in~\cite[Definition~7.1]{OAINU}, $W^D_t(x,y)=\1\{x\lr y\text{ in }D\}e^{-tN^D_{xy}}$,
$X^D_t(x)=\sum_{y\in D}W^D_t(x,y)$, $s^D_t(x)=\E_pX^D_t(x)$, $T_t(x,y)=\E_pW^V_t(x,y)$,
$\chi_t=[s^V_t(o)]$ and $m_t=\norm{T_t}$. Now $W^D_t(x,x)=\1\{x\text{ open}\}$.
\end{itemize}
\end{definition}

\begin{lemma}[Isolation]\label{lem:isolation}
Let a template be counted for $x\lr y$ in $D$. Then every simple open $x$--$y$ path in $D$ contains $u$,
then all of $I_w$ consecutively in corridor order, then $v$, or the same in reverse order.
\end{lemma}

\begin{proof}
Pivotality puts every interior vertex on the path. An open, present neighbour of $g_i$ outside $I_w$ is
$u$ (only if $i=1$) or $v$ (only if $i=\ell-1$): there is no chord, by inducedness, and blockers are
closed or absent. The path starts and ends outside $I_w$, so it enters $I_w$ through one of $u,v$ and
leaves through the other, and it cannot re-enter.
\end{proof}

\begin{lemma}[{Basic bounds and monotonicity; site form of~\cite[Lemma~7.2]{OAINU}}]\label{lem:basic}
There is a fixed $C$ with $c_k=e^{Ck}$ such that $\sum_{w:z\in I_w}c(w)\le c_k/k$ for every vertex
$z$. Moreover $N^D_{xy}\le c_k|C^D_x|$; $W^D_t(x,y)$ is increasing under site openings and domain
enlargement; $T_t$ is invariant and symmetric with $0\le T_t\le T_0$; and
$m_t\le\sup_xs^V_t(x)\le c_\sigma\chi_t$. Differentiability in $t$ holds as in~\cite{OAINU}.
\end{lemma}

The weight bound combines $p^{-|I_w|}q^{-b_w}\le((2/p_c)(1-p_c)^{-d})^k$ with the fact that the raw paths
through $z$ have total walk probability at most $k+1$. Monotonicity follows from
Lemma~\ref{lem:isolation}: a template counted after an enlargement contains $u$, $I_w$ and $v$ on every
old simple open path, so it was eligible, open and pivotal before. The proof is in
Appendix~\ref{app:basic}.

\begin{lemma}[{Corridor calibration; site form of~\cite[Lemma~7.3]{OAINU}}]\label{lem:calibration}
Let $Q_w=\{I_w\text{ open},\ B_w\text{ closed}\}$ and $D_w=V\setminus(I_w\cup B_w)=(V\setminus\Nb[I_w])
\cup\{u,v\}$. Then $Q_w$ is independent of the percolation in $D_w$ and $c(w)\Pp_p(Q_w)=\mu_u(w)$. For
$x,y\notin I_w$, on $Q_w$ the template is counted for $x\lr y$ in $V$ if and only if
$x\in C_u^{D_w}$, $y\in C_v^{D_w}$ and $C_u^{D_w}\ne C_v^{D_w}$, or the same with $u,v$ interchanged.
\end{lemma}

\begin{proof}
\emph{Independence and calibration.} $Q_w$ is determined by the bits of $I_w\cup B_w$, which is disjoint
from $D_w$, and $\Pp(Q_w)=p^{|I_w|}q^{b_w}$.
\emph{($\Leftarrow$)} On $Q_w$ the open set is $\mathrm{open}(D_w)\cup I_w$, and $I_w$ is joined to the
rest of the open set only through $u$ and $v$, by inducedness and the closed blockers. So $x\lr y$ via
$u$, the corridor and $v$, and there is no $D_w$-bypass; every interior vertex is pivotal.
\emph{($\Rightarrow$)} By Lemma~\ref{lem:isolation}, the path splits into an open $x$--$u$ path and an
open $v$--$y$ path. These avoid $I_w$, which is traversed once, and $B_w$, which is closed, so they lie
in $D_w$. If $C_u^{D_w}=C_v^{D_w}$, there is a bypass, contradicting pivotality.
\emph{Terminals.} If $x\in B_w$, then $x$ is closed on $Q_w$ and lies outside $D_w$, and both sides are
false.
\end{proof}

\begin{proposition}[{Small change of operator norm; site form of~\cite[Proposition~7.4]{OAINU}}]
\label{prop:norm}
For every $t\ge0$, $0\le T_0-T_t\le2t\,T_0P^kT_0$ entrywise, and $m_t\ge m_0-2t\rho^km_0^2$.
\end{proposition}

\begin{proof}
``Counted'' implies $Q_w$. Lemma~\ref{lem:calibration}, independence, and the van den Berg--Kesten
inequality for the two distinct exterior clusters in $D_w$, with $T^{D_w}\le T_0$, bound the term of
$w$ by $\mu_u(w)(T_0(x,u)T_0(v,y)+T_0(x,v)T_0(u,y))$. The rest is as
in~\cite[Proposition~7.4]{OAINU}.
\end{proof}

\subsection{Two legs and the decrease of the susceptibility}\label{sec:legs}

The deformation decreases $\chi_t$ at a rate bounded below by the deformed susceptibilities at the two
corridor endpoints, in the domain with the corridor deleted. Two estimates of~\cite[Section~7]{OAINU}
carry over with site constants; their proofs are in Appendix~\ref{app:deformation}.

\begin{lemma}[{Deletion estimate; site form of~\cite[Lemma~7.6]{OAINU}}]\label{lem:deletion}
For $A'\subseteq D$ and every $v$,
$s^{D\setminus A'}_t(v)\ge s^D_t(v)-C_{\mathrm{del}}(p)\,\chi_0^+\sum_{z\in\Nb[A']}T_0(v,z)$.
\end{lemma}

\begin{lemma}[{Two distinct exterior clusters; site form of~\cite[Lemma~7.7]{OAINU}}]
\label{lem:correlation}
There is $C'$, depending only on $G$ and uniform in $D$, $p\in[p_c/2,p_c)$, $k$ and $t$, such that for
every domain $D$ and $u,v\in D$,
\[
\E_p\bigl(X^D_t(u)X^D_t(v);\ C^D_u\ne C^D_v\bigr)\ge s^D_t(u)s^D_t(v)-C'(\chi_0^+)^2T_0^3(u,v).
\]
\end{lemma}

In both, the site change is that a template whose interior meets a deleted set can be newly counted
after the deletion, either because an interior vertex was not pivotal before or because a blocker in the
deleted set was open before; in the second case every surviving path visits $\Nb[A']$, which is why the
deleted neighbourhood appears. Lemma~\ref{lem:correlation} uses Lemma~\ref{lem:deletion} with
$A'=\Nb[C^D_u]\cap D$, (H1) and the tree bound~\eqref{eq:tree}, with $C'=C_{\mathrm{del}}c_{\mathrm{nb}}
\kappa_p$ at $p=p_c/2$.

The two-leg decomposition is where the induced corridor changes the bookkeeping.

\begin{lemma}[{Two legs; site form of~\cite[Lemma~7.8]{OAINU}}]\label{lem:legs}
On $Q_w$, if $x\in C_u^{D_w}$, $y\in C_v^{D_w}$ and $C_u^{D_w}\ne C_v^{D_w}$, then
\[
N^V_{xy}\le2c_k+N^{D_w}_{xu}+N^{D_w}_{vy}.
\]
\end{lemma}

\begin{proof}
\emph{Templates near the corridor.} Templates $w'$ with $I_{w'}\cap(I_w\cup\{u,v\})\ne\varnothing$ have
total weight at most $(k+1)c_k/k\le2c_k$, by Lemma~\ref{lem:basic}. This class is new for sites: it
contains templates whose interior passes through $u$ and whose endpoint lies in $I_w$. Such templates
are counted in $V$ but are eligible in no leg.

\emph{The remaining templates lie in one leg.} Take a counted $w'$ with $I_{w'}$ disjoint from
$I_w\cup\{u,v\}$. Then $I_{w'}$ is a connected set of open vertices on the $x$--$y$ path outside
$I_w\cup\{u,v\}$, so it lies in one exterior cluster, say $C_u^{D_w}$. Its endpoints $u',v'$ are open
and adjacent to $I_{w'}$. If $v'\in I_w$, its open neighbour in $I_{w'}$ would be $u$ or $v$, which is
excluded. So $u',v'\notin I_w\cup B_w$, and $\gamma_{w'}$ is eligible in $D_w$.

\emph{It is counted for the leg.} We have $x,u\notin I_{w'}$. Pivotality for $x\lr u$ in $D_w$ holds: a
bypass followed by the corridor and a $v$--$y$ path, which lies in the other cluster and hence avoids
$I_{w'}$, would bypass in $V$. Blockers closed in $V$ are closed or absent in $D_w$. So $w'$ is counted
in $N^{D_w}_{xu}$ with the same weight. The case of the cluster of $v$ is symmetric.
\end{proof}

Let $\E_{\mathrm{path}}$ denote averaging over the type-weighted root $u=o$ and a length-$k$ $P$-path
from $u$, with endpoint $v$, as in~\cite[Section~7]{OAINU}, and put $a_3=\tr(T_0^3)$.

\begin{proposition}[{Decrease of the averaged susceptibility; site form
of~\cite[Proposition~7.5]{OAINU}}]\label{prop:decrease}
For all $t\ge0$,
\[
-\chi_t'\ge e^{-2tc_k}\Bigl(\E_{\mathrm{path}}\bigl[\1\{\ell_w\ge3\}s^{D_w}_t(u)s^{D_w}_t(v)\bigr]
-C'(\chi_0^+)^2\rho^ka_3\Bigr).
\]
\end{proposition}

\begin{proof}
This is the proof of~\cite[Proposition~7.5]{OAINU}, with Lemma~\ref{lem:calibration} for the
calibration, Lemma~\ref{lem:legs} in place of the bond two-leg bound, which turns the factor $e^{-tc_k}$
into $e^{-2tc_k}$, Lemma~\ref{lem:correlation}, and $\E_{\mathrm{path}}T_0^3(u,v)=\tr(P^kT_0^3)\le
\rho^ka_3$.
\end{proof}

\subsection{Endpoint escapes and the proof of Theorem~\ref{thm:unimod}}\label{sec:conclusion}

The last ingredients bound the deformed row sums from below near the corridor ends. Their proofs are
in Appendix~\ref{app:deformation}.

\begin{lemma}[{Comparison along a path; site form of~\cite[Lemma~7.9]{OAINU}}]\label{lem:endpoint}
If a simple path in $D$ joins $b$ to $z$ and has length $l$, then
$s^D_t(b)\ge e^{-t(l+1)c_k}p^ls^D_t(z)$.
\end{lemma}

\begin{lemma}[{Smoothing; site form of~\cite[Lemma~8.2]{OAINU}}]\label{lem:smoothing}
$(P^lT_0)(a,b)\le\sqrt{c_\sigma p}\,\rho^l\le\sqrt{c_\sigma}\,\rho^l$ for all vertices $a,b$ and $l\ge0$.
\end{lemma}

\begin{lemma}[{Two endpoint escapes; site form of~\cite[Lemma~8.1]{OAINU}}]\label{lem:escapes}
For every $\tau>0$ there are $J,C_1,k_0,b_*>0$, depending only on $G$ and $\tau$, such that for every
$p_c/2\le p<p_c$, $k\ge k_0$ and $R\ge1$, a set of raw paths of $\E_{\mathrm{path}}$-probability at least
$b_*$ has $\ell_w\ge3$ and admits, from each of $u$ and $v$, a simple path in $D_w$ of length at most
$j=J+\lceil C_1\log((k+1)R)\rceil$ to a vertex $z$ with
\[
\sum_{b\in\Nb[\Nb[I_w]]}T_0(z,b)\le\tau/R.
\]
\end{lemma}

For Lemma~\ref{lem:escapes} the escape must stay in $D_w=V\setminus(\Nb[I_w]\setminus\{u,v\})$, so the
avoidance event of~\cite[Section~8]{OAINU} is replaced by a site avoidance event: every escape vertex
other than the start is at graph distance at least $2$ from every raw-path vertex other than the start.
Each point collision in the bond estimates becomes membership in a neighbourhood $\Nb[x]$, at a cost of a
factor at most $d+1$, and the remaining choices of constants are those of~\cite{OAINU}.

The proof of Theorem~\ref{thm:unimod} is that of~\cite[Theorem~2.6]{OAINU} in~\cite[Section~9]{OAINU},
with the site lemmas above; it is given in Appendix~\ref{app:conclusion}. Suppose that $T_{p_c}$ is
unbounded, and let $\delta=p_c-p$. Sprinkling (Lemma~\ref{lem:sprinkling}) forces $m_0\ge c\delta^{-1}$,
and Propositions~\ref{prop:susceptibility} and~\ref{prop:trace} make $R=\chi_0^+/m_0$ and $a_3$ subpower
in $\delta$. A row comparison from Lemma~\ref{lem:endpoint}, the escapes of Lemma~\ref{lem:escapes} and
the deletion estimate keep $s^{D_w}_t(u)s^{D_w}_t(v)$ of order $\chi_t^2$ on a positive proportion of raw
paths, up to a factor polynomial in $kR$. For a corridor length $k=o(\log(1/\delta))$ chosen from
$\rho<1$, Proposition~\ref{prop:norm} keeps $m_t\ge m_0/2$ up to time $t_*=(kR)^{C_2+2}/m_0$, while
Proposition~\ref{prop:decrease} gives $-\chi_t'\ge c(kR)^{-C_2}\chi_t^2$; integrating, $\chi_{t_*}$ would
be smaller than the bound $m_{t_*}\le c_\sigma\chi_{t_*}$ allows. The site changes in this deduction are
the constant $C_{\mathrm{del}}$ in the choice of $\tau$, the factor $e^{-2tc_k}$ of
Proposition~\ref{prop:decrease}, the lower bound $a_3\ge(p_c/2)^3$ in place of $a_3\ge1$, and the constant
$1/d^2$ in the sprinkling bound.

\section{Nonunimodular automorphism groups}\label{sec:nonunimod}

This section proves Theorem~\ref{thm:b8}. Parts~(2) and~(3) follow from part~(1) by Hutchcroft's
operator bound, which is model-free (Section~\ref{sec:cocycle-main}). Part~(1), the strict inequality
$p_c<p_c(\lambda)$ for the site tilted susceptibility, is the quasi-transitive form of Tran and Nguyen's
\cite[Proposition~5.5]{TN26}. We obtain it by running~\cite[Section~5]{TN26} on a quasi-transitive graph.
The steps that use vertex-transitivity are replaced with the help of the devices of
Section~\ref{sec:b8-devices}; the full list of replacements is in Appendix~\ref{app:b8}. Every other
step of~\cite[Section~5]{TN26} is used as written, so this case inherits the correctness of that
unrefereed preprint.

\subsection{The operator bound}\label{sec:cocycle-main}

Let $\Gamma\le\Aut(G)$ be quasi-transitive, with Hutchcroft's modular function
$\Delta=\Delta_\Gamma$~\cite[Section~2.1]{HutNU}. For a nonnegative kernel $\tau$ and $\lambda\in\R$
put $\chi_\lambda(u)=\sum_x\tau(u,x)\Delta(u,x)^\lambda$ and $\chi^*_\lambda=\sup_u\chi_\lambda(u)$.

\begin{lemma}[{Hutchcroft~\cite[Lemma~7.1]{HutNU}, \cite[proof of Theorem~2.9]{Hut19}}]
\label{lem:cocycle}
Let $G$ be connected and locally finite and $\Gamma\le\Aut(G)$ quasi-transitive. For every nonnegative
kernel $\tau$, every $\lambda\in\R$, $n\ge1$ and $v\in V$, $(\tau^n)(v,v)\le(\chi^*_\lambda)^n$. If
$\tau$ is also symmetric, then $\norm\tau_{2\to2}\le\chi^*_\lambda$.
\end{lemma}

For $\tau=T_p$ this is the first step of the proof of~\cite[Theorem~2.9]{Hut19}, which obtains
$\sup_vT_p^n(v,v)\le\chi_{p,\lambda}^n$ from the proof of~\cite[Lemma~7.1]{HutNU} and then the norm bound
from~\cite[Proposition~2.2]{Hut19}.\footnote{\cite[Lemma~7.1]{HutNU} is written for transitive $\Gamma$
and $n=3$. The reference in~\cite{Hut19} to~\cite[Theorem~1.11]{HutNU} corresponds to Theorem~1.8 in
arXiv:1711.02590v3, which is stated for transitive $\Gamma$, although Sections~3--6 there are written for
quasi-transitive $\Gamma$.} The telescoping of~\cite[(7.1)--(7.2)]{HutNU} uses only the cocycle identity
$\Delta(u,v)\Delta(v,w)=\Delta(u,w)$, valid for quasi-transitive $\Gamma$~\cite[Lemma~2.3]{HutNU}, and
$\tau\ge0$, so it holds for every nonnegative kernel and every $n$. For symmetric $\tau$, the Schur test with weight $w=\Delta(o,\cdot)^\lambda$, for which
$\sum_y\tau(x,y)w(y)=w(x)\chi_\lambda(x)\le\chi^*_\lambda w(x)$ by the cocycle identity, gives the norm
bound directly. Applied to the site kernel $T_p$, Lemma~\ref{lem:cocycle} gives
$\norm{T_p}\le\sup_u\chi_{p,\lambda}(u)$.

For vertex-transitive $G$, Theorem~\ref{thm:b8} follows from this bound and Tran and Nguyen's
tilted-threshold separation~\cite[Proposition~5.5]{TN26}; Appendix~\ref{app:cocycle} records the
deduction (Proposition~\ref{prop:vt}). The proof below does not use it, since it covers vertex-transitive
graphs too.

\subsection{The quasi-transitive setting}\label{sec:b8-setting}

From now on $G$ is infinite, connected, locally finite and quasi-transitive, $\Gamma=\Aut(G)$ is
nonunimodular, and $d$ is the maximal degree; every use of the common degree in~\cite[Section~5]{TN26}
is an upper bound and becomes $d$. A nonunimodular quasi-transitive automorphism group forces
nonamenability, since every quasi-transitive group of automorphisms of an amenable graph is
unimodular~\cite{SW90,Sal92}, \cite[Section~2.2]{Pei26b}; so $h_V(G)>0$, and $p_c<1$
(Appendix~\ref{app:b8-list}, item on $p_c<1$).

\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=2.6em]
\item \emph{Modular function.} $\Delta$ is diagonally $\Gamma$-invariant, satisfies
$\Delta(u,v)\Delta(v,w)=\Delta(u,w)$, and $\Delta(x,\cdot)$ is harmonic for simple random
walk~\cite[Lemma~2.3]{HutNU}; $\Gamma$ is unimodular if and only if $\Delta\equiv1$. Write
$h_v(z)=\log\Delta(v,z)$ for the raw height of $z$ relative to $v$, and $h(z)=h_o(z)$ for a fixed $o$, so
that $h_v(z)=h(z)-h(v)$. (The companion paper normalizes heights by $t_0$; here they are raw.)
\item \emph{The constants $t_0$ and $\delta_0$.} $t_0=\max_{x\sim y}\log\Delta(x,y)>0$ and
$\delta_0=\min\{|\log\Delta(x,y)|:x\sim y,\ \Delta(x,y)\ne1\}>0$; both are well defined because there are
finitely many edge orbits and $\Delta\not\equiv1$, that is, $\Gamma$ is nonunimodular. An edge changes $h$
by at most $t_0$.
\item \emph{Sloped and plateau vertices.} A vertex $y$ is \emph{sloped} if some neighbour $z$ has
$h(z)<h(y)$, and a \emph{plateau} vertex otherwise. By harmonicity a plateau vertex has all its
neighbours at its own height, and a sloped vertex also has a neighbour of strictly larger height.
Slopedness is $\Gamma$-invariant. Sloped vertices exist, since some edge has $\Delta\ne1$ and both its
endpoints are sloped. By quasi-transitivity $R_{\mathrm{sl}}:=\sup_y\operatorname{dist}(y,\text{sloped
set})<\infty$, and $R^*:=\max_{O}\sup_y\operatorname{dist}(y,O)<\infty$ over the orbits $O$.
\item \emph{Orbit weights.} $\mu$ is the measure of~\cite[Section~2.1]{HutNU} on the finite set of
orbits, and $\mu_{\min}=\min_O\mu(O)>0$.
\item \emph{Layers.} As in~\cite[(5.6)]{TN26}, an independent uniform offset $R_o\in[0,1)$ is
transported equivariantly by $R_v=R_o-h_o(v)/t_0\bmod1$, and
$L_j(v)=\{x:j+R_v-1<h_v(x)/t_0\le j+R_v\}$, $L_{m,n}(v)=\bigcup_{m\le j\le n}L_j(v)$. The exact shift
rule $u\in L_k(v)\Rightarrow L_j(u)=L_{j+k}(v)$ holds by the cocycle identity, and the joint law of the
configuration and the offset field is $\Gamma$-invariant. A path cannot skip a layer, and a path along
which $h$ is weakly monotone, going from $L_a(v)$ to height beyond $L_b(v)$, visits $L_b(v)$.
\end{enumerate}

We use the notation of~\cite[Section~5]{TN26}:
\begin{itemize}
\item $K_v=C_v$ is the open cluster of $v$, and $|K_v|_{v,\lambda}=\sum_{u\in K_v}\Delta(v,u)^\lambda$ for
$\lambda\in\R$;
\item $\widehat\Pp^v_p=\Pp_p(\,\cdot\mid v\text{ open})$, and $\widehat\Pp^{v,x}_p$ also conditions on $R_v=x$;
\item $X^{m,n}_j(v)=|\{x\in L_j(v):v\lr x\text{ in }L_{m,n}(v)\}|$;
\item a vertex $z$ is the \emph{peak} of a set $A\ni z$ if $h_z(u)<0$ for all $u\in A\setminus\{z\}$; $P_z$ is
the event that $z$ is the peak of its open cluster, and $P_v(s)$ the event that $v$ is the peak of the set
joined to it inside $L_{-s,\infty}(v)$;
\item $Q_{v;k,\ell,r}=\{v\nlr L_{\ell-1}(v)\text{ in }L_{-k-r-2,\infty}(v)\}$;
\item $\widehat\chi_{p,\lambda}=\chi_{p,\lambda}/p$ is the conditional tilted susceptibility
of~\cite[(5.13)]{TN26}.
\end{itemize}
The supremum $\widehat\E^{m,n}_p(j;a)$ of~\cite[(5.31)]{TN26} is used only in Appendix~\ref{app:b8} and is
defined there.

The two obstructions to running~\cite[Section~5]{TN26} on $G$ are these. First, the argument there
moves between layers along neighbours $z^\pm$ with $\log\Delta(z,z^\pm)=\pm t_0$; on a quasi-transitive
graph such neighbours need not exist, for instance at pendant vertices. Second, several estimates are
used uniformly in the root, and transports are applied at a fixed root; on a quasi-transitive graph
the lower bounds for peak events fail at plateau vertices, where $P_v$ forces $K_v=\{v\}$, so that
$\widehat\Pp(v\lr L_{-k}(v),\ P_v)=0$ for $k\ge1$.

\subsection{Devices}\label{sec:b8-devices}

\begin{lemma}[{Finite modifications~\cite[(F.1)]{Pei26b}}]\label{lem:Q0}
Let $0<p<1$, let $B\subseteq V$ be finite, and let $\Phi$ be a measurable map of configurations with
$\Phi(\omega)=\omega$ off $B$. Then $\Pp_p(A)\ge\min(p,1-p)^{|B|}\Pp_p(\Phi(\omega)\in A)$ for every event $A$.
The same holds with independent extra randomness, such as the offset field, that $\Phi$ does not change.
\end{lemma}

The first device replaces the neighbours $z^\pm$ by monotone paths of bounded length.

\begin{lemma}[{Monotone paths with a length bound; \cite[Lemma~F.1]{Pei26b} with lengths}]
\label{lem:Q1}
For every vertex $y$ and every $t>0$ there is a path from $y$ to a vertex $z$, of length at most
$L(t):=(\lceil t/\delta_0\rceil+1)(R_{\mathrm{sl}}+1)$, such that $h(z)\le h(y)-t$, $h$ is nonincreasing
along the path, and $h$ strictly decreases at its last step. The same holds with all inequalities
between heights reversed.
\end{lemma}

The proof (Appendix~\ref{app:b8-devices}) walks along a shortest path to a nearest sloped vertex, at
distance at most $R_{\mathrm{sl}}$; that path is level, since a step from a plateau vertex keeps $h$
unchanged. It then steps to a strictly lower neighbour, which lowers $h$ by at least $\delta_0$, and
repeats $\lceil t/\delta_0\rceil$ times.

The second steers a path into a prescribed orbit while controlling its heights; it replaces the uses of
transitivity that move a root into a given position.

\begin{lemma}[Orbit-targeted connectors]\label{lem:Q2}
There are constants $M_*$ and $H_*$ such that for every vertex $y$ and every orbit $O^*$:
\begin{itemize}
\item \textup{(down)} there is a path $y=y_0,\dots,y_m=q$ with $m\le M_*$, $q\in O^*$, $h(y_j)\le h(y)$
for all $j$, and $h(y)-H_*\le h(q)\le h(y)-t_0$;
\item \textup{(up)} there is a path with the mirrored properties: $q\in O^*$, $h(y_j)\ge h(y)$ for all
$j$, and $h(y)+t_0\le h(q)\le h(y)+H_*$.
\end{itemize}
\end{lemma}

The proof (Appendix~\ref{app:b8-devices}) applies Lemma~\ref{lem:Q1} with $t=(R^*+1)t_0$ and appends a
shortest path to $O^*$, of length at most $R^*$, along which $h$ changes by at most $R^*t_0$; so
$M_*=L((R^*+1)t_0)+R^*$ and $H_*=M_*t_0$ work.

The third replaces the one-layer buffer of~\cite[(5.1)]{TN26}: an exploration below a layer leaves the
layer above untested.

\begin{lemma}[First crossing]\label{lem:Q3}
Let $W\subseteq V$ be deterministic once the offset field is fixed, let $v\in W$, and explore the open
cluster $K$ of $v$ in the induced graph on $W$, testing boundary sites one at a time, as in the cluster
kernel~\cite[(5.36)]{TN26}.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item No site of $V\setminus W$ is tested, and conditionally on the exploration the labels of
$V\setminus W$ are i.i.d.\ uniform, by~\cite[(5.36)--(5.38)]{TN26} with $Q_{\mathrm{old}}=\varnothing$.
\item If $W=L_{-\infty,k}(v)$, every neighbour of $K$ outside $W$ lies in $L_{k+1}(v)$ and is adjacent to
$K\cap L_k(v)$.
\item If $W=L_{-\ell,\infty}(v)$, every neighbour of $K$ outside $W$ lies in $L_{-\ell-1}(v)$ and is
adjacent to $K\cap L_{-\ell}(v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The exploration queries only sites of $W$. For~(2)--(3), an edge changes $h$ by at most $t_0$, and the
layers have thickness exactly $t_0$.
\end{proof}

The fourth replaces the fixed-root tilted transport~\cite[(5.30)]{TN26} by an average over a random
root.

\begin{lemma}[Random-root conditioned tilted mass transport]\label{lem:Q4}
Let $F(x,y,\omega,R)\ge0$ be measurable and diagonally $\Gamma$-invariant, jointly with the
configuration $\omega$ and the equivariant offset field $R$, and suppose that $F$ vanishes unless both
$x$ and $y$ are open. Let $\rho\sim\mu$ be independent, and let $\widehat\E_\mu$ denote expectation over
$\rho$, the offset field, and $\omega$ under $\widehat\Pp^\rho$. Then
\begin{equation}\label{eq:Q4}
\widehat\E_\mu\sum_xF(\rho,x)=\widehat\E_\mu\sum_xF(x,\rho)\Delta(\rho,x).
\end{equation}
Moreover, $\sup_vQ(v)\le\mu_{\min}^{-1}\E_\mu Q(\rho)$ for every orbit-invariant $Q:V\to[0,\infty]$.
\end{lemma}

\begin{proof}
Multiply both sides of~\eqref{eq:Q4} by $p$. Each summand forces $\rho$ open, so the identity becomes
$\E\sum_xF(\rho,x)=\E\sum_xF(x,\rho)\Delta(\rho,x)$, which is the tilted mass-transport
principle~\cite[Proposition~2.2]{HutNU} applied to the diagonally invariant function
$(x,y)\mapsto\E F(x,y,\omega,R)$. This is the argument of~\cite{TN26} for~(5.30) there, with the fixed
root replaced by $\rho$. For the last assertion, a maximizing orbit has weight at least $\mu_{\min}$.
\end{proof}

The fifth compares quantities at different roots, so that finiteness or divergence at one root
transfers to all.

\begin{lemma}[Orbit comparability]\label{lem:Q5}
There is $c_5=c_5(G,p,\lambda)>0$ such that for all vertices $u,v$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\chi_{p,\lambda}(u)\ge c_5\chi_{p,\lambda}(v)$;
\item $\widehat\E^u[|K_u|^a_{u,\lambda}]\ge c_5\widehat\E^v[|K_v|^a_{v,\lambda}]$ for $0<a\le1$;
\item $\widehat M_{p,\lambda,\theta}(u)\ge c_5\widehat M_{p,\lambda,\theta}(v)$ for all $\theta>0$, where
$\widehat M_{p,\lambda,\theta}(v)=\widehat\E^v[1-e^{-\theta|K_v|_{v,\lambda}}]$ is the tilted magnetization.
\end{enumerate}
In particular, finiteness or divergence of each quantity does not depend on the root, and its supremum
over roots is a maximum over orbits.
\end{lemma}

All three quantities are orbit-invariant. The proof (Appendix~\ref{app:b8-devices}) moves the second root
into the orbit of $v$ at distance at most $R^*$ from $u$ and uses a path $\pi$ of length at most $R^*$
between them. Part~(a) is Hutchcroft's inequality $\chi(u)\ge T_p(u,v')\Delta^\lambda(u,v')\chi(v')$~\cite[proof
of Proposition~3.1]{HutNU}. For~(b) and~(c), on $\{\pi\text{ open}\}$ the two clusters coincide and the
cocycle identity relates their tilted sizes, and Harris's inequality gives the comparison;
$c_5=p^{R^*+1}e^{-|\lambda|t_0R^*}$ works, since $\min\{\Delta(u,v')^\lambda,1\}\ge e^{-|\lambda|t_0R^*}$.

The sixth transfers peak estimates to a sloped vertex. Put $F_j(v,x)=\widehat\E^{v,x}[X^{-\infty,\infty}_j
(v);\ P_v]$, as in~\cite[Auxiliary Lemma~5.G]{TN26}.

\begin{lemma}[Peak transfer]\label{lem:Q6}
Let $v_0$ be a sloped vertex and $0<p\le p_c$. There are $C_6$ and $J_6$ such that for every vertex $u$
and every $k\ge1$,
\[
\int_0^1F_{-k}(u,x)\,dx\le C_6\sum_{j=0}^{J_6}\int_0^1F_{-k-j}(v_0,y)\,dy.
\]
\end{lemma}

\begin{proof}
\emph{The connector $\sigma$.} Since $v_0$ is sloped, there is $\sigma=(v_0=\sigma_0,\sigma_1,\dots,
\sigma_s)$: first a step to a strictly lower neighbour, then the path of Lemma~\ref{lem:Q1} (down) with
$t=(2R^*+1)t_0$. So $h(\sigma_i)<h(v_0)$ for $i\ge1$, $h(\sigma_s)\le h(v_0)-t$, and $s\le1+L(t)$.

\emph{The path $\pi_u$.} For a vertex $u$, choose $g\in\Gamma$ with $\operatorname{dist}(u,g\sigma_s)\le
R^*$, and let $\pi_u$ be a shortest path from $u$ to $g\sigma_s$ followed by the reversal of $g\sigma$; its
endpoint is $w=gv_0$, in the orbit of $v_0$. Along the first segment $h\le h(u)+R^*t_0$;
$h(g\sigma_s)\ge h(u)-R^*t_0$, so $h(w)\ge h(u)-R^*t_0+t>h(u)+R^*t_0$; and along the reversed $g\sigma$
every vertex except $w$ lies strictly below $h(w)$. Hence $w$ is the unique highest vertex of $\pi_u$,
$0<h(w)-h(u)\le H_6:=(R^*+s)t_0$, and $|\pi_u|\le M_6:=R^*+s$.

\emph{The map.} Fix $u$ and $x$. Let $z\in K_u\cap L_{-k}(u)$. On $E_z=\{u\text{ open},\ P_u,\
z\in K_u\cap L^x_{-k}(u)\}$, let $\Phi$ open every site of $\pi_u$ and close every site of
$N(\pi_u)\setminus(K_u\cup\pi_u)$. The set $B=\pi_u\cup N(\pi_u)$ has at most $(d+1)(M_6+1)$ sites. After
$\Phi$, the open cluster of $w$ is exactly $K_u\cup\pi_u$: every open neighbour of $\pi_u$ lies in
$K_u\cup\pi_u$, and neighbours of $K_u$ off $\pi_u$ keep their states and were closed, being boundary
sites of $K_u$.

\emph{The peak.} The unique peak of the image cluster is $w$: $K_u$ lies at heights at most
$h(u)<h(w)$, and $\pi_u\setminus\{w\}$ lies strictly below $h(w)$. So $\Phi(E_z)\subseteq E'_z:=\{w\text{
open},\ P_w,\ z\in K_w\cap L_{-k-j}(w)\}$, where $j\in[0,J_6]$ is defined by $u\in L_{-j}(w)$; the
exact shift rule gives $L_{-k}(u)=L_{-k-j}(w)$, and $J_6:=\lceil H_6/t_0\rceil+1$.

\emph{The bound.} Lemma~\ref{lem:Q0} gives $\Pp(E_z)\le\min(p,1-p)^{-|B|}\Pp(E'_z)$. Sum over $z$ and
divide by $p$ on both sides; both events force their root open. Integrate over $x$: the induced offset at
$w$ is $R_w=x-h_u(w)/t_0=x+h_w(u)/t_0\bmod1$, a translation, which preserves Lebesgue measure. Orbit
invariance gives $F(w,\cdot)=F(v_0,\cdot)$ with the equivariant offsets. This proves the claim with
$C_6=\min(p,1-p)^{-(d+1)(M_6+1)}$.
\end{proof}

At a sloped vertex the one-layer comparison of peak moments of~\cite[Auxiliary Lemma~5.G]{TN26} holds in
its full range; at a plateau vertex it can fail at $j=-1$.

\begin{lemma}[{Quasi-transitive form of~\cite[Auxiliary Lemma~5.G]{TN26}}]\label{lem:5G}
At a sloped vertex $v$, for every $j\le-1$, $F_{j-1}(v,x)\le CF_j(v,x)$ and $F_{j+1}(v,x)\le CF_j(v,x)$.
At an arbitrary vertex $v$, the first inequality holds for $j\le-1$ and the second for $j\le-2$.
Consequently~\cite[(5.67)]{TN26} holds at sloped $v$ for $j\le-1$, and at every $v$ for $j\le-2$.
\end{lemma}

The proof (Appendix~\ref{app:b8-devices}) follows~\cite{TN26}, with the neighbours $z^\pm$ replaced by
paths of Lemma~\ref{lem:Q1} truncated at their first visit to the target layer; each path is opened, its
neighbours outside $K_v$ and the path are closed, and Lemma~\ref{lem:Q0} is applied to each marked vertex.
At a plateau vertex $P_v$ forces $K_v=\{v\}$, so $F_j=0$ for $j\le-1$ while $F_0>0$; this is why the case
$j=-1$ needs a sloped vertex.

\subsection{The surgery inequality at a sloped vertex}\label{sec:DT}

The decisive step of the critical analysis in~\cite[Section~5]{TN26} is the surgery
inequality~\cite[(5.76)]{TN26}, the site analogue of~\cite[Lemma~6.4]{HutNU}. It bounds a restricted
first moment, uniformly over roots, by a ratio of moments at one root. Its proof in~\cite{TN26} uses
transitivity in four places: the maximal-decrement neighbours used to leave the explored region, the
independence of a supremum from the root of the residual cluster, the fixed-root transport in the
downstream step~(5.113), and a denominator bound uniform in the root. We replace the first by
Lemmas~\ref{lem:Q3} and~\ref{lem:Q2}, the second by steering the residual root into a maximizing orbit,
the third by Lemma~\ref{lem:Q4}, and the fourth by evaluating at one sloped vertex.

\begin{proposition}[{Quasi-transitive form of~\cite[(5.76)]{TN26}}]\label{prop:DT}
There are integers $a_*\ge2$ and $C_p<\infty$, depending only on $G$ and $p$, such that the following
holds for every $0<p\le p_c$, every $k,r\ge0$ and every $\ell\ge2$. Put $S=k+\ell+r+a_*+1$ and let
$N_\ell(v)$ be the event that the open cluster $A$ of $v$ in the induced graph on $L_{-\ell,\infty}(v)$
has a neighbour in $L_{-\ell-1}(v)$. For every $(v,x)$ with
$\widehat\Pp^{v,x}(N_\ell(v)\cap P_v(S))>0$,
\[
\sup_{v',x'}\widehat\E^{v',x'}\bigl[X^{-k-r,0}_{-k}(v');\ Q_{v';k,\ell+1,r+a_*}\bigr]
\le C_p\,\frac{\sum_{i=1}^{a_*+1}\widehat\E^{v,x}\bigl[X^{-S,0}_{-k-\ell-i}(v)\bigm|P_v(S)\bigr]}
{\widehat\Pp^{v,x}\bigl(N_\ell(v)\bigm|P_v(S)\bigr)}.
\]
\end{proposition}

Compared with~\cite[(5.76)]{TN26}, the left side has the slack parameters $(\ell+1,r+a_*)$, the right
side sums $i\in[1,a_*+1]$ at depth $S$, $N_\ell(v)$ replaces $\{v\lr L_{-\ell}(v)\}$, and the infimum over
$(v,x)$ is restricted to positive denominators. The first three are bounded shifts, absorbed downstream;
the last is harmless, because the downstream use needs one $(v,x)$. These are the quasi-transitive
features of~\cite[(6.19)]{HutNU}.

\paragraph{The two new steps.} The proof (Appendix~\ref{app:DT}) follows~\cite{TN26} with the new indices,
except for two steps. Let $O^*$ be an orbit attaining the left side, which is a maximum over the finitely
many orbits. First, the proof explores the open cluster $A$ of $v$ in $L_{-\ell,\infty}(v)$ with its tested
boundary, keeps the outcomes on which $v$ is the peak of $A$ and $A$ has a neighbour $q_1\in
L_{-\ell-1}(v)$, and descends from $q_1$ along a connector of Lemma~\ref{lem:Q2} (down) to a vertex $q\in
O^*$. Every site of the connector lies at height at most $h(q_1)$, hence in the untested region
$L_{-\infty,-\ell-1}(v)$ (Lemma~\ref{lem:Q3}), and $q\in L_{-\ell-a}(v)$ for some $a\in[2,a_*]$; this
replaces the maximal-decrement neighbours of~\cite[(5.77)]{TN26}. Second, the surgery opens the connector
and closes its neighbours outside $A$, the tested boundary, the residual cluster $C_q$ of $q$ and the
connector, changing at most $(d+1)M_*$ coordinates. As the connector lies strictly below the explored
region, opening it attaches $A$ only to $C_q$, which on the event considered does not reach the heights at
least $h(v)$, so $v$ stays the peak. Because $q\in O^*$, the residual moment at $q$ dominates the moment
$\widehat\E^{q,y}[X^{-k-r,0}_{-k}(q);\ Q_{q;k,\ell+1,r+a_*}]$ for every offset $y$, and the supremum of these
over $y$ is the left side itself; this replaces the transitivity that makes the residual
supremum independent of the root in~\cite{TN26}.

Downstream, Proposition~\ref{prop:DT} is
applied at a sloped vertex $v_0$, where, for every $\zeta>0$ and some $c_\zeta>0$, the critical
peak-survival bound
\begin{equation}\label{eq:591}
\inf_x\widehat\Pp^{v_0,x}_{p_c}\bigl(v_0\lr L_{-k}(v_0),\ P_{v_0}\bigr)\ge c_\zeta
e^{-t_0(\alpha^s_{p_c}-1+\zeta)k}
\end{equation}
holds by the argument of~\cite[(5.85)--(5.91)]{TN26} at $v_0$, whose subcritical input is supplied at
sloped vertices by Lemmas~\ref{lem:Q6} and~\ref{lem:5G}. Here $\alpha^s_p$ is the \emph{height
exponent}: the exponential decay rate in $t$ of the probability that an open root is joined to the
vertices at height at least $t$ above it inside the vertices at height at least its own
(Appendix~\ref{app:b8-list}).

\subsection{Proof of Theorem~\ref{thm:b8}}\label{sec:b8-proof}

\emph{Part~(1).} Appendix~\ref{app:b8} runs~\cite[Section~5]{TN26} in the present setting. With the
devices above, it proves the inputs of~\cite[Proposition~5.5]{TN26} on $G$: the divergence of tilted
moments at $p_c(\lambda)$ at every root, the critical fractional estimate~\cite[(5.34)]{TN26} uniformly
in the root and offset, the first-moment identities~(5.59)--(5.60), and the lower bound~(5.73) there.
The proof of~\cite[Proposition~5.5]{TN26} then gives $p_c<p_c(\lambda)$ for $0<\lambda<1/2$, and, as
there, at $\lambda=1/2$. In place of the fixed-root symmetry used there, the averaged symmetry of
Lemma~\ref{lem:Q4} together with Lemma~\ref{lem:Q5}(a) gives $p_c(\lambda)=p_c(1-\lambda)$, and
Cauchy--Schwarz gives $p_c(\lambda)\le p_c(1/2)$; so $p_c<p_c(\lambda)\le p_c(1/2)$ for $0<\lambda<1$.
Finally $p_t(G,\Gamma)=p_c(1/2)$: if $\sup_u\chi_{p,\lambda}(u)<\infty$ for some $\lambda$, the averaged
symmetry gives finiteness of $\chi_{p,1-\lambda}$ at $\rho$, hence at every root by
Lemma~\ref{lem:Q5}(a), and Cauchy--Schwarz bounds $\chi_{p,1/2}(u)$ by
$(\chi_{p,\lambda}(u)\chi_{p,1-\lambda}(u))^{1/2}$; the reverse inequality is trivial.

\emph{Part~(2).} The kernel $T_p$ is nonnegative and symmetric, so Lemma~\ref{lem:cocycle} gives
$\norm{T_p}\le\sup_u\chi_{p,\lambda}(u)$. For $p<p_t$, $\chi_{p,1/2}$ is finite at every root and its
supremum is a maximum over orbits (Lemma~\ref{lem:Q5}(a)), so $T_p$ is bounded and $\ptwo\ge p_t$. The
bound $\ptwo\le p_u$ is Lemma~\ref{lem:threshold-order}.

\emph{Part~(3).} By part~(1) there is $p'>p_c$ with $\sup_u\chi_{p',1/2}(u)<\infty$, and monotonicity in
$p$ gives $\sup_u\chi_{p_c,1/2}(u)<\infty$; part~(2) bounds $\norm{T_{p_c}}$. The supremum identity is
Lemma~\ref{lem:passage}.
\qed

\section{Discussion}\label{sec:discussion}

\paragraph{Where nonamenability enters the unimodular case.} On an amenable quasi-transitive graph
$p_c=p_u$, so an argument that ran unchanged there would prove a false statement. In the unimodular
case nonamenability enters through $\rho=\norm P<1$ (Lemma~\ref{lem:walk}) and through $p_c<1$. The
decisive uses are those of $\rho<1$: the starting map of Lemma~\ref{lem:initial} needs $H>1$, that is,
an endpoint kernel of norm less than one; the norm loss $2t\rho^km_0^2$ of Proposition~\ref{prop:norm}
and the error $\rho^ka_3$ of Proposition~\ref{prop:decrease} need decay in $k$; the smoothing and escape
estimates of Lemmas~\ref{lem:smoothing}--\ref{lem:escapes} need $\rho^l\to0$; and the choice of $k$ in
the proof of Theorem~\ref{thm:unimod} uses $\log(1/\rho)>0$. On an amenable unimodular quasi-transitive
graph every invariant finite-range stochastic kernel on an orbit has norm one, by testing against
F\o lner sets with column sums one (Lemma~\ref{lem:MTP}), so $H=0$ for every local endpoint map and
Proposition~\ref{prop:efficient} fails there; the moment argument then has no input. None of the site changes, namely the Russo remainder, the degree-dependent
constants, the deleted domains $V\setminus\Nb[A]$, junction rejection, the pruning lemma, joint restoration
in the second moment, the induced corridors and the site avoidance event of Lemma~\ref{lem:escapes},
touches these uses; each changes only
graph-dependent constants or the deleted set.

\paragraph{Where nonunimodularity enters.} If $\Aut(G)$ is unimodular, then $\Delta\equiv1$,
$\chi_{p,\lambda}=\chi_p$ for every $\lambda$, and $p_t=p_c$, so the conclusion $p_c<p_t$ of
Theorem~\ref{thm:b8}(1) is false; for amenable graphs it must be, since $p_c=\ptwo=p_u$ there. The
argument of Section~\ref{sec:nonunimod} uses nonunimodularity in four places: $t_0>0$ and $\delta_0>0$,
for every connector and layer argument; the existence of sloped vertices, for Lemma~\ref{lem:Q6}; the
tilt in~\cite[Proposition~5.5]{TN26}, which compares the divergence of a tilted moment at $p_c(\lambda)$
with the upward decay $e^{-(t_0-\zeta)k}$ of~\cite[(5.34)]{TN26}; and the lower bound $\alpha^s_{p_c}\ge1$
of~\cite[(5.73)]{TN26} for the height exponent of~\eqref{eq:591}. This bound comes from the tilted symmetry $\widehat\chi_{p,1}=\widehat\chi_{p,0}$ and is
the source of the asymmetry between upward and downward crossings. The argument does not need $G$ to be
non-vertex-transitive: for vertex-transitive $G$ every vertex is sloped, $\mu$ is a point mass,
and the argument reduces to~\cite[Section~5]{TN26}.

\paragraph{The full nonuniqueness interval.} Theorem~\ref{thm:main}(3) gives one interval
$[p_1,p_2]$. H\"aggstr\"om, Peres and Schonmann prove that, for bond percolation on every infinite,
locally finite, connected, quasi-transitive graph, in the standard coupling almost surely
$N(p)=\infty$ for all $p\in(p_c,p_u)$~\cite[Theorem~1.3]{HPS99}, and they state that their results and
proofs may be adapted to site percolation~\cite[Section~1]{HPS99}. With that adaptation, which we have
not checked, Theorem~\ref{thm:main}(2) gives infinitely many infinite site clusters simultaneously for all
$p\in(p_c,p_u)$.

\paragraph{Scope.} The bond paper also deduces mean-field critical behaviour and exponential
connectivity below $\ptwo$ from the operator bound~\cite[Corollary~1.3]{OAINU}. We have not checked the
site forms of those deductions, and claim none of them.

\appendix
\section{Proofs of the site tools and of the bond corollary}\label{app:tools}

This appendix proves the statements of Section~\ref{sec:tools}, which are site adaptations of the
corresponding lemmas of~\cite[Section~2]{OAINU}, writing out every changed step, and then
Corollary~\ref{cor:bond}.

\subsection{The site tools}

\begin{proof}[Proof of Lemma~\ref{lem:crit-finite}]
An open self-avoiding path with $n+1$ sites from $x$ has probability at most $d^np^{n+1}$, so there is
no infinite cluster when $pd<1$. For the upper bound, the number of connected sets of size $n$
containing $x$ is at most $d^{2n}$~\cite[Lemma~2.2]{OAINU}. If $C_x=A$ then $\partial A$ is closed and
$|\partial A|\ge h_Vn$, so $\Pp_p(|C_x|<\infty)\le(1-p)+\sum_{n\ge1}d^{2n}(1-p)^{h_Vn}<1$ for $p$ near
$1$. As in~\cite[Lemma~2.2]{OAINU}, $|B(x,r+1)|\ge(1+h_V)|B(x,r)|$, so $G$ has exponential growth, and
with $p_c<1$ the site theorem~\cite[Theorem~1.1(2)]{Pei26b} gives no infinite cluster at $p_c$.
Countability gives all vertices at once, and a cluster in an induced subgraph lies inside a full-graph
cluster.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:tools}]
Harris's inequality~\cite{Har60} and the van den Berg--Kesten inequality~\cite{vdBK85}: the proofs
quoted in~\cite[Lemma~2.3]{OAINU} are for an arbitrary finite product of Bernoulli bits followed by
exhaustion, and apply verbatim to vertex bits. For the tree bound, on the event take a simple open path
$\pi$ from $x$ to $y$ in $D$ and a simple open path from $z$ to $x$, and let $w$ be its first vertex
on $\pi$. The three sets $\pi[x,w]$ (which contains $w$), $\pi(w,y]$ and the part of the $z$-path
strictly before $w$ are pairwise disjoint sets of open vertices. The second is empty if and only if
$w=y$, and otherwise it is an open path from a neighbour of $w$ to $y$; likewise for $z$. A union over
$w$ and the two neighbours, and the van den Berg--Kesten inequality, give
$\Pp\le\sum_wT(x,w)(I+\Adj T)(w,y)(I+\Adj T)(w,z)$, and~\eqref{eq:H} gives~\eqref{eq:tree}. Summing
over $y,z$ gives $\E_ps_x^2\le\kappa_p\chi_{\max}^3$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:threshold-order}]
The proof of~\cite[Lemma~2.4]{OAINU} applies verbatim. Under almost sure uniqueness at $p$, some
vertex has $\Pp_p(|C_x|=\infty)>0$, by countability. Harris's inequality with the event that the
finitely many sites of a fixed path from $x$ to $y$ are open makes this positive at every vertex, and
the finitely many types give $\inf_x\theta_x=\theta>0$. Uniqueness and Harris's inequality give
$T_p(x,y)\ge\Pp_p(x\lr\infty,\ y\lr\infty)\ge\theta^2$, so $\ip{\1_F}{T_p\1_F}\ge\theta^2|F|^2$ for
finite $F$, and $T_p$ is unbounded. The site kernel $T_p$ is entrywise increasing in $p$, so the
parameters with bounded $T_p$ form a downward interval, and $\ptwo\le p_u$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sharpness}]
Finiteness of $\chi_x(p)$ for $p<p_c$ is site sharpness on quasi-transitive
graphs~\cite[Theorem~2]{AV08}, \cite[Corollary~8.3]{Pei26b}; the abstract of~\cite{AV08} states that
its results apply to site as well as bond percolation. Since $\chi_x(p)$ depends only on the orbit of
$x$, $\chi_{\max}(p)$ is a maximum over finitely many orbits and is finite. The second moment is Lemma~\ref{lem:tools}. For the lower comparison, along a path
$x=z_0,\dots,z_l=y$, $\chi_x\ge\E[|C_y|\1\{z_0,\dots,z_{l-1}\text{ open}\}]\ge p^l\chi_y$ by Harris's
inequality. Positive semidefiniteness: $\sum_{x,y}\bar f(x)T(x,y)f(y)=\E\sum_C|\sum_{x\in C}f(x)|^2$, the
sum over open clusters, which is consistent with $T(x,x)=\Pp(x\text{ open})$. The rest is as
in~\cite[Lemma~2.10]{OAINU}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:russo}]
\emph{Finite domain.} In a finite induced $\Lambda$ the event $\{x\lr y\text{ in }\Lambda\}$ is
increasing in finitely many site bits, and finite-product differentiation gives
$\frac d{dp}\Pp=\sum_v\Pp(v\text{ pivotal})$. Pivotality of $v$ does not depend on $\omega_v$, so
$\Pp(v\text{ pivotal})=(1-p)^{-1}\Pp(v\text{ closed},\ v\text{ pivotal})$. A closed $v$ is pivotal if
and only if $x\nlr y$ and both $x,y$ lie in the cluster of $v$ after opening it, that is, $x,y\in
\widehat C^\Lambda_v$. This is~\eqref{eq:russo-a} in $\Lambda$, with each closed pivotal site counted
once.

\emph{Splitting.} Consider first $v\notin\{x,y\}$. Then $x\in C_a$ and $y\in C_b$ with $a,b\sim v$, so
$x,y$ are open, $C_x\ne C_y$ and $v\in\partial C_x\cap\partial C_y$. Conversely, every $v\in\partial
C_x\cap\partial C_y$ with $C_x\ne C_y$ nonempty is closed and pivotal. This gives $K^c$. The terms $v=x$
and $v=y$ give $R$; when $x=y$ they are one term, equal to $\Pp(x\text{ closed})=1-p$. For $x\ne y$, the
event $\{x\text{ closed},\ y\in\widehat C_x\}$ requires $y\in C_a$ for some $a\sim x$, so its probability
is at most $(\Adj T)(x,y)$; hence the bound on $R$.

\emph{Majorant.} $\1\{x,y\in\widehat C_v,\ x\nlr y\}\le(\delta_{xv}+\sum_{a\sim v}\1\{x\in C_a\})
(\delta_{yv}+\sum_{b\sim v}\1\{y\in C_b\})$, and when $x\in C_a$, $y\in C_b$ and $C_a\ne C_b$ the two
clusters are disjoint witnesses, so the van den Berg--Kesten inequality gives
$(1-p)T'(x,y)\le\sum_v(I+T\Adj)(x,v)(I+\Adj T)(v,y)$.

\emph{Exhaustion.} Fix $[p',p'']\subset(0,p_1]$ with $p_1<p_c$. For $\Lambda_n\uparrow V$, the indicator
$\1\{v\text{ closed},\ x,y\in\widehat C^{\Lambda_n}_v,\ x\nlr y\text{ in }\Lambda_n\}$ converges pointwise
to its full-graph version: finite open paths witness membership in $\widehat C_v$, and connection in $V$
is eventually witnessed in $\Lambda_n$. The summands are dominated by
$(I+T_{p_1}\Adj)(x,v)(I+\Adj T_{p_1})(v,y)$, which is summable in $v$ and $y$, with row sums at most
$(1+d\chi_{\max}(p_1))^2$. Dominated convergence passes the integrated identity to $V$.

\emph{Operator norm.} From here the proof of~\cite[Lemma~2.11]{OAINU} applies verbatim with the majorant
$(1-p_1)^{-1}(I+T_{p_1}\Adj)(I+\Adj T_{p_1})$ in place of the bond majorant: row differentiation in
$\ell^1$, finitely many row types, invariance, symmetry and the row and column bound.

\emph{The identity~\eqref{eq:russo-c}.} Summing~\eqref{eq:russo-a} over $y$, which the same domination
justifies, gives $(1-p)\chi'_x=\sum_v\E[\1\{v\text{ closed},\ x\in\widehat C_v\}(|\widehat C_v|-s_x)]$. If
$x\in C_a\subseteq\widehat C_v$, the $y\in\widehat C_v$ with $y\nlr x$ are those of
$\widehat C_v\setminus C_x$; if $x=v$ is closed, $s_x=0$. Lemma~\ref{lem:MTP} with the nonnegative mass
$m(x,v)=\E[\1\{v\text{ closed},\ x\in\widehat C_v\}(|\widehat C_v|-s_x)]$ moves the root to $v$:
$(1-p)\chi'=[\E\1\{o\text{ closed}\}\sum_{x\in\widehat C_o}(|\widehat C_o|-s_x)]=[\E\1\{o\text{
closed}\}(|\widehat C_o|^2-\sum_in_i^2)]$. Finally $(1+\sum_in_i)^2-\sum_in_i^2=1+2N_o+Q_o$.

\emph{The bounds~\eqref{eq:russo-d}.} $Q_o\ge0$, and $\E[\1\{o\text{ closed}\}N_o]\le\sum_{a\sim o}
\chi_a\le d\chi_{\max}$.
\end{proof}

For comparison with the bond quantity, $Q_o\le\sum_{b,c\sim o}s_bs_c\1\{C_b\ne C_c\}\le(d^2/4)Q_o$, since
each cluster $i$ is met by $m_i$ neighbours of $o$ and $m_im_j\le d^2/4$.

\begin{proof}[Proof of Lemma~\ref{lem:sprinkling}]
Take independent site fields $\omega_1\sim\Pp_p$ and $\omega_2\sim\Pp_a$; their union has law
$\Pp_{p+(1-p)a}$. On a simple union-open path $x=z_0,\dots,z_n=y$, let $s_1,\dots,s_j$ be its
$\omega_1$-closed vertices in order; they are $\omega_2$-open. The maximal $\omega_1$-open segments
between them are pairwise disjoint $\omega_1$-open witnesses. The segment before $s_1$ is empty
($x=s_1$) or joins $x$ to a neighbour of $s_1$, with kernel $I+T_p\Adj$. A segment between $s_r$ and
$s_{r+1}$ is empty ($s_r\sim s_{r+1}$) or joins a neighbour of $s_r$ to a neighbour of $s_{r+1}$, with
kernel $\Adj+\Adj T_p\Adj=\Adj(I+T_p\Adj)$. The final segment gives $I+\Adj T_p$. Independence of
$\omega_2$ at the distinct $s_r$ gives $a^j$, and the van den Berg--Kesten inequality in $\omega_1$ gives
the product; extra terms only increase the bound. For the norms, $\norm{I+T_p\Adj}\le1+d\norm{T_p}$ and
$\norm{\Adj(I+T_p\Adj)}\le d(1+d\norm{T_p})$, so the series converges when $ad(1+d\norm{T_p})<1$. If
$p_c<1$, a positive such $a$ exists at $p=p_c$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:passage}]
The proof of~\cite[Lemma~9.2]{OAINU} applies verbatim: finite-domain site connection probabilities are
polynomials in $p$, and connectivity is an increasing union of finite-domain events, so
$T_p(x,y)\uparrow T_{p_*}(x,y)$ as $p\uparrow p_*$, and the bilinear-form argument there is
model-free.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:coupled}]
We follow~\cite[Proposition~9.3]{OAINU}. Let $N_{12}$ be the number of $p_2$-clusters containing an
infinite $p_1$-cluster. Every automorphism-invariant event of the label field has probability zero or
one, by approximation with finite-coordinate events of vertex labels and an automorphism moving their
support off itself; so $N_{12}$ is almost surely a constant, which is positive since $p_1>p_c$.

\emph{$N_{12}\ne1$.} Put $\theta(x)=\Pp_{p_1}(|C_x|=\infty)$. Some $\theta(x)$ is positive, and
$\theta(x)\ge p_1^l\theta(y)$ along an open path of length $l$ by Harris's inequality, so
$\theta_*=\inf_x\theta(x)>0$ by the finitely many types. If $N_{12}=1$, Harris's inequality gives
$T_{p_2}(x,y)\ge\theta_*^2$, contradicting boundedness as in Lemma~\ref{lem:threshold-order}.

\emph{$N_{12}$ is not a finite $n\ge2$.} By countability there are fixed $x,y$ which, with positive
probability, lie in infinite $p_1$-clusters in distinct $p_2$-clusters. Replace the labels of the
vertices of a fixed finite path from $x$ to $y$, endpoints included, by independent uniforms on
$[0,p_1]$. The modified law is absolutely continuous with respect to the original, and the modification
only opens sites at both parameters. Opening finitely many sites, each adjacent to at most $d$ old
clusters, joins only finitely many old clusters into any new cluster, so every infinite new
$p_1$-cluster contains an infinite old one; every old counted $p_2$-cluster lies in a counted new one;
and old $p_2$-clusters only merge. The two distinguished counted clusters merge, so the new count is at
most $n-1$, contradicting absolute continuity. Hence $N_{12}=\infty$ almost surely.

\emph{Simultaneity.} On this event choose an infinite $p_1$-cluster in each of infinitely many distinct
counted $p_2$-clusters. For every $p\in[p_1,p_2]$ their containing $p$-clusters are infinite and
distinct, because their $p_2$-clusters are distinct.
\end{proof}

\subsection{Bond percolation: proof of Corollary~\ref{cor:bond}}\label{app:bond}

\begin{proof}[Proof of Corollary~\ref{cor:bond}]
Let $L=L(G)$ be the line graph: its vertices are the edges of $G$, loops and parallel copies
included, and two distinct edges are adjacent when they share an endpoint. Let $d$ be the maximal
number of edges at a vertex of $G$. Then $L$ is infinite, connected and locally finite, and
automorphisms of $G$ act on $L$ with finitely many orbits, because every edge contains a vertex from
a finite set of orbit representatives, each of which lies in at most $d$ edges. For a finite nonempty
$F\subseteq V(L)$, let $W$ be the set of endpoints of edges in $F$. Each vertex $y\in\partial W$ is
joined by an edge $g$ to some $w\in W$; the edge $g$ is not in $F$, since its endpoint $y$ is not in
$W$, and $g$ shares $w$ with an edge of $F$. Distinct $y$ give distinct $g$, so
$|\partial_LF|\ge|\partial W|\ge h_V(G)|W|\ge(h_V(G)/d)|F|$, as $|F|\le d|W|$. Hence $h_V(L)>0$.

Bond percolation on $G$ with edge labels is site percolation on $L$ with the same labels. The open
clusters of $L$ are the edge sets of the bond clusters that contain an edge, and a bond cluster is
infinite if and only if its edge set is, by local finiteness. Hence the numbers of infinite clusters
agree for every configuration, so $p_c$ and $p_u$ agree, and~(3) for bond percolation on $G$ is~(3)
of Theorem~\ref{thm:main} for $L$. For the two-point kernels, $x\lr y$ in bond percolation on $G$
means $x=y$, or some open edge $e\ni x$ and some open edge $f\ni y$ lie in one open cluster of $L$.
With the incidence kernel $B(x,e)=\1\{x\in e\}$ this gives, entrywise,
\[
T_p^{\mathrm{bond}}\le I+B\,T_p^{\mathrm{site},L}B^*,\qquad\norm{B}^2=\norm{BB^*}\le2d,
\]
since $\sum_y(BB^*)(x,y)=\sum_{e\ni x}|e|\le2d$. Theorem~\ref{thm:main}(1) for $L$ therefore bounds
$T^{\mathrm{bond}}_{p_c}$, and~(2) for $L$ gives $\ptwo^{\mathrm{bond}}(G)\ge\ptwo^{\mathrm{site}}(L)>
p_c$. The inequality $\ptwo^{\mathrm{bond}}\le p_u^{\mathrm{bond}}$ is~\cite[Lemma~2.4]{OAINU}, and the
supremum identity is~\cite[Lemma~9.2]{OAINU}.
\end{proof}

\section{Proofs for Section~\ref{sec:goodness}}\label{app:goodness}

\subsection{Proof of Lemma~\ref{lem:cut}}\label{app:cut}

(1) A path from $x$ to $y$ avoiding $z$ would put $x$ and $y$ in one component of $H\setminus\{z\}$.
For the order, let $u,v$ both meet every path from $x$ to $Y$, and suppose that $u$ precedes $v$ on a
simple path $\gamma$ from $x$ to $y\in Y$ and $v$ precedes $u$ on a simple path $\gamma'$ from $x$ to
$y'\in Y$. Then $\gamma$ from $x$ to $u$ avoids $v$, and $\gamma'$ from $u$ to $y'$ avoids $v$, since
$v$ comes before $u$ on $\gamma'$. Their concatenation is a walk from $x$ to $Y$ avoiding $v$, which
contains a path from $x$ to $Y$ avoiding $v$, a contradiction. Equivalently, the cut vertices separating
$x$ from $y$ are the cut-vertex nodes strictly inside the path from $x$ to $y$ in the block--cut tree.

(2) Let $z$ separate $x$ from $y$. If $z=w$ it is the $+1$. Otherwise, if $z$ separated neither $x$ from
$w$ nor $w$ from $y$, paths $x\to w$ and $w\to y$ avoiding $z$ would give an $x$--$y$ walk avoiding $z$.
Since $z\notin\{x,y,w\}$, it is counted in $\piv_H(x,w)$ or in $\piv_H(w,y)$.

(3) Let $z\notin R$ separate $x$ from $y$ in $H$. Every $x$--$y$ path in $H''$ is an $x$--$y$ path in
$H$, so it contains $z$; since $H''$ is connected and contains $x$ and $y$, such a path exists, so
$z\in H''$, and $z$ separates $x$ from $y$ in $H''$. At most $|R|$ of the separating vertices lie in $R$.

(4) In the block--cut tree, the path from $z_t$ to $z_{t'}$ is a subpath of the path from $x$ to $y$,
and the cut-vertex nodes strictly inside it are $z_{t+1},\dots,z_{t'-1}$ for $t<t'$. These separate
$z_t$ from $z_{t'}$.

(5) Separating vertices are distinct and exclude $x$ and $y$.
\qed

\subsection{Proofs of Lemmas~\ref{lem:marked} and~\ref{lem:radius}}\label{app:marked}

\begin{proof}[Proof of Lemma~\ref{lem:marked}]
\emph{First moment.} Explore $C^D_x$ in a fixed, mark-independent order: query $\omega_x$; while some
discovered open vertex has an unqueried neighbour in $D$, query the first such neighbour in a fixed
order. Test the mark of each newly discovered open vertex immediately, and stop at the first mark or
when the cluster is exhausted ($x$ closed counts as exhausted). No vertex is queried twice. The
procedure terminates almost surely: if $C^D_x$ is infinite, its discovery sequence is infinite and the
independent marks give a mark almost surely. Let $T$ be the number of site queries and $N$ the number of
open vertices discovered when it stops. Conditionally on $\omega$, the discovery order of $C^D_x$ is
fixed, and $N$ is a geometric($h$) variable stopped at $|C^D_x|$; on $E$ it is that variable conditioned
to be at most $|C^D_x|$. In both cases its mean is at most $1/h$. Each discovered open vertex causes at
most $d$ further queries, so $T\le1+dN$, and $\E T\le(d+1)/h$ and $\E[T\mid E]\le(d+1)/h$.

Let $Z=\sum_{v\text{ queried}}(\omega_v-p_c)$ and $Q_v=\1\{v\text{ queried}\}$. The variable $Q_v$ is a
function of the marks and of the bits queried before $v$, so it is measurable without $\omega_v$. If $v$
is pivotal, set $\omega_v=1$: then $E$ holds, the procedure stops at a mark $m$, and the discovered set
is connected and contains $x$ and $m$, hence an $x$--$m$ path, which meets $v$; so $v$ is queried with
$\omega_v=1$, and since $Q_v$ does not depend on $\omega_v$, $Q_v=1$. If $v$ is not pivotal, $\1_E$ does
not depend on $\omega_v$. Conditioning on all other bits and the marks, $\E[(\omega_v-p_c)Q_v\1_E\mid
\text{rest}]$ is $0$ if $v$ is not pivotal, and $\E[(\omega_v-p_c)\omega_v\mid\text{rest}]=p_c(1-p_c)$
if $v$ is pivotal, since then $Q_v=1$ and $\1_E=\omega_v$. Hence
$\E[(\omega_v-p_c)Q_v\1_E]=p_c(1-p_c)\Pp(v\text{ pivotal})$; summation is allowed since
$\sum_v\E|\omega_v-p_c|Q_v\le\E T<\infty$. An open pivotal lies in $E$, and $\omega_v$ is independent of
the pivotality of $v$, so $p_c\Pp(v\text{ pivotal})=\Pp(v\text{ open pivotal})$. With
$N^+_{\mathrm{piv}}=N_{\mathrm{piv}}+\1_E$ the count including the root,
\begin{equation}\label{eq:score}
\E[Z\1_E]=(1-p_c)\E[N^+_{\mathrm{piv}}\1_E]\ge(1-p_c)\E[N_{\mathrm{piv}}\1_E].
\end{equation}
Each queried bit is a fresh Bernoulli($p_c$) variable given the transcript; the marks are independent
coins and enter neither $Z$ nor $T$. Hoeffding's lemma at the bounded stopping times $T\wedge n$ and
Fatou's lemma give $\E\exp(\lambda Z-\lambda^2T/8)\le1$. Now $\Pp(E)\ge p_ch$, since $x$ open and marked
suffices. With $c_{\mathrm m}=1+\log(1/p_c)/\log2$ and $h\le1/2$, $\log(1/(p_ch))\le c_{\mathrm m}\log(1/h)$. Conditional
Jensen gives
\[
\lambda\E[Z\mid E]\le\log(1/\Pp(E))+(\lambda^2/8)\E[T\mid E]\le c_{\mathrm m}\log(1/h)+\lambda^2(d+1)/(8h).
\]
With $\lambda=\sqrt{8c_{\mathrm m}h\log(1/h)/(d+1)}$ and~\eqref{eq:score},
$\E[N_{\mathrm{piv}}\mid E]\le(1-p_c)^{-1}\sqrt{c_{\mathrm m}(d+1)/2}\,\sqrt{\log(1/h)/h}$. Put
$C=\max\{1,(1-p_c)^{-1}\sqrt{c_{\mathrm m}(d+1)/2}\}$. Since $\sqrt{\log(1/h)/h}\ge\sqrt{2\log2}>1$ for $h\le1/2$,
$A_h\ge1$, and the case $i=1$ holds uniformly over $(D,x)$. The case $i=0$ is trivial.

\emph{Higher binomial moments.} Put $b_i(D,x)=\E[\binom{N_{\mathrm{piv}}}{i}\1_E]$ and $b_0(D,x)=\Pp(E)$.
We claim that, for $i\ge1$,
\begin{equation}\label{eq:recursion}
b_i(D,x)=\sum_{v\in D\setminus\{x\}}\ \sum_{\substack{W\subset D\text{ finite}\\x\in W,\ v\in\partial_DW}}
\Pp\bigl(C^{D\setminus\{v\}}_x=W\bigr)(1-h)^{|W|}\,b_{i-1}(D'_{W,v},v),
\end{equation}
with $D'_{W,v}=(D\setminus\Nb_D[W])\cup\{v\}$,
where $\partial_D$ and $\Nb_D$ are taken in $D$. There is no separate factor $p_c$: the openness of $v$
is part of the event $E'$ below, hence of $b_{i-1}(D',v)$. Decompose a selected $i$-set of open
non-root pivotals by its first element $v$ in the linear order.
\begin{itemize}
\item Given $v$, put $W=C^{D\setminus\{v\}}_x$, the root cluster with $v$ forced closed. On $E$ with $v$
an open non-root pivotal, $W$ contains $x$, has no marks, and is almost surely finite, since an infinite
$W$ carries a mark almost surely; and $v\in\partial_DW$, since $C^D_x$ is connected and $W$ is the
component of $x$ in $C^D_x\setminus\{v\}\ne C^D_x$. The event $\{C^{D\setminus\{v\}}_x=W\}$ is determined
by the bits of $W$ (open) and of $\partial_DW\setminus\{v\}$ (closed), and involves neither $\omega_v$ nor
any bit of $D'\setminus\{v\}$.
\item Given that event, if $v$ is open then $C^D_x=W\cup C^{D'}_v$. Indeed $C^D_x\setminus W$ consists of
$v$ and the other components of $C^D_x\setminus\{v\}$, each adjacent to $v$; it is connected, contains
$v$, and avoids $W$ and the closed set $\partial_DW\setminus\{v\}$, so it lies in $D'$ and in $C^{D'}_v$;
conversely $C^{D'}_v\subseteq C^D_x$. No vertex of $C^{D'}_v\setminus\{v\}$ is adjacent to $W$, since it
would lie in the closed set $\partial_DW\setminus\{v\}$. So $W$ is attached to $C^{D'}_v$ only through
$v$.
\item $W$ carries no mark, which gives the factor $(1-h)^{|W|}$, so $E$ holds if and only if
$E':=\{C^{D'}_v\text{ contains a mark}\}$ holds, and $E'$ requires $v$ open. Conversely, if $C^{D\setminus\{v\}}_x=W$, $W$ is unmarked and $E'$ holds, then $v$ is an open
pivotal for $E$: closing it gives $C^D_x=W$.
\item Every path from $x$ to a mark enters $C^{D'}_v$ only through $v$, and a vertex $u\in
C^{D'}_v\setminus\{v\}$ meets every $x$--mark path if and only if it meets every $v$--mark path inside
$C^{D'}_v$. So the open non-root pivotals of $E$ after $v$ are exactly the open non-root pivotals of $E'$
in the domain $D'$ with root $v$, and the earlier ones lie in $W$.
\item The bits and marks of $W\cup(\partial_DW\setminus\{v\})$ and of $D'$ are independent, and the law
of $(\omega,\text{marks})$ on $D'$ is the domain-$D'$ law. So the conditional contribution is
$b_{i-1}(D',v)$.
\item If the open non-root pivotals are $v_1<\dots<v_n$, the subsets with first element $v_j$ number
$\binom{n-j}{i-1}$, and $\sum_{j=1}^n\binom{n-j}{i-1}=\binom ni$. All terms are nonnegative, so
Tonelli's theorem justifies the decomposition without a priori moment bounds.
\end{itemize}
The case $i=1$ of~\eqref{eq:recursion} expresses $b_1$ through $b_0$. If $b_{i-1}\le A_h^{i-1}b_0$ for
every domain and root, then~\eqref{eq:recursion} gives $b_i(D,x)\le A_h^{i-1}b_1(D,x)\le A_h^ib_0(D,x)$,
uniformly over all $(D,x)$. Then $\E[(1+(2A_h)^{-1})^{N_{\mathrm{piv}}}\1_E]=\sum_i(2A_h)^{-i}b_i\le
2\Pp(E)$, and $\log(1+(2A_h)^{-1})\ge(4A_h)^{-1}$ for $A_h\ge1$, so Markov's inequality gives the tail
bound.
\end{proof}

Compared with~\cite[Lemma~3.3]{OAINU}, the changes are vertex queries ($T\le1+dN$, so $d$ becomes
$d+1$), $\Pp(E)\ge p_ch$ in place of $h$ (the constant $c_{\mathrm m}$), the root excluded from
$N_{\mathrm{piv}}$, and the recursion~\eqref{eq:recursion} with exterior $(D\setminus\Nb[W])\cup\{v\}$
and no factor $p_c$.

\begin{proof}[Proof of Lemma~\ref{lem:radius}]
On the event, choose a witness $y\in C_x$ with $\piv_{C_x}(x,y)\ge R:=\kappa M^\tau/2$ by a fixed ordering.
Mark vertices independently with probability $h$. The conditional probability that $y$ is the only mark
in $C_x$ is $h(1-h)^{|C_x|-1}\ge h(1-h)^M$. In that case every cut vertex $z\in C_x\setminus\{x,y\}$
separating $x$ from $y$ is an open non-root pivotal for $E=E(V,x,h)$, since closing $z$ separates $y$,
the only mark, from $x$. So $N_{\mathrm{piv}}\ge R$, and by Lemma~\ref{lem:marked},
\[
\Pp(s_x\le M,\ \rpiv\ge R)\le\frac2{h(1-h)^M}\exp\Bigl(-\frac R{4A_h}\Bigr).
\]
Set $X=\kappa^2M^{2\eps}/\log M$ and $h=X/(bM)=\kappa^2M^{-1+2\eps}/(b\log M)$, with $b$ a large constant
fixed below. Then $\kappa\le M^{1-\tau}$ gives $h\le1/(b\log M)\le1/2$; $\kappa\ge\kappa_0$ gives
$h\ge\kappa_0^2M^{-1+2\eps}/(b\log M)$, so $\log(1/h)\le2\log M$ for $M\ge M_0(\kappa_0,b,\eps)$; hence
$A_h=C\sqrt{\log(1/h)/h}\le C\sqrt{2b}\,M^{1/2-\eps}\log M/\kappa$ and $R/(4A_h)\ge X/(8C\sqrt{2b})$; and
$-\log(1-h)\le2h$ gives $M(-\log(1-h))\le2X/b$. The logarithm of the bound is therefore at most
$O(\log M)+2X/b-X/(8C\sqrt{2b})$. Choose $b$ so that the last two terms sum to at most $-c_1X$. Since
$X\ge\kappa_0^2M^{2\eps}/\log M$ dominates $\log M$, the bound holds for large $M$ with $c=c_1/2$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:good}}\label{app:good-proof}

We use the event $\mathrm{Bad}$, the witness $(A,B)$ with count $K$ and $\mathsf D=\dpiv(B)$, the two cases
and the set $J$ of Section~\ref{sec:good-proof}, and $\omega'$, the configuration $\omega$ with $J$
closed. Let $\mathrm{Bad}_K$ be the part of $\mathrm{Bad}$ whose chosen witness has count $K$, and let
$k\le K$ be the number of contacts of $B$.

We prove the claims of Case~2.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item \emph{$\gamma$ from $x$ to $a$ is open in $\omega'$.} Its vertices before $a$ are neither in $B$
($\gamma$ has not yet entered $B$, since the contact preceding the first $B$-vertex of $\gamma$ is at or
after $a$) nor contacts ($a$ is the first). Also $R\subseteq B$ and $a\notin J$.
\item \emph{In $\omega'$, the only open vertex outside $B''$ with a neighbour in $B''$ is $a$, and the
only neighbour of $a$ in $B''$ is $b^*$.} Let $y\notin B''$ be adjacent to $B''$. If $y\in B$, then
$y\in R$, since a vertex of $B\setminus R$ adjacent to the component $B''$ of $B\setminus R$ lies in
$B''$; so $y$ is closed in $\omega'$. If $y\notin B$, then $y\in\partial B$; vertices of $\partial B\cap
C_x$ are contacts, closed in $\omega'$ except $a$, and vertices of $\partial B\setminus C_x$ are closed
in $\omega$ and unchanged. Finally $N(a)\cap B''\subseteq N\setminus R=\{b^*\}$.
\item \emph{$\rpiv(C'_x,x)\ge\mathsf D/(2d)-d+1/2$.} By (a), $C'_x\supseteq\gamma[x,a]\cup\{b^*\}\cup B''$,
since $a\sim b^*$ and $B''$ is open and connected in $\omega'$. Let $\pi$ be a simple path in $C'_x$ from
$x$ to $v$. As $x\notin B''$, by (b) the path enters $B''$ only along the edge $a\to b^*$ and cannot
leave $B''$ except from $b^*$; so it visits $b^*$ once, and its part after $b^*$ is a $b^*$--$v$ path
inside $B''$. Hence every cut vertex of $B''$ separating $b^*$ from $v$, and $b^*$ itself, separate $x$
from $v$ in $C'_x$; none equals $x$ or $v$. Here $v\ne b^*$, because $M^\tau\ge4d^2$ and $\mathsf D>M^\tau$
give $\mathsf D/(2d)-d-1/2>d-1/2>0$. By Lemma~\ref{lem:pruning},
$\rpiv(C'_x,x)\ge\piv_{B''}(b^*,v)+1\ge\mathsf D/(2d)-d+1/2$.
\end{enumerate}

\paragraph{Both cases land in a radius-tail event.} Closing only shrinks clusters, so $s'_x\le s_x\le
M$. Since $\mathsf D>KM^\tau\ge M^\tau\ge4d^2$:
in Case~1, $(\mathsf D-1)/2\ge KM^\tau/2-1/2\ge KM^\tau/(4d)$; in Case~2,
$\mathsf D/(2d)-d+1/2\ge KM^\tau/(2d)-d\ge KM^\tau/(4d)$, because $KM^\tau/(4d)\ge d$. So $\omega'$ lies in
\[
O_K:=\{s_x\le M,\ \rpiv(C_x,x)\ge\kappa M^\tau/2\},\qquad\kappa=K/(2d),\quad1/(2d)\le\kappa\le M^{1-\tau}.
\]

\paragraph{Cost of the change.} No independence of the input-dependent choices is needed. We have
$|J|=m\le k\le K$ in Case~1 and $m\le(k-1)+(d-1)\le K+d$ in Case~2. Every vertex of $J$ is open in
$\omega$ and lies in $C_x$ (contacts lie in $C_x$, and $R\subseteq B\subseteq C_x$), and $\omega$ is
$\omega'$ with $J$ opened.
\begin{itemize}
\item \emph{Reconstruction count.} Put $Q_0=C_x(\omega')\ni x$; here $x\notin J$, since $x\in B$ in Case~1
and a contact equal to $x$ is $a$ in Case~2. List $J$ as $j_1,\dots,j_m$, where $j_i$ is the first
vertex, in a fixed order, of $J\setminus\{j_1,\dots,j_{i-1}\}$ adjacent to
$Q_{i-1}:=C_x(\omega'\text{ with }j_1,\dots,j_{i-1}\text{ opened})$. It exists: $Q_{i-1}\subseteq
C_x(\omega)$, and if $J\not\subseteq Q_{i-1}$ then $Q_{i-1}\ne C_x(\omega)$, so an edge of $C_x(\omega)$
leaves $Q_{i-1}$ to a vertex that is open in $\omega$ but not in $Q_{i-1}$, hence lies in $J$ and has not
been listed. Since $|Q_{i-1}|\le M$, each $j_i$ is one of at most $dM$ vertices of $\partial Q_{i-1}$,
which $\omega'$ and $j_1,\dots,j_{i-1}$ determine. So an output $\omega'$ has at most
$\sum_{m=0}^{K+d}(dM)^m\le(K+d+1)(dM)^{K+d}$ preimages in $\mathrm{Bad}_K$.
\item \emph{Probability ratio.} $\Pp(\omega)/\Pp(\omega')=(p_c/(1-p_c))^m\le\vartheta^{K+d}$ with
$\vartheta=\max\{1,p_c/(1-p_c)\}$.
\item \emph{Finite product.} On $\mathrm{Bad}_K$ every vertex of $C_x$ lies within distance $M-1$ of
$x$, and $J\subseteq C_x$. The events $\mathrm{Bad}_K$ and $O_K$ are determined by the bits in $B(x,M)$
(locality below), and $\omega\mapsto\omega'$ changes only those bits. Conditioning on the bits outside
$B(x,M)$ and comparing pointwise on the finite product gives
\[
\Pp(\mathrm{Bad}_K)\le(K+d+1)(dM)^{K+d}\vartheta^{K+d}\,\Pp(O_K).
\]
\end{itemize}
The sequential reconstruction replaces the observation of~\cite[Section~3]{OAINU} that every changed
edge is incident to $B\subseteq C'_x$: after pruning, $B\setminus B''$ and some contacts can leave
$C'_x$.

\paragraph{Summation.} By Lemma~\ref{lem:radius} with $\kappa_0=1/(2d)$ and $\kappa=K/(2d)$,
\[
\Pp(\mathrm{Bad}_K)\le\exp\Bigl(C_1(K+d)\log M-\frac{cK^2M^{2\eps}}{4d^2\log M}\Bigr),
\]
with $C_1$ depending on $d$ and $p_c$. As $K\ge1$, $K+d\le(d+1)K$, and the exponent is at most
$-cK^2M^{2\eps}/(8d^2\log M)$ as soon as $M^{2\eps}/(\log M)^2\ge8d^2(d+1)C_1/c$, uniformly in $K\ge1$.
Summing over the fewer than $M$ values of $K$,
\[
\Pp(\mathrm{Bad})\le M\exp\bigl(-cM^{2\eps}/(8d^2\log M)\bigr)\le e^{-M^\eps}
\]
for all sufficiently large $M$, uniformly in $x$.

\paragraph{Locality.} Explore $C_x$ breadth-first by site queries: query $x$, then unqueried
neighbours of discovered open vertices; stop when the cluster is exhausted or more than $M$ (that is,
$\lfloor M\rfloor+1$) open vertices are found. While at most $M$ open vertices are known they form a
connected set containing $x$, so they lie in $B(x,M-1)$ and every queried vertex lies in $B(x,M)$. If
$x$ is closed, $C_x=\varnothing$, which is good. If the cluster is exhausted, its vertex set is known,
and goodness depends only on that set and on $G$. If more than $M$ open vertices are found, $s_x\le M$
fails. So $\{s_x\le M,\ C_x\text{ good for cap }M\}$ is determined by the bits in $B(x,M)$.
\qed

\section{Proofs for Section~\ref{sec:amplification}}\label{app:amplification}

\subsection{Scales, the starting map, one step and the iteration}\label{app:amp-routine}

\begin{proof}[Proof of Lemma~\ref{lem:scales}]
Bounds~(a)--(c) are~\cite[Lemma~4.1]{OAINU} with site clusters, and its proof applies verbatim:
$s_o=0$ when $o$ is closed, which contributes nothing to $[\E s_o^\alpha]$ or to any bin
$2^j\le s_o<2^{j+1}$ with $j\ge0$, and the transport is uniform within each finite cluster in the bin.
For~(d), put $\pi_j=[\Pp_{p_c}(2^j\le s_o<2^{j+1})]$; at a record index $j$ of $2^{\beta j}\pi_j$,
$2^{\beta i}\pi_i<2^{\beta j}\pi_j$ for every $i<j$, and~(b) is the case $i=j-1$. Passing
to a subsequence of record indices, as in the type selection of~\cite[Lemma~4.1]{OAINU}, keeps this.
Then for $x\in O$, $\Pp(2^i\le s_x<2^{i+1})\le\pi_i/\sigma_O$, and
\[
\E[s_x^2;\ 1\le s_x<2n]\le\sum_{i\le j}4^{i+1}\frac{\pi_i}{\sigma_O}\le\frac4{\sigma_O}\,\pi
\sum_{i\le j}4^i2^{\beta(j-i)}\le C_O4^j\pi.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:initial}]
From $x\in O$ sample a length-$\ell$ walk with kernel $P$, independently of percolation. Require its
endpoint to lie in $O$ and every distinct vertex visited by the walk, \emph{including $x$}, to be open.
If $e$ is the number of distinct visited vertices ($1\le e\le\ell+1$; holding steps add none), accept also
an independent coin of probability $p_c^{\ell+1-e}$. Each walk path then succeeds with probability
exactly $p_c^{\ell+1}$, so before any cap the endpoint mass kernel is $p_c^{\ell+1}P^\ell|_{O\times O}$.
The output lies in $C_x\cap O$, being joined to $x$ by an open walk. By Lemma~\ref{lem:walk} its row sum
is at least $c_*p_c^{\ell+1}$ for $\ell\ge l_0$, and its norm is at most $p_c^{\ell+1}\rho^\ell$. Fix
$\ell$ with $2\rho^\ell/c_*<e^{-H_0}$. Critical finiteness (Lemma~\ref{lem:crit-finite}) and
Proposition~\ref{prop:good} allow any sufficiently large $M$, rejecting unless $s_x\le M$ and $C_x$ is
good for cap $M$, at a loss of at most half the row sum, uniformly on $O$ by invariance. Entrywise
domination gives $r\le2\rho^\ell/c_*<e^{-H_0}$. The capped cluster and its goodness are determined by the
site bits in a deterministic finite ball (Proposition~\ref{prop:good}), and the walk visits only the
ball of radius $\ell$. Covariance holds because $P$ is defined from the graph.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:step}]
Put $b=C_0\cQ(k,M)u^kc_0^{-k}$ with a fixed large $C_0$. By Lemmas~\ref{lem:mean}
and~\ref{lem:second-moment}, $\E[L;\ L>b]\le\E L^2/b\le\pi u^kc_0^k/C_0\le b_0/4$ once $C_0\ge4/c$. On the
remaining fields discard also those whose root cluster is not good for cap $M'$; since $L$ is supported
on $s_x\le M'$ by~\eqref{eq:support}, this loses at most $be^{-(M')^\eps}$ by Proposition~\ref{prop:good}
at cap $M'$, which relative to $b_0\ge cc_0^k\pi u^k$ is at most
$C\cQ(k,M)c_0^{-2k}n^\beta e^{-(M')^\eps}\to0$, because $c_0^{-2k}=n^{O(1)}$ for $k=O(\log n)$ and
$M'\ge2n$. For large $n$ it is at most $b_0/4$. On a retained field output $z$ with probability
$L_x(z,\omega')/b$ and fail otherwise, which is legitimate as $L\le b$. The rule is local and covariant, and
every successful input has $z\in C_x(\omega')\cap O$, $s_x(\omega')\le M'$ and $C_x(\omega')$ good for cap $M'$. The
retained unnormalized kernel $F'$ satisfies $0\le F'\le F$ entrywise and has row sum $b_0'\ge b_0/2$.
Hence $u'=b_0'/b\ge cc_0^k\pi u^k/(2C_0\cQ u^kc_0^{-k})$ and $r'=\norm{F'/b_0'}\le2\norm F/b_0\le
2c_0^{-k}r^k$. The probabilities $L_x(z,\omega')/b$ are fixed numbers computed at $p_c$, so the rule is a fixed
kernel from the read site bits to outputs; it can be applied at another parameter unchanged, and its
success conditions still hold.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:efficient}]
We fix the parameters in the following order.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Choose $\xi>0$ with $c_\xi=(\beta+\xi+(\tau+\xi)(1+\xi))/(1-\xi)<1$, possible as $\beta+\tau<1$, as
in~\cite[Section~4]{OAINU}.
\item Put $H_*=\max\{1,2\log(1/c_0)/\xi\}$ and $T_*=4\log(1/c_0)/\xi$.
\item By Lemma~\ref{lem:initial}, start with $H>H_*$ and $M$ so large that $(\tau+\xi)\log M\ge T_*$, that
the estimate in~(4) giving $\log a\le t$ holds, and that Proposition~\ref{prop:good} applies at every cap
at least $M$.
\item For a fixed old map put $t=U+(\tau+\xi)m$ and $a=\lceil CM^\tau\log M/u\rceil$ with $C$ large enough that
$a\ge\max\{2,W/u\}$ (Lemma~\ref{lem:coding}). For large $M$, uniformly in $0<u\le1$,
$\log a\le U+\tau m+\log\log M+O(1)\le t$.
\item Only then choose $n\in\cN$ large and $k=\lfloor\log n/\log a\rfloor$. Then $k\to\infty$,
$k=O(\log n)$, $n\ge a^k\ge(W/u)^k$, $kM\le n/2$ and every goodness and truncation threshold hold
eventually, and $k\log a\le\log n<(k+1)t$.
\item For $n$ large and the old map fixed, Lemma~\ref{lem:step} gives
$U'\le\beta\log n+\log \cQ(k,M)+2k\log(1/c_0)+O(1)$. Since $t\ge(\tau+\xi)m\ge T_*$,
$2k\log(1/c_0)\le k\xi t/2$; also $\beta\log n<\beta kt+\beta t$ and $\log \cQ(k,M)=O_M(\log(k+1))$.
Hence $U'\le k(\beta+\xi)t$. Next $M'\le(5/2)n$ gives $m'\le k(1+\xi)t$. From $r'\le2(r/c_0)^k$,
$H'\ge k(H-\log(1/c_0))-\log2\ge k(1-\xi/2)H-\log2\ge k(1-\xi)H$, using $\log(1/c_0)\le\xi H/2$ (as
$H\ge H_*$) and $k\ge2\log2/(\xi H)$. Consequently, with $t'=U'+(\tau+\xi)m'$, $t'/H'\le c_\xi t/H$.
\item Choose $n$ larger if necessary so that $H'\ge2H$, which holds once $k(1-\xi)\ge2$. The invariants
persist: $H'\ge2H>H_*$ and $M'\ge M$, so $t'\ge(\tau+\xi)\log M'\ge T_*$ and~(4) applies to the new map.
\item Iterate with the same $O$ and $\cN$. Then $t/H\to0$ geometrically and $H\to\infty$. Since
$U+m\le\max\{1,(\tau+\xi)^{-1}\}t$, eventually $(U+m)/H<\eta$, with $M\ge2$ and $H>1$. Each map has a finite
radius.
\end{enumerate}
The maps are covariant under $\Aut(G)$, since every rule (the walk $P$, the switching rules, rejection
sets, masks, the load, truncation and the goodness test) is defined from $G$ and seeds whose joint law is
invariant. On success the output satisfies $y\in C_x\cap O$, $s_x\le M$ and goodness for every
configuration agreeing on the read ball, and the auxiliary randomness (the walk, a coin of fixed
probability $p_c^{\ell+1-e}$, or one uniform for a categorical draw with fixed probabilities
$L_x(z,\omega')/b$) does not depend on $p$.
\end{proof}

\subsection{The switching procedure, the inverse codes and the mean load}\label{app:amp-switch}

\begin{proof}[Proof of Lemma~\ref{lem:splicing}]
\emph{Existence of a selection.} Initially $C_1\ni y_0\in A$, so index $1$ is eligible with
$C_1\cap\Nb[A]\ne\varnothing$. After a selection at $i<k$ the new $S$ contains $y_i$ (Step~(5), and
$y_i\in Y_i$ in the standard case), and $y_i\in C_{i+1}$, so the eligible index $i+1$ meets $\Nb[S]$
while $z\notin S$. Hence the procedure runs until $z\in S$, the indices increase, and there are at most
$k$ steps.

\emph{Position of $y_i$.} Let $i$ be selected with current $S$. If $i<k$, the index $i+1$ is eligible
and larger, so by maximality $C_{i+1}\cap\Nb[S]=\varnothing$; as $y_i\in C_{i+1}$, $y_i\notin\Nb[S]$,
which is the standard case. If $i=k$, then $y_k=z\notin S$ by the stopping rule, so either
$z\notin\Nb[S]$ (standard) or $z\in\partial S$ (degenerate). In the degenerate case $z$ is $E_k$-open,
since success of the old step at $z$ gives $y_{k-1}\in C_z(E_k)$, which is nonempty only if $z$ is open.

\emph{$K_i\ge1$ in the standard case.} $C_i$ is connected, contains $y_i\notin\Nb[S]$ and meets
$\Nb[S]$. Along a path in $C_i$ from $y_i$ to $\Nb[S]$, the vertices before the first vertex
$u\in\Nb[S]$ lie in $C_i\setminus\Nb[S]$ and are connected to $y_i$, hence lie in $Y_i$; $u$ is adjacent
to a vertex outside $\Nb[S]$, so $u\notin S$, that is, $u\in\partial S$; and $u$ is $E_i$-open. So
$u\in W_i$ and $K_i\ge1$.

\emph{Induction hypothesis.} Before each step, $S=C_x(\text{current }\omega)$; in particular all of
$\partial S$ is closed in the current $\omega$. This holds for $S=A$. Each field $E_i$ is exchanged at most
once, at its own selection, so it is unmodified before index $i$ is selected.

\emph{One step.} Let the rejection test pass. After the exchange on $\mathrm{Mask}_i$:
\begin{itemize}
\item $S$ is unchanged and open, since $\mathrm{Mask}_i\cap S=\varnothing$ ($w_i\notin S$, and
$\Nb[Y_i]\setminus\Nb[S]$ misses $S$);
\item $w_i$ and $Y_i\subseteq\Nb[Y_i]\setminus\Nb[S]$ are open, being $E_i$-open;
\item $\partial Y_i\setminus\Nb[S]$ is closed: a vertex there is $E_i$-closed, since otherwise it would
be an $E_i$-open vertex of $V\setminus\Nb[S]$ adjacent to $Y_i$, hence in $Y_i$;
\item $\partial S\setminus\{w_i\}$ is closed: it was closed, and $\mathrm{Mask}_i\cap\Nb[S]=\{w_i\}$;
\item $R_i$ is closed, by the rejection test and $R_i\cap\mathrm{Mask}_i=\varnothing$.
\end{itemize}
The set $S\cup\{w_i\}\cup Y_i$ is connected ($w_i\in\partial S$, $w_i\sim b_i\in Y_i$ and $Y_i$ is
connected; in the degenerate case $w_k\in\partial S$). Its outer boundary is contained in
$(\partial S\setminus\{w_i\})\cup(\partial Y_i\setminus\Nb[S])\cup R_i$: a vertex of $\partial Y_i$ is not in
$S$, as $Y_i\cap\Nb[S]=\varnothing$, so it lies in $\partial S$ or in $\partial Y_i\setminus\Nb[S]$; and a
neighbour $v\notin S\cup Y_i\cup\{w_i\}$ of $w_i$ lies in $\partial S\setminus\{w_i\}$ if $v\in\Nb[S]$, in
$\partial Y_i\setminus\Nb[S]$ if $v\in\Nb[Y_i]\setminus\Nb[S]$, and in $R_i$ otherwise. All of these are
closed, so the new root cluster is exactly $S\cup\{w_i\}\cup Y_i$, which re-establishes the induction
hypothesis. No vertex of $Y_i$ is adjacent to $S$, so $S$ and $Y_i$ lie in different components after
deleting $w_i$.

\emph{Freshness of the rejection bits.} $R_i\subseteq V\setminus\Nb[S]$. Every earlier mask and
rejection set lies in $\Nb[S_{j+1}]\subseteq\Nb[S]$, because
$\mathrm{Mask}_{i_j}\subseteq\Nb[P_{i_j}]\subseteq\Nb[S_{j+1}]$ and
$R_{i_j}\subseteq N(w_{i_j})\subseteq\Nb[S_{j+1}]$; and the bin test reads only $\Nb[A]$ on success. So
the current $\omega$ on $R_i$ is the original $\omega$ there, and no $\omega$-bit of $V\setminus\Nb[S]$ has been read.

\emph{Chain structure.} Let $j<j'$. At the selection of $i_{j'-1}$, every larger eligible index, in
particular $i_{j'}$, has $C_{i_{j'}}\cap\Nb[S_{j'-1}]=\varnothing$. Since $P_{i_{j'}}\subseteq C_{i_{j'}}$
($w_{i_{j'}}\in W_{i_{j'}}\subseteq C_{i_{j'}}$, being $E$-open and adjacent to
$Y_{i_{j'}}\subseteq C_{i_{j'}}$; in the degenerate case $w=z\in C_k$) and $S_j\subseteq S_{j'-1}$, we get
$P_{i_{j'}}\cap\Nb[S_j]=\varnothing$. By definition $Y_{i_j}\cap\Nb[S_j]=\varnothing$. So in
$C'=S_j\cup P_{i_j}\cup\dots\cup P_{i_m}$ the only vertex outside $S_j$ adjacent to $S_j$ is $w_{i_j}$;
as $S_j$ is connected and contains $x$, it is the component of $x$ in $C'\setminus\{w_{i_j}\}$. For
$j<m$, $z\notin S_j$ (no stop) and $z\ne w_{i_j}$ ($z=y_k\in C_k$ with $k$ eligible at step $j$, so
$C_k\cap\Nb[S_j]=\varnothing$, while $w_{i_j}\in\partial S_j$), so $w_{i_j}$ separates $x$ from $z$. For
$j=m$ in the standard case, $z\in Y_{i_m}$, since the stop occurs when $z\in S$ and
$z\notin S_m\cup\{w_{i_m}\}$; again $w_{i_m}$ separates.

\emph{Size.} $|A|<2n$, and there are at most $k$ pieces, each inside some $C_i$, of size at most $M$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:coding}]
\emph{Step 1 (order).} If $v\in \Hang(c)$, every $x$--$v$ path in $C'$ meets $c$. Hanging sets are nested
or disjoint: if $c'\in \Hang(c)$ then $\Hang(c')\subseteq \Hang(c)$, since an $x$--$v$ path meets $c'$ and its
initial segment to $c'$ meets $c$; and if neither $c'\in \Hang(c)$ nor $c\in \Hang(c')$, then $\Hang(c)\cap \Hang(c')=
\varnothing$, for if $v$ lay in both, a simple $x$--$v$ path would meet both, say $c$ first, its segment
from $c'$ to $v$ would avoid $c$, and if some $x$--$c'$ path avoided $c$ the concatenation would be an
$x$--$v$ walk avoiding $c$, so $c'\in \Hang(c)$, a contradiction. Every entry of $\Lambda$ has $z$ in its
hanging set, so the hanging sets of the entries of $\Lambda$ are strictly nested, in the order of
$\Lambda$: $\lambda_a\in \Hang(\lambda_b)$ if and only if $a\le b$.

\emph{Step 2 (the code).} By Lemma~\ref{lem:splicing}, $\Hang(w_{i_j})=C'\setminus S_j$. Hence
$w_{i_{j+1}}\in \Hang(w_{i_j})$, and the seams appear in $\Lambda$ in the order $w_{i_m},\dots,w_{i_1}$, at
positions $p_m<p_{m-1}<\dots<p_1$, with $p_m=0$ exactly in the degenerate case ($w_{i_m}=z=\lambda_0$;
in the standard case $w_{i_m}$ is a separating cut vertex, so $p_m\ge1$). The code is the index set
$\{i_1<\dots<i_m\}$ together with the gaps $l_m=p_m+1$ and $l_j=p_j-p_{j+1}$ for $j<m$, all at least
one.

\emph{Step 3 (at most one input per code).} From the code read off the seams; put $S_j=X(w_{i_j})$,
$S_{m+1}=C'$, $Y_{i_j}=S_{j+1}\setminus(S_j\cup\{w_{i_j}\})$ (Lemma~\ref{lem:splicing}), and
$\mathrm{Mask}_{i_j}=\{w_{i_j}\}\cup(\Nb[Y_{i_j}]\setminus\Nb[S_j])$. Undo the exchanges in reverse
chronological order, $j=m,\dots,1$, exchanging the current distinguished field with $E_{i_j}$ on
$\mathrm{Mask}_{i_j}$. The candidate input tuple is now fixed, and no $V_i$ has been used. Replay the
old rules from $z$ with the restored fields and seeds (successes, endpoints $y_i$, clusters $C_i$), the
bin test, $y_0\in A$ and the switching procedure, and discard the code if any test fails or the
procedure does not reproduce the given output and code. The degenerate or standard case is read off
from $p_m=0$.

\emph{Step 4 (gap bounds; goodness enters only here).} Consider a standard step $j$. Apply
Definition~\ref{def:good} to the old cluster $C=C_{i_j}$ with $A_{\mathrm{set}}=C_{i_j}\cap\Nb[S_j]$.
The component of $y_{i_j}$ in $C_{i_j}\setminus A_{\mathrm{set}}$ is $Y_{i_j}$, since an $E$-open path
from $y_{i_j}$ avoiding $\Nb[S_j]$ stays in the full cluster $C_{i_j}$. The neighbours of $Y_{i_j}$ in
$\Nb[S_j]$ lie in $\partial S_j$, as $Y_{i_j}\cap\Nb[S_j]=\varnothing$, and those in $C_{i_j}$ are exactly
the $E$-open ones, that is, $W_{i_j}$. So the number of graph edges between $Y_{i_j}$ and
$A_{\mathrm{set}}$ is $K_{i_j}\ge1$, and goodness gives
\[
\dpiv(Y_{i_j})\le K_{i_j}M^\tau.
\]
Fix $a\in N(w_{i_j})\cap Y_{i_j}$, for example $b_{i_j}$.
\begin{itemize}
\item \emph{$j<m$.} The entries of $\Lambda$ strictly between $w_{i_{j+1}}$ and $w_{i_j}$ lie in
$\Hang(w_{i_j})\setminus\{w_{i_j}\}$ and outside $\Hang(w_{i_{j+1}})$, that is, in
$(C'\setminus S_j\setminus\{w_{i_j}\})\cap S_{j+1}=Y_{i_j}$. By Lemma~\ref{lem:splicing}, $w_{i_{j+1}}$ is
adjacent to $P_{i_j}$ and not to $S_j$. If it has no neighbour in $Y_{i_j}$, it is adjacent to
$w_{i_j}$; then a path from $x$ through $S_j\cup\{w_{i_j}\}$ to $w_{i_{j+1}}$, continued through the
connected set $P_{i_{j+1}}\cup\dots\cup P_{i_m}$ to $z$, avoids $Y_{i_j}$, so no entry lies strictly
between and $l_j=1$. Otherwise fix $b\in N(w_{i_{j+1}})\cap Y_{i_j}$. For every $a$--$b$ path $\pi$ in
$Y_{i_j}$, the concatenation $x\leadsto w_{i_j}\to a\leadsto_\pi b\to w_{i_{j+1}}\leadsto z$ is an
$x$--$z$ path in $C'$, so every separating cut vertex in $Y_{i_j}$ lies on every such $\pi$: it is $a$,
$b$, or a cut vertex of $Y_{i_j}$ separating $a$ from $b$. Hence
$l_j-1\le2+\piv_{Y_{i_j}}(a,b)\le2+K_{i_j}M^\tau$.
\item \emph{$j=m$, standard.} Then $z\in Y_{i_m}$, and the entries of $\Lambda$ before $w_{i_m}$ are $z$
and separating cut vertices in $\Hang(w_{i_m})\setminus\{w_{i_m}\}=Y_{i_m}$; each of the latter lies on
every $a$--$z$ path in $Y_{i_m}$, so it is $a$ or separates $a$ from $z$ in $Y_{i_m}$. Hence
$p_m\le1+(1+K_{i_m}M^\tau)$, that is, $l_m\le3+K_{i_m}M^\tau$.
\end{itemize}
In both cases $l_j\le3+K_{i_j}M^\tau$, and $l_j\le|P_{i_j}|\le M$, since the counted entries (and $z$ when
$j=m$) are distinct vertices of $P_{i_j}\subseteq C_{i_j}$. A degenerate step has $l_m=1\le M$.

\emph{Step 5 (contact probability).} In the reconstructed input each contact list and its priority
order are fixed without any $V_i$. If the prescribed seam $w_{i_j}$ is an endpoint of
$\kappa_j\le\min\{d,K_{i_j}\}$ contact edges, the uniform $V_{i_j}$ must lie in the union of their rank
intervals $((a-1)/K_{i_j},a/K_{i_j}]$, of Lebesgue measure $\kappa_j/K_{i_j}\le\min\{1,d/K_{i_j}\}$. A
degenerate step imposes no condition. These sets are determined without the uniforms, so the measure of
valid $(V_i)$ is at most $\prod_j\min\{1,d/K_{i_j}\}$, and further validity restrictions only decrease
it. From $l\le3+KM^\tau$: if $l\le3$, then $\min\{1,d/K\}\le1=\min\{1,4dM^\tau/l\}$; if $l\ge4$, then
$K\ge(l-3)/M^\tau\ge l/(4M^\tau)$, so $d/K\le4dM^\tau/l$. Thus each selected index contributes at most
$\min\{1,4dM^\tau/l_j\}$. The priorities are integrated once under their law, not counted as inverse
choices.

\emph{Step 6 (sum).} Summing over a skipped index or a gap $1\le l\le M$ at each of the $k$ indices
gives $W^k$, and $W\le1+4dM^\tau(1+\log M)\le CM^\tau\log M$ for $M\ge2$.
\end{proof}

\paragraph{The finite bit space and the load.} All comparisons are made on finite bit spaces, as in~\cite[Section~4.3]{OAINU}. In a successful
experiment the old clusters $C_k\ni y_{k-1}\in C_{k-1}\ni\dots\ni y_0\in A$ join $z$ to $A$ with
$\operatorname{dist}(y_i,y_{i-1})<M$, and $A$ is connected with $|A|<2n$, so
$\operatorname{dist}(x,z)\le2n+kM$. A capped whole-cluster site test explores the cluster and its
closed outer vertex boundary, or stops as soon as the cap is exceeded; the old rule has a fixed query
radius and its successful steps move at most $M$; and every mask and rejection set lies in $\Nb[C']$.
So a deterministic larger ball about $x$ contains every query, mask and rejection set of every
successful experiment at $(x,z)$; there are finitely many endpoints and codes; and checking an inverse
stops at the first failed test. Condition on all bits outside this ball.

At fixed seeds an exchange swaps bits between equally distributed i.i.d.\ fields on a common mask, and
rejection changes no bit; so the number of open bits is preserved, and each successful input tuple and
its output have the same product probability. With the injective inverse at a fixed code
(Lemma~\ref{lem:coding}), define, for a single reference i.i.d.\ distinguished site field $\omega'$,
$L_x(z,\omega')$ as $1/n$ times the sum over codes of the valid-code indicators, integrated over reference
i.i.d.\ auxiliary output fields and all seeds, including the $V_i$. This is the density of the switched
mass at $z$ relative to the law of $\omega'$, and by~\eqref{eq:W}, $0\le L_x(z,\omega')\le W^k/n$. The function
$L_x(z,\cdot)$ vanishes unless~\eqref{eq:support} holds, and on that event it is a function of $\omega'$ on
$\Nb[C_x(\omega')]$, since the cluster, masks, rejection sets, contacts and the restored bin test all lie
there; hence it is a function of $\omega'$ in the ball of radius $M'$ about $x$, and it is covariant. Put
$L=\sum_{z\in O}L_x(z,\omega')$ and $b_0=\E L$. As in~\cite{OAINU}, the reference product law is not a claim
about the law of the actual output of a switch.

\begin{proof}[Proof of Lemma~\ref{lem:mean}]
The density comparison preserves total mass, so $nF(x,z)$ is the probability that the experiment at
$(x,z)$ succeeds. Without the rejection tests the success probability is that of~\cite{OAINU}: the
$k$ independent old steps have unconditional endpoint kernel $u^kK^k$. Dropping the tests gives
$F\le F_0$.

\emph{Lower bound.} Condition on $\{C_x(\omega)=A\}$ for a fixed finite $A$ in the bin, an event measurable
with respect to $\omega$ on $\Nb[A]$, on all $E_i$ and on all seeds, and assume that the chain succeeds with
$y_0\in A$. On the event that the tests of steps $1,\dots,j-1$ pass, the $j$-th selection, piece, seam
and $R_{i_j}$ are functions of the conditioning data only: apart from the rejection tests the
procedure reads $\omega$ only through $S$, which on passing equals $A\cup P_{i_1}\cup\dots\cup P_{i_{j-1}}$,
and contact sets are read in $E_i$, not in $\omega$. The sets $R_{i_j}$ miss all earlier masks, by the
freshness part of Lemma~\ref{lem:splicing}, so each test reads original $\omega$-bits. So there are sets
$R_{i_1},\dots,R_{i_m}$, determined by the conditioning, with
$\{\text{all tests pass}\}=\{\omega\text{ closed on }R_{i_1}\cup\dots\cup R_{i_m}\}$. They are disjoint from
$\Nb[A]$, as $R_{i_j}\subseteq V\setminus\Nb[S_j]$, so under the conditioning $\omega$ is i.i.d.\
Bernoulli($p_c$) on them, and
\[
\Pp(\text{all tests pass}\mid\text{conditioning})=(1-p_c)^{|\bigcup_jR_{i_j}|}\ge(1-p_c)^{(d-1)k}=c_0^k,
\]
since $|R_i|\le\deg(w_i)-1$ ($w_i$ has a neighbour in $S$). Integrating gives $F\ge c_0^kF_0$.

\emph{Row sums and norm.} As in~\cite[Lemma~4.7]{OAINU}: $B_n$ is symmetric (on $y\in C_x$ the
clusters coincide, and both are empty unless $x$ and $y$ are open), its $O$-row sum $b_n$ satisfies
$cn\pi\le b_n\le2n\pi/\sigma_O$ by~\eqref{eq:scales}, and $K^k$ has column sums one, so the row sum of
$F_0$ is $b_0^{(0)}=u^kb_n/n$ and $F_0/b_0^{(0)}=(B_n/b_n)(K^k)^*$ has norm at most $r^k$. Then
$c_0^kb_0^{(0)}\le b_0\le b_0^{(0)}$, and since $0\le F\le F_0$ entrywise,
$\norm F\le\norm{F_0}\le b_0^{(0)}r^k\le c_0^{-k}b_0r^k$.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:second-moment}}\label{app:amp-second}

\begin{proof}[Proof of Lemma~\ref{lem:second-moment}]
Expand $L^2$ with a common reference field $\omega'$ and two independent families of auxiliary output
fields and seeds; a summand is a pair of valid coded inverses with endpoints $z_1,z_2$. For a switching
inverse put $B=\Hang(w_{i_1})=C'\setminus A=P_{i_1}\cup\dots\cup P_{i_m}$ (Lemma~\ref{lem:splicing}); it
contains its endpoint and has $|B|\le \nu$. There are three classes.

\emph{Class 1: at least one inverse makes no switch.} This is verbatim from~\cite[Lemma~4.8]{OAINU}. A
no-switch inverse at $z$ is valid only if $A=C_x(\omega')$ is in the bin, $z\in A$, and the chain from $z$
succeeds with $y_0\in A$; so its integrated part satisfies $L_0\le(u^k/n)\1\{n\le|A|<2n\}
\sum_{z\in A\cap O}\sum_{y\in A\cap O}K^k(z,y)\le2u^k$ by the column sums. These summands contribute at
most $2\E[L_0L]\le4u^kb_0\le C\pi u^{2k}$ by Lemma~\ref{lem:mean}.

\emph{Class 2: both switch, and $B^1,B^2$ are nested or at graph distance at most $2$.} Hanging sets are
nested or disjoint (Lemma~\ref{lem:coding}, Step~1). Fix $\omega'$ and the first inverse, hence
$B^1=\Hang(c^1)$ and $z_1$. The second inverse has $B^2=\Hang(c^2)$, where $c^2$ is $z_2$ or a cut vertex
separating $x$ from $z_2$, with $z_2\in B^2$ and $|B^2|\le \nu$. The number of possible $z_2$ is at most
$\nu+\nu^2+d^2\nu^3$:
\begin{itemize}
\item if $B^2\subseteq B^1$, then $z_2\in B^1$: at most $\nu$;
\item if $B^1\subsetneq B^2$, then $c^1\in \Hang(c^2)$ and $c^2\ne c^1$, so $c^2$ separates $x$ from $c^1$;
the cut vertices separating $x$ from $c^1$, followed by $c^1$, are linearly ordered by nesting of
hanging sets, and those from $c^2$ onward lie in $\Hang(c^2)$, of size at most $\nu$; so $c^2$ is one of the
last $\nu$ entries, and each determines $B^2$ and at most $\nu$ endpoints: at most $\nu^2$;
\item if they are disjoint with $1\le\operatorname{dist}(B^1,B^2)\le2$, choose $b\in B^2$ within distance
$2$ of $B^1$, in at most $d^2\nu$ ways ($d+d(d-1)=d^2$ vertices at distance $1$ or $2$ from a vertex);
$c^2$ is $b$ or a cut vertex separating $x$ from $b$, and lies among the last $\nu$ entries of that ordered
list, since all later entries and $b$ lie in $\Hang(c^2)$; then at most $\nu$ endpoints: at most $d^2\nu^3$.
\end{itemize}
For each endpoint, Lemma~\ref{lem:coding} bounds the integrated second-inverse mass by $W^k/n$.
Integrating the first inverse, this class is at most $b_0(\nu+\nu^2+d^2\nu^3)W^k/n\le C(\nu+\nu^2+d^2\nu^3)\pi u^{2k}$, by
Lemma~\ref{lem:mean} and $n\ge(W/u)^k$.

\emph{Class 3: both switch, and $\operatorname{dist}(B^1,B^2)\ge3$, that is, $\Nb[B^1]\cap\Nb[B^2]=
\varnothing$.}

Locality of each inverse, the joint restoration and the claims~(J1)--(J3) are as in
Section~\ref{sec:second-moment}.

\emph{Injectivity with the extra datum.} Fix $z_1,z_2$ and all seeds. The restored auxiliary fields and
old-map seeds recover both old chains by replay from their endpoints, and $\xi$ gives $A_{00}$. Run the
switching procedure of Section~\ref{sec:switching} virtually from the \emph{set} $S_0=A_{00}$ with field
$\omega_{00}$ and the restored first chain, ignoring only the bin test and the test $y_0\in A$; the rules use
$S$ only as a set, and connectivity of $S_0$ is never used. Let $S$ denote the current set of the
original first forward run, from $A^1$ with $\omega^1$. Throughout, $B^2\subseteq A^1\subseteq S$, and
initially $S_0=A_{00}=A^1\setminus B^2$. The key fact is that for $U\subseteq\Nb[B^1]$,
\[
U\cap S=U\cap S_0,\qquad U\cap\Nb[S]=U\cap\Nb[S_0],\qquad U\cap\partial S=U\cap\partial S_0
\qquad\text{whenever }S_0=S\setminus B^2,
\]
since a vertex of $\Nb[B^1]$ is neither in $B^2$ nor adjacent to it. We show by induction that
$S_0=S\setminus B^2$, that the current distinguished fields of the two runs agree off $\mathrm{Mask}^2$
and their auxiliary fields agree, and that each step selects the same index, piece, contacts, seam,
rejection set and mask.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{Index.} The original seam satisfies $w_i\in C_i\cap\partial S$ and $w_i\in B^1$, so $w_i\in
C_i\cap\Nb[S_0]$. Every larger eligible index misses $\Nb[S]\supseteq\Nb[S_0]$. Maximality selects the
same $i$, also when unused clusters meet $B^2$ or $y_0\in B^2$. The case, standard or degenerate, agrees:
$y_i\in B^1$, and the key fact applies.
\item \emph{Piece.} $Y_i^0\supseteq Y_i$, since $\Nb[S_0]\subseteq\Nb[S]$. If it were larger, some
$E_i$-open $u\notin Y_i\cup\Nb[S_0]$ would be adjacent to $Y_i$; then $u\in\Nb[B^1]$, so $u\notin\Nb[S]$
by the key fact, and $u$ would belong to $Y_i$. So $Y_i^0=Y_i$. This is where distance $3$ is needed: at
distance $2$ the slit domain could grow through a vertex of $\partial S\cap\partial B^2$ adjacent to
$Y_i$.
\item \emph{Contacts and seam.} $W_i^0=W_i$, by the key fact on $N(Y_i)$, so the contact list, its
priority order and, with the same $V_i$, the seam agree.
\item \emph{Rejection.} $R_i^0=N(w_i)\setminus(\Nb[S_0]\cup\Nb[Y_i])=R_i$, by the key fact on $N(w_i)$;
the two current fields agree on $R_i\subseteq\Nb[B^1]$, which is disjoint from $\mathrm{Mask}^2$, so the
test passes in the virtual run.
\item \emph{Mask and update.} $\mathrm{Mask}_i^0=\mathrm{Mask}_i$, the fields agree there, so after the
exchange they still agree off $\mathrm{Mask}^2$, and $S_0\cup P_i=(S\cup P_i)\setminus B^2$.
\item \emph{Stopping.} $z_1\in S_0$ if and only if $z_1\in S$, as $z_1\in B^1$.
\end{enumerate}
The same holds for the second virtual run. Running both separately from the jointly restored tuple and
combining their disjoint distinguished-field changes reconstructs $\omega'$, both auxiliary output families
and all seams, hence both codes. Thus, at fixed $z_1,z_2$ and seeds,
$(\omega',E'^1,E'^2,\mathrm{code}^1,\mathrm{code}^2)\mapsto(\omega_{00},E^1,E^2,\xi)$ is injective, so
$(\omega',E'^1,E'^2,\mathrm{code}^1,\mathrm{code}^2)\mapsto(\omega_{00},E^1,E^2)$ is at most $4^d\nu^2$-to-one, by
(J3). By (J2), each restored successful trajectory, the union of its old-map whole clusters, contains
$c^a\in\partial A_x$, so it hits $\Nb[C_x(\omega_{00})]$.

\emph{Mass.} As in~\cite[Lemma~4.8]{OAINU}, the joint undo preserves the weight
$p_c^{a}(1-p_c)^{N-a}$ of the full finite bit tuple, with $a$ open bits among $N$. With the
multiplicity bound, summing weights gives at most $4^d\nu^2$ times the mass of the image in an
unrestricted reference product experiment, weighted by $1/n^2$, with an i.i.d.\ root field and two
independent old-chain families; integrate the seeds by Tonelli's theorem. Retain only
$s_x=|C_x|<2n$ (from $A_x\subseteq A_{00}$), success of both chains, and that each trajectory hits
$\Nb[C_x]$. The lower size window of~\cite[Lemma~4.8]{OAINU} is not available, since $A_x$ can be much
smaller than $A_{00}$; it is replaced by the record-scale bound~(e) of~\eqref{eq:scales}.

\emph{Trajectory hits}, as in~\cite[Lemma~4.8]{OAINU} with site clusters. For finite $A$, let $h_z(A)$ be
the probability that a successful $k$-step old trajectory from $z\in O$ hits $A$. Then
$\sum_{z\in O}h_z(A)\le c_\sigma|A|\nu u^k$, by transporting unit mass from $z$ to each vertex of its
trajectory union on success (expected outgoing mass at most $\nu u^k$) and Lemma~\ref{lem:MTP}. Apply it
to $\Nb[A]$, with $|\Nb[A]|\le(d+1)|A|$. Conditional on the reference root cluster the two chain
families are independent, so this class is at most
\[
4^d\nu^2\cdot\frac{C\nu^2u^{2k}}{n^2}\E_{p_c}[s_x^2;\ 1\le s_x<2n]\le C4^d\nu^4\pi u^{2k},
\]
by the record-scale bound $\E_{p_c}[s_x^2;\ 1\le s_x<2n]\le C_On^2\pi$ for $x\in O$
(Lemma~\ref{lem:scales}). Summing the three classes proves~\eqref{eq:second-moment} with
$\cQ(k,M)=C(1+\nu+\nu^2+d^2\nu^3+4^d\nu^4)$.
\end{proof}

\section{Proofs for Section~\ref{sec:critical}}\label{app:critical}

Throughout, $G$ is simple, infinite, connected, locally finite and quasi-transitive with $h_V(G)>0$, and
$\Aut(G)$ is unimodular. Steps described as verbatim are those of~\cite{OAINU}, read with site bits; each
was checked for site percolation.

\subsection{Moments}\label{app:moments}

\begin{lemma}[{Maximal susceptibility in an intrinsic ball; site form of~\cite[Lemma~5.1]{OAINU}}]
\label{lem:maxpot}
For a deterministic domain $D$ put $f_D(v)=\E_p|C^D_v|$, which is zero off $D$. Let $B^D(v,M)$ be the
set of vertices reachable from $v$ by an open path in $D$ of length at most $M$, empty if $v$ is closed;
a maximum over the empty set is $0$. If $v\in D$ and $0<p<p_c$, then
\[
\E_p\max_{z\in B^D(v,M)}f_D(z)\le\Bigl(1+\frac{(1-p)M}p\Bigr)f_D(v).
\]
\end{lemma}

\begin{proof}
Take $D$ finite first. \emph{Resampling.} For $w\in D$, expose $B=C^D_w(\omega)$, and resample every
site of $\Nb[B]\cap D$ (resample $\{w\}$ if $B=\varnothing$). The event $\{C^D_w=B\}$ is measurable with
respect to these sites, so the resampled $\tilde\omega$ has product law independent of $B$, and
$\sum_w\Pp(Z\in B)=\E\max f_D$ as in~\cite[Lemma~5.1]{OAINU}, where $Z$ is the maximizer for
$\tilde\omega$. \emph{First boundary site.} Suppose $v\notin B$ and $Z\in B$. Along a simple
$\tilde\omega$-open path $v=z_0,\dots,z_l=Z$ with $l\le M$, the first vertex in $\Nb[B]$ is some
$y=z_i\in\partial B$ with $i\le l-1\le M-1$, because the path must cross $\partial B$ to enter $B$; this
$y$ is $\omega$-closed, and if $i\ge1$ then $z_0,\dots,z_{i-1}$ lie in $D\setminus\Nb[B]$, where
$\tilde\omega=\omega$. Let $N_w$ count the $y\in\partial B$ such that $y=v$, or $v$ is joined to $N(y)$
in $D\setminus\Nb[B]$ by an $\omega$-open path of length at most $M-2$; set $N_w=0$ if $v\in B$. Then
$\Pp(Z\in B)\le T^D(v,w)+\E N_w$. \emph{Opening $y$.} Open one counted $y$. In $\omega^y$, $v\lr w$, and
$y$ is a pivotal open site, since closing it returns $\omega$, where $v\nlr w$. All pivotal sites of
$v\lr w$, including the terminal $v$, lie in a fixed order on every simple open $v$--$w$ path. The prefix
$z_0,\dots,z_i=y$ has $i+1\le M$ vertices, so $y$ is among the first $M$ pivotal sites from $v$. For a
fixed output and distinguished site, closing it recovers the input, and comparing the two values of that
bit gives $\E N_w\le((1-p)/p)MT^D(v,w)$. \emph{Infinite domains and $M=0$.} Exhaustion is as
in~\cite[Lemma~5.1]{OAINU}; for $M=0$, $\E[\1\{v\text{ open}\}f_D(v)]\le f_D(v)$.
\end{proof}

\begin{lemma}[{A local map in a deleted domain; site form of~\cite[Lemma~5.2]{OAINU}}]\label{lem:mappot}
Fix a site map from Proposition~\ref{prop:efficient}, with critical success probability $u>0$, cap
$M\ge2$ and $H>1$, and run it at parameter $p$. On a map-dependent interval $p_0\le p<p_c$ with
$p_0\ge p_c/2$, $u_p\ge u/2$ and $\norm{K_p}\le e^{-(H-1)}$. For deterministic $A\subseteq V$ put
\[
F_A=f_{V\setminus\Nb[A]}/\chi\quad(\text{zero on }\Nb[A]),\qquad
h_A(v)=\sum_{a\in\Nb[A],\ \operatorname{dist}(v,a)\le M}\ \sum_{b\sim a}F_A(b).
\]
There are $Z$ and $C_{\mathrm{map}}$, uniform on the interval, with $2\le Z\le CM/u$ and, for every
$v\in O$, $(K_pF_A)(v)\le ZF_A(v)+C_{\mathrm{map}}h_A(v)$.
\end{lemma}

\begin{proof}
The continuity paragraph of~\cite[Lemma~5.2]{OAINU} is verbatim with site bits; it uses that success,
with output $Y\in C_v\cap O$ and $s_v\le M$, is determined by the read site bits, which follows from
Definition~\ref{def:map} since $\{s_v\le M,\ Y\in C_v\}$ is determined by the bits of $B(v,M)$, and that
the auxiliary randomness has a law not depending on $p$. On success at $p$ there is a simple open path
of length at most $M-1$ from $v$ to $Y$, because $Y\in C_v$ and $s_v\le M$. If the path avoids $\Nb[A]$,
then $Y\in B^{V\setminus\Nb[A]}(v,M)$, and Lemma~\ref{lem:maxpot} with $D=V\setminus\Nb[A]$ bounds the
contribution by $(1+(1-p)M/p)F_A(v)$; this case is empty if $v\in\Nb[A]$. If $Y\in\Nb[A]$, the
contribution is zero. Otherwise let $b$ be the first vertex after the last visit to $\Nb[A]$ and $a$ its
predecessor; then $a\in\partial A$, and the terminal segment from $b$ to $Y$ lies in $V\setminus\Nb[A]$
with length $l\le M$. The events that the segment is open and $|C^{V\setminus\Nb[A]}_Y|$ are increasing,
and on the first $C^{V\setminus\Nb[A]}_b=C^{V\setminus\Nb[A]}_Y$; Harris's inequality gives
$f_{V\setminus\Nb[A]}(b)\ge p^{l+1}f_{V\setminus\Nb[A]}(Y)$, so $F_A(Y)\le p^{-M-1}F_A(b)$. Summing over
last exits with $\operatorname{dist}(v,a)\le M$ bounds this contribution by $p^{-M-1}h_A(v)$. Dividing by
$u_p\ge u/2$ gives $Z=\max(2,(2/u)(1+2M/p_c))\le CM/u$ and $C_{\mathrm{map}}=2(2/p_c)^{M+1}/u$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:moments}]
Assume~\eqref{eq:heavy}, so that Proposition~\ref{prop:efficient} applies, and let $\Psi$ be as in
Lemma~\ref{lem:russo}, so $(1-p)\chi'\ge\chi^2\Psi(p)$.

\emph{Upper bound.} Expose $A=C_x$, $x\in O$, in an independent $p$-field and put
$\widehat\E[G(A)]=\E_p[(s_x/\chi)G(C_x)]$. For fixed $a$: if $a\in C_x$, all neighbours of $a$ lie in
$\Nb[C_x]$, where $F_A=0$. If $a\in\partial C_x$, then $a$ is closed and $C_x$ is one of its adjacent
clusters, say cluster $i$, with $n_i=s_x$. Conditionally on $C_x$ the bits outside $\Nb[C_x]$ are fresh;
for $b\sim a$ with $b\notin\Nb[C_x]$, in the same configuration $|C^{V\setminus\Nb[C_x]}_b|=s_b$, and if
$b$ is open its cluster is some $j\ne i$. Hence
\[
\begin{split}
\widehat\E\Bigl[\1\{a\in\Nb[A]\}\sum_{b\sim a}F_A(b)\Bigr]&=\chi^{-2}\E\Bigl[s_x\1\{a\in\partial C_x\}
\sum_{b\sim a,\ b\notin\Nb[C_x]}s_b\Bigr]\le\chi^{-2}\E\Bigl[\1\{a\text{ closed}\}n_i\,d\sum_{j\ne i}
n_j\Bigr]\\
&\le d\chi^{-2}\E[\1\{a\text{ closed}\}Q_a]\le dc_\sigma\Psi(p),
\end{split}
\]
the last step because $\E[\1\{a\text{ closed}\}Q_a]$ is constant on types with type average
$\chi^2\Psi$. Bounded degree gives $\widehat\E h_A(v)\le C'_{\mathrm{map}}\Psi(p)$ uniformly in $v$, and
iterating Lemma~\ref{lem:mappot} with $F_A(x)=0$ and stochasticity gives
$\widehat\E(K^j_pF_A)(x)\le C_{\mathrm{map}}Z^j\Psi(p)$, with a constant renamed.

\emph{Lower bound identity.} Fresh exterior exposure gives
$\E[s_xf_{V\setminus\Nb[C_x]}(v)]=\E[s_xs_v\1\{v\notin\Nb[C_x]\}]=\E(s_xs_v;\ C_x\ne C_v)$, since when
both are open, $v\notin\Nb[C_x]$ if and only if $C_v\ne C_x$. So
$\widehat\E(K^j_pF_A)(x)=\chi^{-2}\sum_{v\in O}K^j_p(x,v)\E_p(s_xs_v;\ C_x\ne C_v)$, as
in~\cite[Proposition~5.3]{OAINU}.

\emph{Diagonal loss.} Harris's inequality and Lemma~\ref{lem:sharpness} give the lower bound $c_0$
without distinctness, and the diagonal-loss identity of~\cite[Proposition~5.3]{OAINU} holds verbatim (if
$x$ is closed, $s_x=0$), with $\E s_x^2\le\kappa_p\chi_{\max}^3$ (Lemma~\ref{lem:tools}).

\emph{Conclusion.} The choice of $j$, the resulting lower bound $\Psi(p)\ge c_\gamma\chi^{-\gamma}$, the
inequality $\chi'\ge c\chi^{2-\gamma}$ (now from the lower bound in~\eqref{eq:russo-d}) and its
integration are verbatim. The transcript comparison is verbatim with site exploration, which makes at
most $(d+1)N$ site queries, so $\E_pL^b_N\le e^{(d+1)C_b}$. The final summation is verbatim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:susceptibility}]
As in~\cite[Proposition~5.5]{OAINU}, with these changes. The algorithm reveals the marks, then explores
each marked cluster by site queries: the marked vertex, then the neighbours of each discovered open
vertex. A non-marked vertex $z$ is queried only if some $y\in\Nb[z]$ is open with $C_y$ containing a mark,
so its revealment is at most $1/n+(d+1)\sup_y\E_p\min(1,s_y/n)\le(d+2)C_an^{-a}$, uniformly, by
Proposition~\ref{prop:moments}, the restriction coupling and monotonicity in $p\le p_c$. Increasing site
functions have resampling influence $2p(1-p)\Pp(\text{pivotal})$, and $F'(p)=\sum_z\Pp(z\text{ pivotal})$
by finite-product differentiation. The rest, including the covariance bound~\cite[Lemma~5.4]{OAINU}, is
verbatim.
\end{proof}

\subsection{The triangle trace}\label{app:trace}

Write $T=T_p$, $m_p=\norm{T_p}$ and $a_j=\tr T^j$. For a nonnegative invariant function $F$ of an
ordered pair of distinct \emph{nonempty} open clusters put
$\cD(F)=[\E_p\1\{o\text{ open}\}s_o^{-1}\sum_{B\ne C_o}F(C_o,B)]$, the sum over open clusters $B$, and
$k_J(A,B)=\sum_{x\in A,y\in B}J(x,y)$.

\emph{Rerooting.} $\cD(k_JF)=[\E_p\sum_vJ(o,v)F(C_o,C_v)\1\{o,v\text{ open},\ C_o\ne C_v\}]$ and
$\cD(F(A,B))=\cD(F(B,A))$, by transport from an open $x$ to each $y\in C_x$, as
in~\cite[Section~6]{OAINU}.

\emph{Contacts.} For distinct open clusters $A,B$, $k_s(A,B)\le k_{\Adj^2}(A,B)\le d^2k_s(A,B)$. Each
common boundary vertex $z$ gives a path $x\sim z\sim y$; conversely the middle vertex of such a path with
$x\in A$ and $y\in B$ is not in $A\cup B$, since distinct open clusters are not adjacent, so it lies in
$\partial A\cap\partial B$, and each $z$ carries at most $d^2$ such paths.

\begin{lemma}[{Contacts of two large clusters; site form of~\cite[Lemma~6.1]{OAINU}}]\label{lem:contacts}
Fix $0<\alpha<1/2$ and $\eps_1>0$ with $r=1/2+\eps_1-2\alpha<0$. Uniformly for $p_c/2\le p<p_c$ and
$L\ge1$, $\cD(k_s^2\1\{\min(|A|,|B|)\ge L\})\le CL^r$.
\end{lemma}

\begin{proof}
Fix $x,v$ and $H_n=\{x,v\text{ open},\ C_x\ne C_v,\ n\le\min(s_x,s_v)<2n\}$. The van den Berg--Kesten
inequality, monotone coupling and Proposition~\ref{prop:moments} give $\Pp(H_n)\le Cn^{-2\alpha}$.
\emph{Full score.} Explore $C_v$ by site queries: query $v$, then every unqueried neighbour of each
discovered open vertex, with cap $N=\lceil2(d+1)n\rceil$. When the exploration completes, the queried set
is exactly $\Nb[C_v]$, and $S_{\mathrm{full}}=\sum_{\text{queried}}(\omega_z-p)$ satisfies
$\Pp(|S_{\mathrm{full}}|>t)\le2e^{-2t^2/N}$. \emph{Exterior score.} Expose $A=C_x$ with $\partial A$, that
is, the bits of $\Nb[A]$. If $v\notin\Nb[A]$, explore the cluster of $v$ in $V\setminus\Nb[A]$ with the
same rule and cap; the queried bits are fresh, so the same tail bound holds. If $x$ is closed, set
$S_{\mathrm{ext}}=0$; this case never enters the next step, since $H_n\subseteq\{x\text{ open}\}$.
\emph{Difference.} On $H_n\cap\{s_v\le s_x\}$, $v$ is open and $C_v\ne C_x$, so $v\notin\Nb[A]$ and
$C_v\cap\Nb[A]=\varnothing$. Both explorations finish, since $|\Nb[C_v]|\le(d+1)s_v<N$, with queried sets
$\Nb[C_v]$ and $C_v\cup(\partial C_v\setminus\partial A)$; note $\partial C_v\cap A=\varnothing$ because the
clusters are not adjacent. The difference is $\partial A\cap\partial C_v$, which is all closed, so
exactly $S_{\mathrm{full}}-S_{\mathrm{ext}}=-p\,k_s(A,C_v)$. \emph{Conclusion.} Since $k_s\le|\partial C_v|
\le ds_v<2dn$ on this event, the rest of~\cite[Lemma~6.1]{OAINU} is verbatim and gives
$\E[k_s\1_{H_n}]\le Cn^r$. Finally $\cD(k_s^2\1\{\cdot\})\le\cD(k_{\Adj^2}k_s\1\{\cdot\})$; apply the
rerooting with $J=\Adj^2$. There are at most $d^2$ vertices $v$ with $\Adj^2(o,v)>0$, each with weight at
most $d$. The dyadic bins are as in~\cite{OAINU}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:trace}]
\emph{Russo for the trace.} By Lemma~\ref{lem:russo} and cyclicity, $a_3'=3\tr(T^2T')$ almost everywhere.
With $J=T^2$, Lemma~\ref{lem:russo} and the rerooting give
\[
(1-p)a_3'=3\cD(k_sk_J)+3\tr(JR_p).
\]
\emph{Terminal terms.} $\tr(JR_p)\le(1-p)a_2+\tr(T^2\Adj T)+\tr(T^3\Adj)=(1-p)a_2+2\tr(\Adj T^3)$. By
Lemma~\ref{lem:trace} with $A=T^3$ (positive semidefinite, invariant and bounded) and $B=\Adj$
(self-adjoint, invariant and bounded), $\tr(\Adj T^3)\le\norm\Adj\tr T^3\le da_3$. Also
$a_3\ge[\sum_yT(o,y)T(y,y)T(y,o)]=pa_2$, so $a_2\le a_3/p$. Hence
$0\le\tr(JR_p)\le((1-p)/p+2d)a_3\le Ca_3$.

\emph{Square bound and the small part.} The square bound of~\cite[Proposition~6.2]{OAINU} is verbatim,
since distinct clusters are disjoint witnesses. For the small-$A$ part, $k_s\le k_{\Adj^2}$; reroot with
$J'=\Adj^2$, expose $\Nb[A]$ with $A=C_o$, and use $v\notin\Nb[A]$, so that the exterior cluster is fresh.
This gives $\cD(k_sk_J\1\{|A|<L\})\le d^2c_\sigma a_3[\E s_o\1\{s_o<L\}]\le CL^{1-\alpha}a_3$. The large
part is Cauchy--Schwarz with Lemma~\ref{lem:contacts}, as in~\cite{OAINU}.

\emph{Differential inequality.} $a_3\ge p^3\ge(p_c/2)^3$ replaces $a_3\ge1$. So
$b=\sqrt{a_3}\ge(p_c/2)^{3/2}$ and $b'\le CL^{1-\alpha}b+Cb+CL^{1/4+\eps_1/2-\alpha}m_p^{3/2}$; the added
term $Cb$ has a bounded, hence integrable, coefficient. The exponent choices and the integration are
verbatim, using Proposition~\ref{prop:susceptibility}.
\end{proof}

\subsection{Deformation and escapes}\label{app:deformation}

\begin{proof}[Proof of Lemma~\ref{lem:basic}]\label{app:basic}
\emph{Weight bound.} $p^{-|I|}q^{-b}\le((2/p_c)(1-p_c)^{-d})^k$, and $\sum_uP(w_i=z)=
\sum_uP^i(u,z)=1$ for each step $i$, so $\sum_u\sum_{w\ni z}\mu_u(w)\le k+1$; choose $C$ accordingly.
\emph{Penalty bound.} Charge each counted template to an interior vertex of one fixed simple open path.
\emph{Monotonicity.} For an enlargement $(D',\omega')\ge(D,\omega)$ of a pair connected before, take a
template counted after. Every old simple open path is a new one, so it contains $I_w$ and, by
Lemma~\ref{lem:isolation}, $u$ and $v$. Hence the template was eligible in $D$, and open and pivotal
before. Blockers closed or absent after were closed or absent before, and the condition
$x,y\notin I_w$ is deterministic. \emph{Exhaustion.} The rest is as in~\cite[Lemma~7.2]{OAINU}, using
$\E|C_x|^2<\infty$ (Lemmas~\ref{lem:tools} and~\ref{lem:sharpness}): once an exhaustion contains
$C^D_x$, all counted templates agree, since their blockers lie in $\Nb[C^D_x]$ and are closed or absent
both before and after they enter.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:deletion}]
\emph{Reduction to a visit.} Suppose that $W^D_t(v,y)>W^{D\setminus A'}_t(v,y)$. If the connection is
destroyed, every old simple path visits $A'$. Otherwise a template is newly counted after deletion. It is
eligible in $D$, its interior is open, and the terminal condition is unchanged. Either an interior vertex
was not pivotal before, in which case an old simple path avoiding it visits $A'$; or a blocker
$\beta\in A'$ was open before, in which case $\beta\sim z$ for some interior $z\notin A'$, and every
surviving simple path, being an old one, visits $z\in\Nb[A']$. So the whole loss is at most the
indicator that some old simple open $v$--$y$ path in $D$ visits $\Nb[A']$. \emph{Splitting.} Split at the
visited $z$: a prefix containing $z$, and a suffix that is empty ($z=y$) or runs from $N(z)$ to $y$; the
two are disjoint witnesses, and the van den Berg--Kesten inequality gives
$\E(W^D-W^{D\setminus A'})\le\sum_{z\in\Nb[A']}T_0(v,z)(I+\Adj T_0)(z,y)$. \emph{Summing} over $y$,
$\sum_y(I+\Adj T_0)(z,y)\le1+d\chi_0^+\le(1/p+d)\chi_0^+$, since $\chi_0^+\ge p$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:correlation}]
\emph{Exposure.} Expose $A=C^D_u$ with its closed boundary, that is, the bits of $\Nb[A]\cap D$. Then
$X^D_t(u)$ is determined: counted templates have interior and terminals in $A$ and blockers in
$\Nb[A]$, and a blocker in $A$ would be open, so the template would not be counted. The bits of
$D\setminus\Nb[A]$ are fresh. \emph{Deleting $\Nb[A]$ changes nothing outside.} For $v\notin\Nb[A]$, which
is forced when $v$ is open and $C_v\ne A$, $C^D_v\cap\Nb[A]=\varnothing$, and weighted connections from
$v$ in $D$ and in $D\setminus\Nb[A]$ agree exactly: eligibility and pivotality are cluster-internal, and a
blocker of a template inside $C_v$ cannot lie in $A$, since it would be open and adjacent to $C_v$, so it
is closed or absent in both domains. Including $v\in\Nb[A]$ by the zero convention,
$\E(X(u)X(v);\ C_u\ne C_v)=\E[X^D_t(u)s^{D\setminus\Nb[A]}_t(v)]$. \emph{Error.} Apply
Lemma~\ref{lem:deletion} with $A'=\Nb[A]\cap D$, and note $\Nb[A']\subseteq\{z:\operatorname{dist}(z,A)\le
2\}$. By (H1), $\sum_{z\in\Nb[A']}T_0(v,z)\le c_{\mathrm{nb}}(p)\sum_{a\in A}T_0(v,a)$, and by
Lemma~\ref{lem:tools}, $\E(|A|\1\{a\in A\})\le\kappa_p\chi_0^+T_0^2(u,a)$. So
$C'=C_{\mathrm{del}}c_{\mathrm{nb}}\kappa_p$, evaluated at $p=p_c/2$, works.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:endpoint}]
Let $F=\{\pi_0,\dots,\pi_{l-1}\text{ open}\}$, so $\Pp(F)=p^l$. Templates counted for $b\lr y$ whose
interior meets the path have total weight at most $(l+1)c_k/k$. For the others, interior pivotality for
$z\lr y$ holds by concatenation, and $z\notin I_{w'}$ because $z$ lies on the path; blockers and
eligibility are unchanged. Harris's inequality for $\1_F$ and $W^D_t(z,y)$, both increasing by
Lemma~\ref{lem:basic}, finishes the proof.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:smoothing}]
The proof of~\cite[Lemma~8.2]{OAINU} applies verbatim with $T_0(b,b)=p$ and $\tr T_0=p$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:escapes}]
Use the labelled experiment of~\cite[Lemma~8.1]{OAINU}. Replace the event that the escape avoids every
raw-path vertex other than the start by the \emph{site avoidance event}: every escape vertex other than
the start is at graph distance at least $2$ from every raw-path vertex other than the start. Since
$I_w\subseteq\cW(w)\setminus\{u,v\}$, this keeps the escape inside $D_w=V\setminus(\Nb[I_w]\setminus
\{u,v\})$. The event refers only to the vertex set of the raw path and the escape, so rooted reversal
transfers its bound from $u$ to $v$ unchanged.
\begin{itemize}
\item \emph{Deterministic part.} $\operatorname{dist}(g_{-i},g_j)=i+j\ge2$ for $i,j\ge1$ along the
geodesic segments, so the negative half never violates avoidance against the positive half.
\item \emph{Near-collision bounds.} Replace each point collision by membership in $\Nb[x]$, which costs a
factor at most $d+1$: a middle time $r$ near a negative-segment vertex $g_{-i}$, $i\ge1$, has probability
at most $(d+1)\rho^r$, and zero for $r<J+i-1$; a tail time $l$ near a positive-segment vertex has
probability at most $(d+1)\rho^l$, and zero for $l<J$; a tail--middle collision has
$\sum_xP^l(g_{-J},x)((I+\Adj)P^r)(x,g_J)\le(1+d)\rho^{l+r}$, and zero for $l+r<2J-1$. So
$E^s_J\le(d+1)c_*^{-1}(2(J+1)\sum_{r\ge J-1}\rho^r+\sum_{n\ge2J-1}(n+1)\rho^n)\to0$.
\item \emph{Suffix collisions.} $\norm{(I+\Adj)\nu H_{J,i}}\le(1+d)\sqrt{c_\sigma}c_*^{-1}\rho^L$, so
$F^s_J=(d+1)F_J$, in the notation of~\cite[Lemma~8.1]{OAINU}.
\item \emph{$\operatorname{dist}(u,v)\ge3$} is unchanged, and any $u$--$v$ path has length at least
$\operatorname{dist}(u,v)\ge3$, so $\ell_w\ge3$.
\item \emph{Potential test.} Over $S=\Nb[\Nb[I_w]]$, with $|S|\le(1+d+d^2)(k+1)$, using
Lemma~\ref{lem:smoothing}.
\item \emph{Constants.} The order of choice ($J$, then $L_0$, then $k_0$), the domination and
$b_*=\vartheta_0/(2D_J)$ are as in~\cite[Lemma~8.1]{OAINU}.\qedhere
\end{itemize}
\end{proof}

\subsection{Proof of Theorem~\ref{thm:unimod}}\label{app:conclusion}

We follow the proof of~\cite[Theorem~2.6]{OAINU} in~\cite[Section~9]{OAINU}, with these changes, in its
order.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{Setup.} Suppose that $T_{p_c}$ is unbounded. Put $p_0=p_c/2$ and, for $p_0\le p<p_c$,
$\delta=p_c-p$, $S=\log(1/\delta)$, $m_0=\norm{T_p}$, $R=\chi_0^+/m_0\ge1$ and $a_3=\tr(T_p^3)$; here
$R\ge1$ since $m_0\le\chi_0^+$.
\item \emph{Lower bound on $m_0$.} Sprinkling (Lemma~\ref{lem:sprinkling}) with $a=\delta/(1-p)$ would
bound $T_{p_c}$ if $ad(1+dm_0)<1$. Hence $m_0\ge(1-p)/(d^2\delta)-1/d\ge c\delta^{-1}$ for small
$\delta$. With Propositions~\ref{prop:susceptibility} and~\ref{prop:trace}, and
$(p_c/2)^3\le a_3\le C_\eta\delta^{-\eta}$, this gives $\log R=o(S)$ and $|\log a_3|=o(S)$.
\item \emph{Row comparison.} $s^V_t(z)\ge c_f\chi_t$ whenever $tc_k\le1$, with $c_f=e^{-(L_f+1)}p_0^{L_f}$,
by Lemma~\ref{lem:endpoint} along a path of length at most $L_f$ to an orbit maximizing $s^V_t$, where
every vertex is within distance $L_f$ of every orbit.
\item \emph{Fixing $\tau$.} Choose $0<\tau<c_f/(4c_\sigma C_{\mathrm{del}}(p_0))$ and the constants of
Lemma~\ref{lem:escapes} for this $\tau$. Then $p^{2j}\ge c(kR)^{-C_2}$ for $k\ge k_0$ and $R\ge1$, as
in~\cite[Section~9]{OAINU}. With $\lambda=-\log\rho>0$ choose $K_*$ with $\lambda K_*>C_2+4$, and put
$A_\delta=\log(2R)+\log(2+a_3)+\log S$, $k=\lceil K_*A_\delta\rceil$, $B_*=(kR)^{C_2+2}$ and
$t_*=B_*/m_0$. Then $k\to\infty$, $k=o(S)$, and $B_*\rho^k=o(1)$, $R^2a_3\rho^k=o((kR)^{-C_2})$ and
$t_*jc_k=o(1)$, as in~\cite[Section~9]{OAINU}; the last estimate also gives $t_*(j+1)c_k=o(1)$ and
$t_*c_k=o(1)$.
\item \emph{Retained norm.} Proposition~\ref{prop:norm} and $B_*\rho^k=o(1)$ give $m_t\ge m_0/2$ and
$\chi_t\ge m_0/(2c_\sigma)$ on $0\le t\le t_*$, using $m_t\le c_\sigma\chi_t$ (Lemma~\ref{lem:basic}).
\item \emph{Positive term.} For a raw path selected by Lemma~\ref{lem:escapes}, with escape endpoint $z$,
Lemma~\ref{lem:deletion} with $A'=I_w\cup B_w$ (so $\Nb[A']\subseteq\Nb[\Nb[I_w]]$), the escape bound,
the row comparison and the retained norm give
\[
s^{D_w}_t(z)\ge c_f\chi_t-C_{\mathrm{del}}\chi_0^+\tau/R=c_f\chi_t-C_{\mathrm{del}}\tau m_0\ge
(c_f-2c_\sigma C_{\mathrm{del}}\tau)\chi_t\ge(c_f/2)\chi_t.
\]
Lemma~\ref{lem:endpoint} along the two escapes gives $s^{D_w}_t(u)s^{D_w}_t(v)\ge e^{-2t(j+1)c_k}p^{2j}
(c_f\chi_t/2)^2$, and since such paths have $\E_{\mathrm{path}}$-probability at least $b_*$,
$\E_{\mathrm{path}}[\1\{\ell_w\ge3\}s^{D_w}_t(u)s^{D_w}_t(v)]\ge c_1(kR)^{-C_2}\chi_t^2$ on $[0,t_*]$.
\item \emph{Error and contradiction.} The error in Proposition~\ref{prop:decrease} is
$C'(\chi_0^+)^2\rho^ka_3=C'R^2m_0^2\rho^ka_3\le4C'c_\sigma^2R^2\rho^ka_3\chi_t^2=o((kR)^{-C_2}\chi_t^2)$,
and the prefactor $e^{-2tc_k}$ is bounded below on $[0,t_*]$. So $-\chi_t'\ge c_2(kR)^{-C_2}\chi_t^2$ on
$[0,t_*]$. Integrating, $1/\chi_{t_*}\ge c_2(kR)^{-C_2}t_*=c_2(kR)^2/m_0$, while the retained norm gives
$1/\chi_{t_*}\le2c_\sigma/m_0$. These are incompatible as $kR\to\infty$. Hence $T_{p_c}$ is bounded.
\qed
\end{enumerate}

\section{The vertex-transitive case}\label{app:cocycle}\label{app:vt}

For vertex-transitive graphs, Theorem~\ref{thm:b8} combines Lemma~\ref{lem:cocycle} with the site
tilted-threshold separation of Tran and Nguyen. This deduction is not needed for Theorem~\ref{thm:main},
since Theorem~\ref{thm:b8} covers vertex-transitive graphs too.

\begin{proposition}[{Tran--Nguyen~\cite[Proposition~5.5]{TN26} and Hutchcroft}]\label{prop:vt}
Let $G$ be an infinite, connected, locally finite, vertex-transitive graph whose automorphism group is
nonunimodular. For Bernoulli site percolation:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $\norm{T_p}_{2\to2}\le\chi_{p,\lambda}(v)$ for every $p\in[0,1]$ and $\lambda\in\R$;
\item $p_c<p_t=p_c(1/2)\le\ptwo\le p_u$, so in particular $p_c<\ptwo\le p_u$;
\item $\norm{T_{p_c}}_{2\to2}\le\chi_{p_c,1/2}(v)<\infty$, and $\sup_{0\le p<p_c}\norm{T_p}_{2\to2}=
\norm{T_{p_c}}_{2\to2}$.
\end{enumerate}
\end{proposition}

Here $\chi_{p,\lambda}(v)$ does not depend on $v$. The proof identifies the objects
of~\cite[Section~5]{TN26} with Hutchcroft's for the site kernel: the same modular function, the same
normalization in $\lambda$, and $p_{st}=p_c(1/2)=p_t$. Neither source states the combined inequality.

\paragraph{The objects of~\cite[Section~5]{TN26}.} The standing hypothesis of~\cite[Section~5]{TN26} is
that $G$ is infinite, connected, locally finite and vertex-transitive, with nonunimodular canonical
action, and $\Delta=\Delta_{\Aut(G)}$ is taken from~\cite[Section~2.1]{HutNU}; for transitive $\Gamma$
this is $\Delta(x,y)=|\Stab_yx|/|\Stab_xy|$. The fixed-root transport~\cite[(5.30)]{TN26} is the tilted
mass-transport principle~\cite[Proposition~2.2]{HutNU} with the random root replaced by $v$, which is
legitimate for transitive $\Gamma$. The site tilted susceptibility
$\chi_{p,\lambda}(v)=\sum_u\Pp_p(v\lr u)\Delta(v,u)^\lambda$ of~\cite[Auxiliary Lemma~5.A]{TN26} is
Hutchcroft's $X_{p,\lambda}(v)$ for the site kernel $\tau_p=T_p$, with the same exponent convention, and
$p_{sc}(\lambda)=\sup\{p:\chi_{p,\lambda}(v)<\infty\}$ is Hutchcroft's $p_c(\lambda)$ for $\tau_p$. The
conditional version $\widehat\chi_{p,\lambda}=\chi_{p,\lambda}/p$ of~\cite[(5.13)]{TN26} has the same
finiteness set for $p>0$. The $u=v$ term is $\Pp_p(v\lr v)=p$ in both. Finally, \cite{TN26} defines
$p_{st}=p_{sc}(1/2)$, while Hutchcroft defines $p_t=\sup\{p:X_{p,\lambda}<\infty\text{ for some }\lambda\}$;
for the site kernel these agree. Indeed $p_t\ge p_{st}$ is trivial; conversely, if
$\chi_{p,\lambda}<\infty$, then~\cite[(5.30)]{TN26} applied to $F(a,b,\omega)=\1\{a\lr b\text{ in }
\omega\}\Delta(a,b)^\lambda$, which vanishes unless $a$ and $b$ are open, and $\Delta(x,v)=\Delta(v,x)^{-1}$
give $\chi_{p,\lambda}(v)=\chi_{p,1-\lambda}(v)$, and Cauchy--Schwarz against $\Pp_p(v\lr\cdot)$ gives
$\chi_{p,1/2}\le(\chi_{p,\lambda}\chi_{p,1-\lambda})^{1/2}<\infty$, so $p\le p_{sc}(1/2)$, as in the
proof of~\cite[Proposition~5.5]{TN26}.

\paragraph{The inputs of~\cite[Proposition~5.5]{TN26}.} Its hypotheses, the estimates (5.23)--(5.26),
(5.34), (5.59)--(5.60) and (5.73) there, are each derived inside~\cite[Section~5]{TN26} from earlier
material of that section and from the external results cited there, including the tilted
mass-transport principle~\cite[Proposition~2.2]{HutNU} and site sharpness~\cite{AV08}. Only~(5.26) and~(5.34)
enter the inequality $p_{sc}<p_{sc}(\lambda)\le p_{st}$; its proof applies (5.34) with $1-\eps=3/4$ and
(5.26) with $\eta=1/2$, and both exponents match. We use~\cite[Lemma~5.2(2)--(3)]{TN26} as a cited
input; its proofs have not been checked line by line here.

\begin{proof}[Proof of Proposition~\ref{prop:vt}]
(1) $T_p$ is nonnegative and symmetric, and $\chi_{p,\lambda}(u)$ does not depend on $u$, by invariance
and transitivity; apply Lemma~\ref{lem:cocycle}.
(2) The hypothesis of~\cite[Section~5]{TN26} is the present one, so~\cite[Proposition~5.5]{TN26} gives
$p_c<p_{sc}(\lambda)\le p_{st}$ for $0<\lambda<1$; at $\lambda=1/2$, $p_c<p_{st}=p_t$. Since
$\chi_{p,\lambda}(v)$ is nondecreasing in $p$, every $p<p_{st}$ has $\chi_{p,1/2}<\infty$, hence
$\norm{T_p}<\infty$ by~(1), and $\ptwo\ge p_t$. The bound $\ptwo\le p_u$ is
Lemma~\ref{lem:threshold-order}.
(3) By~(2) there is $p'>p_c$ with $\chi_{p',1/2}<\infty$, hence $\chi_{p_c,1/2}<\infty$, and~(1) bounds
$\norm{T_{p_c}}$. The supremum identity is Lemma~\ref{lem:passage}.
\end{proof}

\section{The quasi-transitive form of Tran--Nguyen's argument}\label{app:b8}

This appendix proves Theorem~\ref{thm:b8}(1). We run~\cite[Section~5]{TN26} in the setting of
Section~\ref{sec:b8-setting}. Appendix~\ref{app:b8-devices} proves the devices of
Section~\ref{sec:b8-devices} whose proofs are deferred, Appendix~\ref{app:b8-list} lists the changes, and
Appendix~\ref{app:DT} proves Proposition~\ref{prop:DT}. We write TN(5.$\ast$), TN~Lemma~5.2, TN~Proposition~5.5
and so on for the equations and numbered statements of~\cite{TN26}; unprefixed numbers refer to this
paper. Every statement of~\cite[Section~5]{TN26} not mentioned below is used as written; every statement
that changes is listed in the order of~\cite{TN26}, either as ``as written except'' or with a replacement
proof. The common degree of~\cite{TN26} becomes the maximal degree $d$; every use of it is an upper bound
on neighbour counts, boundary sizes, connector costs or path counts. ``Root'' means a vertex $v$ with the
law $\widehat\Pp^{v,x}=\Pp_p(\,\cdot\mid v\text{ open},\ R_v=x)$, and
$\widehat\E^{m,n}_p(k;a)=\sup_{v,x}\widehat\E^{v,x}_p[(X^{m,n}_k(v))^a]$ keeps its definition~\tn{5.31} as a
supremum over all $v\in V$ and $x\in[0,1)$.

\subsection{Proofs of the devices}\label{app:b8-devices}

\begin{proof}[Proof of Lemma~\ref{lem:Q1}]
Let $y'$ be a sloped vertex at minimal distance from $y$, so $\operatorname{dist}(y,y')\le
R_{\mathrm{sl}}$. On a shortest path from $y$ to $y'$ every vertex before $y'$ is a plateau vertex, by
minimality, and a step from a plateau vertex keeps $h$ unchanged by (S3); so the path is level. Step from
$y'$ to a strictly lower neighbour, which lowers $h$ by at least $\delta_0$, and repeat from the new
vertex. After $\lceil t/\delta_0\rceil$ rounds, each of length at most $R_{\mathrm{sl}}+1$, the height has
dropped by at least $t$, and the last step is strict. The reversed statement is identical, with a
strictly higher neighbour of a sloped vertex.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:Q2}]
Apply Lemma~\ref{lem:Q1} with $t=(R^*+1)t_0$; this gives a nonincreasing path from $y$ to $y'$ with
$h(y')\le h(y)-(R^*+1)t_0$, of length at most $L(t)$. Append a shortest path from $y'$ to $O^*$, of
length at most $R^*$; along it, $h\le h(y')+R^*t_0\le h(y)-t_0$. The endpoint $q$ satisfies
$h(q)\ge h(y')-R^*t_0\ge h(y)-L(t)t_0-R^*t_0$. Take $M_*=L(t)+R^*$ and $H_*=(L(t)+R^*)t_0$, and
loop-erase if needed. The case (up) is the mirror image.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:Q5}]
All three quantities are orbit-invariant, so we may replace $v$ by a vertex $v'$ in its orbit with
$\operatorname{dist}(u,v')\le R^*$, and fix a path $\pi$ from $u$ to $v'$ of length at most $R^*$. Let
$c_\Delta=\min\{\Delta(u,v')^\lambda,1\}\ge e^{-|\lambda|t_0R^*}$. Part~(a) is Hutchcroft's inequality
$\chi(u)\ge\tau_p(u,v')\Delta^\lambda(u,v')\chi(v')$~\cite[proof of Proposition~3.1]{HutNU}, with
$\tau_p(u,v')\ge p^{R^*+1}$. For~(b) and~(c), let $f\ge0$ be increasing with $f(0)=0$. On $\{\pi\text{
open}\}$, $K_u=K_{v'}$ and $|K_u|_{u,\lambda}=\Delta(u,v')^\lambda|K_{v'}|_{v',\lambda}$, by the cocycle
identity. Under $\widehat\Pp^u$, a product measure on $V\setminus\{u\}$, Harris's inequality gives
$\widehat\E^u[f(|K_u|_{u,\lambda})]\ge p^{R^*}\widehat\E^u[f(\Delta(u,v')^\lambda|K_{v'}|_{v',\lambda})]$,
and Harris's inequality for the increasing event $\{u\text{ open}\}$ gives $\widehat\E^u[f(\cdot)]\ge
\E_p[f(\cdot)]$. Since $f(0)=0$ and $K_{v'}=\varnothing$ when $v'$ is closed,
$\E_p[f(\cdot)]=p\,\widehat\E^{v'}[f(\cdot)]$. Take $f(s)=s^a$ for~(b), where $\Delta^{\lambda a}\ge
c_\Delta$; and $f(s)=1-e^{-\theta s}$ for~(c), where concavity gives $1-e^{-\theta cs}\ge\min(c,1)(1-e^{-\theta s})$. So
$c_5=p^{R^*+1}c_\Delta$ works.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:5G}]
We follow~\cite{TN26}, with $z^\pm$ replaced as follows. For the first inequality, mark
$z\in K_v\cap L_{j-1}(v)$ and take the path of Lemma~\ref{lem:Q1} (up) from $z$ with $t=t_0$,
truncated at its first visit $w$ to $L_j(v)$ (S5); its sites lie in $L_{j-1,j}(v)$, at heights at most
$t_0(j+x)<0=h_v(v)$. For the second, with $z\ne v$, mark $z\in K_v\cap L_{j+1}(v)$ and take the path of
Lemma~\ref{lem:Q1} (down) from $z$, truncated at its first visit to $L_j(v)$; its heights are at most
$h_v(z)<0$, since $v$ is the unique peak. The case $z=v$ is possible only when $j=-1$, since $v\in
L_0(v)$. If $v$ is sloped, first step to a strictly lower neighbour and continue as above. If $v$ is a
plateau vertex, $P_v$ forces $K_v=\{v\}$, so $F_j=0$ for $j\le-1$ while $F_0>0$; this is why the case
$j=-1$ needs sloped $v$. The map opens the path and closes its neighbours outside $K_v$ and the path;
$v$ stays the unique peak and $w$ is counted by $X_j(v)$. For fixed $(v,x)$ the path depends only on
$z$, at most $(d+1)(L(t_0)+2)$ coordinates change, Lemma~\ref{lem:Q0} applies to each marked $z$, and the
map $z\mapsto w$ is at most $d^{L(t_0)+2}$-to-one. The proof of~\tn{5.67} uses~\tn{5.66} at
$j-1$, $j$ and $j+1$, so it inherits the stated ranges.
\end{proof}

\subsection{The change list}\label{app:b8-list}

\paragraph{Standing hypothesis.} Replace it by: $G$ infinite, connected, locally finite and
quasi-transitive, and $\Gamma=\Aut(G)$ nonunimodular; $\Delta$ is the quasi-transitive modular function
(S1).

\paragraph{$t_0$, $z^\pm$, $H_t$, $A^s_p$, \tn{5.1}--\tn{5.4} and left continuity.}
\begin{itemize}
\item Delete the choice of neighbours $z^\pm$ with $\log\Delta(z,z^\pm)=\pm t_0$; such neighbours need not
exist, for instance at pendant vertices.
\item For each vertex $v$ put $H_t(v)=\{z:h_v(z)\ge t\}$, $A^s_{p,v}(t)=\Pp_p(v\lr H_t(v)\text{ inside }
H_0(v))$ and $\widehat A^s_{p,v}=A^s_{p,v}/p$, and let $a(t)=\inf_v\widehat A^s_{p,v}(t)$, a minimum over
orbits.
\item \emph{Replacement for \tn{5.1}:}
\begin{equation}\label{eq:51}
\widehat A^s_{p,v}(t+s)\ge p\,\widehat A^s_{p,v}(t)\,a(s),\qquad\text{hence}\qquad a(t+s)\ge p\,a(t)a(s)
\qquad(s,t\ge0).
\end{equation}
Let $W=H_0(v)\setminus H_t(v)$, explore the open cluster $K$ of $v$ in $W$, and let $E_1$ be the event
that $K$ has a neighbour in $H_t(v)$. If $v\lr H_t(v)$ inside $H_0(v)$, the first vertex of a
witnessing path in $H_t(v)$ is preceded by a vertex of $K$, so $E_1$ contains this event. On $E_1$ choose
a neighbour $w\in H_t(v)$ of $K$ measurably from the exploration. By Lemma~\ref{lem:Q3} the labels of
$H_t(v)$ are untested. The event
\[
E_2(w)=\{w\text{ open},\ w\lr H_{t+s}(v)\text{ inside }H_t(v)\}
\]
depends only on them and contains $\{w\lr H_s(w)\text{ inside }H_0(w)\}$, because $h_v(w)\ge t$; so conditionally
$\Pp(E_2(w))\ge A^s_{p,w}(s)\ge pa(s)$. Finally $E_1\cap E_2(w)$ is contained in
$\{v\lr H_{t+s}(v)\text{ inside }H_0(v)\}$; divide by $p$. This replaces the one-layer buffer $t_0$ of~\tn{5.1}, and no site tested on the
first interface is used.
\item \emph{Replacement for \tn{5.2}--\tn{5.4}.} With $c_p=-\log p$ and $f(t)=-\log a(t)$, \eqref{eq:51} gives
$f(t+s)\le f(t)+f(s)+c_p$, so $b(n)=f(nt_0)+c_p$ is subadditive. By Fekete's lemma and monotonicity of
$a$, $\alpha^s_p=\lim_t-t^{-1}\log a(t)$ exists, $\alpha^s_p=\inf_nb(n)/(nt_0)$, and
$a(t)\le p^{-1}e^{t_0\alpha^s_p}e^{-\alpha^s_pt}$. The factor $e^{t_0\alpha^s_p}$ is finite: forcing a path
of Lemma~\ref{lem:Q1} (up) gives $a(t)\ge p^{L(t)}$ up to a constant, so
$\alpha^s_p\le|\log p|\limsup_tL(t)/t=|\log p|(R_{\mathrm{sl}}+1)/\delta_0<\infty$.
\item \emph{Uniformity in the root.} $\widehat A^s_{p,v}(t)\ge p^{M_*+1}\widehat A^s_{p,w}(t)$ for all
$v,w,t$: Lemma~\ref{lem:Q2} (up) from $v$, targeting the orbit of $w$, gives a path $\pi$ to $w'$ in that
orbit with all heights at least $h(v)$ and $h(w')>h(v)$, so $H_0(w')\subseteq H_0(v)$ and
$H_t(w')\subseteq H_t(v)$, and Harris's inequality for $\{\pi\text{ open}\}$ with the endpoint change of
Lemma~\ref{lem:Q5} gives the claim. Hence $\sup_v\widehat A^s_{p,v}(t)\le p^{-M_*-1}a(t)\le
p^{-M_*-2}e^{t_0\alpha^s_p}e^{-\alpha^s_pt}$, which is \tn{5.4} uniformly in the root, and
$-t^{-1}\log\widehat A^s_{p,v}(t)\to\alpha^s_p$ for every $v$.
\item \emph{Left continuity.} As written: $a(t)$ is a minimum of finitely many orbit functions
$\widehat A^s_{p,O}(t)$, each left-continuous and increasing in $p$, as in~\cite[Lemma~5.5]{HutNU}, so
$a(t)$ is left-continuous and increasing, and $-\log a(t)+c_p$ is left-continuous and decreasing. The
normalization remarks \tn{5.2}--\tn{5.3} are as written with $\widehat A^s_p$ replaced by $a$.
\end{itemize}

\paragraph{TN~Theorem~5.1 and the layer set-up.} TN~Theorem~5.1, $\alpha^s_{p_c}=1$, is neither
needed nor claimed. \tn{5.6} is as written (S5). Delete~\tn{5.7}, the implication $u\in L_k(v)\Rightarrow
u^+\in L_{k+1}(v)$; its uses are replaced below. The conditional laws and \tn{5.8}--\tn{5.9} are as written;
they are site BK and tree bounds and use no transitivity.

\paragraph{$p_c(\lambda)$, TN~Auxiliary Lemma~5.A, \tn{5.12}--\tn{5.13} and $p_{st}$.}
\begin{itemize}
\item $p_c(\lambda)=\sup\{p:\chi_{p,\lambda}(v)<\infty\}$ does not depend on $v$ by
Lemma~\ref{lem:Q5}(a), and $\sup_u\chi_{p,\lambda}(u)=\chi^*_{p,\lambda}$ is a maximum over orbits.
Positivity is as written.
\item $p_c(\lambda)<1$ for $0\le\lambda<1/2$: for $\lambda=0$ this is $p_c<1$, below; for $\lambda>0$ the
paragraph of~\cite{TN26} is as written except that the path and its endpoint $\gamma o$ come from
Lemma~\ref{lem:Q2} (up) with target the orbit of $o$, giving $\Delta(o,\gamma o)\ge e^{t_0}>1$ and a
path of length at most $M_*$; the translates argument, $\Delta(o,\gamma^no)=\Delta(o,\gamma o)^n$, is as
written.
\item TN~Auxiliary Lemma~5.A: ``Transitivity makes the supremum equal to $\chi_{p,\lambda}(v)$'' becomes ``the
supremum is at most $\chi^*_{p,\lambda}$'', so $\frac d{dp}\chi_{p,\lambda}(v)\le C(\chi^*_{p,\lambda})^2$;
and $Y_{\Lambda_R}(s)\le\chi_{s,\lambda}(v)$ becomes $Y_{\Lambda_R}(s)\le\chi^*_{s,\lambda}$. The
divergence at the threshold and \tn{5.12} are then as written for $\chi^*$, and Lemma~\ref{lem:Q5}(a)
transfers \tn{5.12} to every root: $\widehat\chi_{q-\eps,\lambda}(v)\ge c\eps^{-1}$ for every $v$.
\item \tn{5.13} is as written. The fixed-root symmetry $\widehat\chi_{p,\lambda}=\widehat\chi_{p,1-\lambda}$
becomes the averaged symmetry $\widehat\E_\mu\widehat\chi_{p,\lambda}(\rho)=\widehat\E_\mu
\widehat\chi_{p,1-\lambda}(\rho)$, which is Lemma~\ref{lem:Q4} with $F(a,b)=\1\{a\lr b\}\Delta(a,b)^\lambda$;
by Lemma~\ref{lem:Q5}(a), $p_c(\lambda)=p_c(1-\lambda)$. $p_{st}=p_c(1/2)$ as written.
\end{itemize}

\paragraph{Magnetization, \tn{5.14}--\tn{5.26} and TN~Auxiliary Lemmas~5.B--5.D.} This replaces the averaging;
every root-local step is as written.
\begin{itemize}
\item With $q=p_c(\lambda)$ and $0\le\lambda<1/2$, the temporary hypothesis
$\widehat\E^v_q[|K_v|^{(1+\eta)/2}_{v,\lambda}]<\infty$ is taken at one root; by Lemma~\ref{lem:Q5}(b) it
holds at every root, with finite supremum.
\item TN~Auxiliary Lemmas~5.B and~5.C, \tn{5.14}, the conditioning construction and \tn{5.15} are as written at a
fixed root. In TN~Auxiliary Lemma~5.D, delete the sentence asserting that transitivity makes the last
moment independent of $z$; $M_a=\sup_z\widehat\E^z[|K_z|^a_{z,\lambda}]$ is finite by
Lemma~\ref{lem:Q5}(b), and \tn{5.16} is as written, with $M_\Delta$ a maximum over finitely many edge
orbits. \tn{5.17} is as written at a fixed root.
\item \tn{5.17}$\to$\tn{5.18}: take $\widehat\E_\mu$, that is, set $v=\rho\sim\mu$, before splitting according
to $\Delta(\rho,u)\le1$ or $>1$, and apply Lemma~\ref{lem:Q4} in place of~\tn{5.30}, after integrating out the ghosts, to
\[
F(a,b)=\1\{a\lr b,\ \Delta(a,b)>1\}e^{-\theta|K_a|_{a,\lambda}}\Delta(a,b)^{\lambda(1+\delta)}.
\]
The transported sum is
\[
\widehat\E_\mu\sum_{u\in K_\rho}\1\{\Delta(\rho,u)<1\}e^{-\theta|K_u|_{u,\lambda}}\Delta(\rho,u)^{1-\lambda(1+\delta)},
\]
which is \tn{5.18} at $\rho$; the following
estimates are pointwise.
\item \tn{5.19}, averaged: $\widehat\E_\mu\widehat\Pp^\rho(G_{\rho,\theta}(K_\rho)\ge2,\ D^c_\rho)\le
C(p/(1-p))\theta^{1+\delta}\chi_\theta$ with $\chi_\theta=\widehat\E_\mu\widehat\chi_{p,\lambda,\theta}(\rho)$. \tn{5.20}--\tn{5.21}
are root-local; with $M_\theta=\widehat\E_\mu\widehat M_{p,\lambda,\theta}(\rho)$, $\widehat\E_\mu\widehat\Pp^\rho
(T_\rho=1)=\theta\partial_\theta M_\theta$ and $\widehat\E_\mu\widehat\Pp^\rho(D_\rho)\le(\max_v\widehat M_\theta(v))^2\le
c_5^{-2}M_\theta^2$ by Lemma~\ref{lem:Q5}(c), uniformly in $\theta>0$.
\item \tn{5.22}, averaged: $M_\theta\le CM_\theta^2+\theta\partial_\theta M_\theta+C(p/(1-p))\theta^{1+\delta}\partial_\theta M_\theta$, the averaged
form of~\cite[Lemma~4.3]{HutNU} with the site constants.
\item \tn{5.23}--\tn{5.25} are as written with $\varphi(\theta)=M_\theta$ at $p=q$: $\varphi'(0+)=\infty$ by \tn{5.12} at
every root; $\psi(t)\le-\log(1-t)$ since $X\ge1$ at every root; and \tn{5.25} uses the averaged moment,
finite by Lemma~\ref{lem:Q5}(b).
\item \tn{5.26}: the induction and contradiction are as written, and give
$\widehat\E_\mu\widehat\E^\rho_{p_c(\lambda)}[|K_\rho|^{(1+\eta)/2}_{\rho,\lambda}]=\infty$. Every orbit
has positive weight, so by Lemma~\ref{lem:Q5}(b),
\begin{equation}\label{eq:526}
\widehat\E^v_{p_c(\lambda)}[|K_v|^{(1+\eta)/2}_{v,\lambda}]=\infty\qquad\text{for every }v,\ 0\le\lambda<
1/2,\ \eta>0.
\end{equation}
\end{itemize}

\paragraph{TN~Auxiliary Lemmas~5.E and~5.F, $p_c<1$ and the root-peak denominator.} TN~Auxiliary Lemma~5.E and
the Reimer remarks are general and as written; \tn{5.27} is as written; delete \tn{5.28}, whose role is taken
by the surgery in the subcritical-peak item below. TN~Auxiliary Lemma~5.F is replaced by the site theorem
for nonunimodular groups~\cite[Theorem~1.2]{Pei26b}: if $\Aut(G)$ is nonunimodular and $p_c<1$, critical
site percolation has almost surely no infinite cluster; so at every $0<p\le p_c$ every open cluster is
finite almost surely. The bound $p_c<1$ is as written with root $o$: a nonunimodular $\Gamma$ forces
nonamenability (Section~\ref{sec:b8-setting}), and the count of connected sets needs only bounded degree.
In the root-peak denominator, $(1-p)^d$ becomes $(1-p)^{\deg(v)}\ge(1-p)^d$.

\paragraph{\tn{5.30} and the transports.} \tn{5.30} is replaced by Lemma~\ref{lem:Q4}. Every transport
of~\cite{TN26} is used only through Lemma~\ref{lem:Q4} with $\rho\sim\mu$: the susceptibility symmetry,
the large-$\Delta$ ghost half, the up/down identity \tn{5.49}, the peak-to-layer transports \tn{5.68}
and~\tn{5.113}, and the H\"older transport \tn{5.92}.

\paragraph{\tn{5.31}--\tn{5.33}, TN~Lemma~5.2, the kernels and the first moments.}
\begin{itemize}
\item \tn{5.31}--\tn{5.33} are as written, with suprema over all $v\in V$ and $x\in[0,1)$.
\item In~\cite[Lemma~5.2]{TN26}, replace the hypothesis as above; clauses~1--3 are claimed and clause~4 is
dropped. The uniformity of clause~1 in the root and the offset holds for the supremum-type bounds, the
first-moment and probability estimates \tn{5.41}--\tn{5.62} and \tn{5.65}, and \tn{5.34}. It does not hold for the
peak lower bounds \tn{5.69}, \tn{5.70}, \tn{5.72}, \tn{5.86}, \tn{5.90} and \tn{5.91}, which hold at every sloped vertex,
uniformly in the offset and over the finitely many sloped orbits; at a plateau vertex $P_v$ forces
$K_v=\{v\}$. Theorem~\ref{thm:b8} never uses root-uniformity of the peak lower bounds.
\item The cluster kernel \tn{5.36}--\tn{5.38}, the two-level boundary kernel and the first-hit residual kernel
are as written; they hold on any countable graph.
\item \tn{5.39}, replaced: $\widehat\Pp_p(m+n)\ge p\,\widehat\Pp_p(m)\widehat\Pp_p(n)$ for $m,n\ge0$. Explore
the open cluster of $v$ in $L_{0,m-1}(v)$; by Lemma~\ref{lem:Q3}, a connection to $L_{m,\infty}(v)$ passes
through an untested neighbour $w\in L_m(v)$ of that cluster; $L_{0,\infty}(w)=L_{m,\infty}(v)$ by the
shift rule, with untested labels; continue from $w$ as in~\cite{TN26}. Then \tn{5.40} has $a_p(n)+c_p$
subadditive without the index shift, and the limit identification is as written.
\item \tn{5.41}, replaced. The first inequality, $a(t_0(n+1))\le\widehat\Pp^{v,x}(v\lr L_n(v)\text{ in }
L_{0,\infty}(v))$, is the inclusion argument of~\cite{TN26} at $v$ with $\widehat A^s_{p,v}\ge a$. The
second, $\widehat\Pp^{v,x}(v\lr L_n(v)\text{ in }L_{0,\infty}(v))\le p^{-L(t_0)}\sup_w\widehat
A^s_{p,w}(t_0n)$: replace $v^-$ by the endpoint $v'$ of a path $\pi$ of Lemma~\ref{lem:Q1} (down) from $v$
with $t=t_0$; relative to $v'$, $L_{0,\infty}(v)$ lies at raw height at least $h_{v'}(v)-t_0\ge0$, $\pi$
lies at heights at least $0$, and $L_n(v)$ lies above raw height $t_0n$; the Harris and endpoint-change
step is as written with the event $\{\pi\text{ open}\}$ and the factor $p^{|\pi|}$. Both inequalities are uniform
in $(v,x,n)$ by the uniformity in the root above.
\item \tn{5.42}, replaced. Let $u$ be the endpoint of a path of Lemma~\ref{lem:Q1} (down) from $v$ with
$t=(r+1)t_0$, of length at most $L((r+1)t_0)\le C_L(r+1)$. Then $v\in L_{r+1+i}(u)$ for some
$i\in[0,\lceil L((r+1)t_0)\rceil]$, the shift rule gives $L_{-r,\infty}(v)=L_{1+i,\infty}(u)\subseteq
L_{1,\infty}(u)$ and $L_n(v)=L_{n+r+1+i}(u)$, and the reversed path lies in $L_{0,r+1+i}(u)$. The rest is
as written with $p^{r+1}$ replaced by $p^{|\text{path}|}$, and gives
$\sup_{v,x}\widehat\Pp^{v,x}(v\lr L_n(v)\text{ in }L_{-r,\infty}(v))\le C_pe^{C_0(r+1)}e^{-t_0\alpha^s_pn}$
with $C_0=C_L|\log p|$.
\item The path decompositions \tn{5.43}--\tn{5.45} and the submultiplicativity of $U_p$ and $D_p$ are as
written.
\item \tn{5.46}, replaced: $\sup_{v,y}\widehat\E^{v,y}X^{-\infty,k+1}_{k+1}(v)\le B_p\inf_{w,x}\widehat
\E^{w,x}X^{-\infty,k}_k(w)$. The inclusion of~\cite{TN26} and \tn{5.43} give, at each fixed $v$,
$\sup_y\widehat\E^{v,y}X_{k+1}(v)\le B_p^{(0)}\inf_{y'}\widehat\E^{v,y'}X_k(v)$; the proof
in~\cite{TN26} uses transitivity to pass between roots. Across orbits, fix $(v,y)$ and $(w,x)$.
Lemma~\ref{lem:Q2} (up) from $w$, targeting the orbit of $v$, gives $v'$ in that orbit with $v'\in
L_j(w)$, $j\in[1,J_2]$, $J_2=\lceil H_*/t_0\rceil+1$, by a path with heights in $[h(w),h(w)+H_*]$, hence
inside $L_{0,J_2}(w)$. With $R'=R_{v'}$ induced by $R_w=x$, orbit invariance and the per-vertex inequality
give $\widehat\E^{v,y}X_{k+1}(v)\le B_p^{(0)}\widehat\E^{v',R'}X_k(v')$; first-visit
submultiplicativity, the first line of \tn{5.43}, gives $\widehat\E^{v',R'}X_k(v')\le U_p(j)\widehat
\E^{v',R'}X_{k-j}(v')$; and for $k\ge J_2$ Harris's inequality for the path and the endpoint change give
$\widehat\E^{w,x}X^{-\infty,k}_k(w)\ge p^{M_*+1}\widehat\E^{v',R'}X^{-\infty,k-j}_{k-j}(v')$, because
$L_{-\infty,k-j}(v')=L_{-\infty,k}(w)$, $L_{k-j}(v')=L_k(w)$ and the path lies in $L_{0,J_2}(w)\subseteq
L_{-\infty,k}(w)$. Chaining gives $B_p=B_p^{(0)}\max_{j\le J_2}U_p(j)p^{-M_*-1}$; the finitely many
$k<J_2$ have positive finite values and are absorbed.
\item \tn{5.47}, replaced: with $D^v_y(k)=\widehat\E^{v,y}X^{-\infty,0}_{-k}(v)$,
\begin{equation}\label{eq:547}
\sup_{v,y}D^v_y(k+1)\le B'_p\inf_{w',x'}D^{w'}_{x'}(k)\qquad(k\ge0).
\end{equation}
Offsets are treated as in~\cite{TN26}: layer sets and counts may be evaluated with any deterministic
offset at any vertex, since the configuration is independent of the offset field. Put $G_1=L(t_0)$ and
$J=G_1+3$.
\begin{itemize}
\item \emph{Step A (upward connector, in place of $w=v^+$).} Fix $(v,y)$, let $\pi$ be the path of
Lemma~\ref{lem:Q1} (up) from $v$ with $t=t_0$, and let $w$ be its endpoint; $\pi$ is nondecreasing,
$|\pi|\le G_1$ and $g:=h_v(w)\in[t_0,G_1t_0]$. For every offset $x$ at $w$: $L_{-\infty,0}(v;y)\subseteq
L_{-\infty,0}(w;x)$, since the upper boundaries are $t_0y<t_0\le g+t_0x$ in raw height from $v$;
$\pi\subseteq L_{-\infty,0}(w;x)$, since heights along $\pi$ are at most $h(w)$; and
$L_{-k-1}(v;y)\subseteq\bigcup_{j=1}^JL_{-k-j}(w;x)$, since for $z$ on the left $h_w(z)/t_0=h_v(z)/t_0-
g/t_0\in(-k-3-G_1,-k-2+y]\subseteq(-k-3-G_1,-k-1+x)$. For $u$ counted on the left, with connection event
$E_u$ in $L_{-\infty,0}(v;y)$, Harris's inequality gives $p^{|\pi|}\widehat\Pp^{v,y}(E_u)\le\widehat
\Pp^{v,y}(E_u\cap\{\pi\setminus\{v\}\text{ open}\})$; the right side forces $v$ and $w$ open, so it equals
$\widehat\Pp^{w,x}(E_u\cap\{\pi\setminus\{w\}\text{ open}\})$, the endpoint change of~\cite{TN26}; and on
that event $u$ is joined to $w$ inside $L_{-\infty,0}(w;x)$ with $u\in L_{-k-j}(w;x)$ for some $j\in[1,J]$.
Summing over $u$ and applying the last-visit decomposition at $L_{-k}(w;x)$, the second line of \tn{5.44},
\begin{equation}\label{eq:stepA}
D^v_y(k+1)\le p^{-G_1}\Bigl(\sum_{j=1}^JD_p(j)\Bigr)D^w_x(k)\qquad\text{for every }x\in[0,1).
\end{equation}
\item \emph{Step B (cross-orbit step, in place of the transitivity that makes $D^w_x(k)$ independent of
$w$).} Fix $(w',x')$. Lemma~\ref{lem:Q2} (down) from $w'$, targeting the orbit of $w$, gives a path
$\sigma$ to $w''$ in that orbit with $|\sigma|\le M_*$, heights along $\sigma$ at most $h(w')$, and
$h(w'')\in[h(w')-H_*,h(w')-t_0]$. With $R''$ the offset at $w''$ induced by $x'$, $w''\in L_{-j'}(w';x')$
for some $j'\in[1,J_2]$, and $L_i(w'';R'')=L_{i-j'}(w';x')$. Also $\sigma\subseteq L_{-\infty,0}(w';x')$,
and on $\{\sigma\text{ open}\}$ every vertex of $L_{-k}(w';x')=L_{-k+j'}(w'';R'')$ joined to $w''$ inside
$L_{-\infty,j'}(w'';R'')=L_{-\infty,0}(w';x')$ is counted by $X^{-\infty,0}_{-k}(w')$. Domain
monotonicity, Harris's inequality and the endpoint change give, for $k\ge J_2$,
$D^{w'}_{x'}(k)\ge p^{M_*+1}D^{w''}_{R''}(k-j')$, and the last-visit decomposition gives
$D^{w''}_{R''}(k)\le D^{w''}_{R''}(k-j')D_p(j')$. Hence
$D^{w''}_{R''}(k)\le p^{-M_*-1}D_p(j')D^{w'}_{x'}(k)$ for $k\ge J_2$.
\item \emph{Step C (combination).} As $w''$ lies in the orbit of $w$ and the joint law of the
configuration and the equivariant offsets is $\Gamma$-invariant, $D^w_x(k)=D^{w''}_x(k)$ for every $x$.
Apply~\eqref{eq:stepA} with $x=R''$, then Step~B: for $k\ge J_2$, $D^v_y(k+1)\le B'_pD^{w'}_{x'}(k)$ with
$B'_p=p^{-G_1-M_*-1}(\max_{j'\le J_2}D_p(j'))\sum_{j=1}^JD_p(j)$, finite for $p\in I^s_h$.
\item \emph{Small $k$.} For $0\le k<J_2$, $\sup D(k+1)\le D_p(k+1)<\infty$, and $\inf_{w',x'}
D^{w'}_{x'}(k)\ge p^{L((k+2)t_0)}>0$ by forcing a path of Lemma~\ref{lem:Q1} (down) from $w'$ of depth
$(k+2)t_0$, truncated at its first visit to $L_{-k}(w')$. These cases are absorbed into $B'_p$.
\end{itemize}
Every downstream use of \tn{5.47} needs the full supremum-infimum form~\eqref{eq:547}: the chain after
\tn{5.47}, the pointwise lower bound in the second line of \tn{5.51}, the pointwise lower bounds for $k<0$ in
\tn{5.54}, and the summation for \tn{5.60} at every root.
\item \tn{5.48}--\tn{5.49} and the sentence that the quantities do not depend on $v$, replaced. Define
$\bar U_p(n)=\widehat\E_\mu\int_0^1\widehat\E^{\rho,x}X^{-\infty,n}_n(\rho)\,dx$ and $\bar D_p(n)$
likewise. Lemma~\ref{lem:Q4} applied to the transport of~\cite{TN26} gives
$\bar U_p(n)\asymp e^{-t_0n}\bar D_p(n)$, which is \tn{5.49} with $\rho\sim\mu$. Then
$\inf_{v,x}\le\text{average}\le\sup_{v,x}$, and \tn{5.46}--\eqref{eq:547} put every fixed-$(v,x)$ moment
within constants and a one-layer shift of the averages.
\item One-layer comparison $U_p(k)\le C_UU_p(k+1)$, replaced: mark $z$, take the path of
Lemma~\ref{lem:Q1} (up) from $z$ with $t=t_0$, truncated at its first visit $w$ to $L_{k+1}(v)$, and
force it open; the image is counted by $X^{-\infty,k+1}_{k+1}(v)$. Lemma~\ref{lem:Q0} is applied per mark,
and $z\mapsto w$ is at most $d^{L(t_0)+1}$-to-one.
\item One-layer comparison for $D_p$, replaced; \cite{TN26} obtains it from the maximal-decrement map and
\tn{5.47}. For every $(v,x)$ and $k\ge0$, $D^v_x(k)\le C_{Dp}D^v_x(k+1)$ with
$C_{Dp}=d^{L(t_0)+1}\min(p,1-p)^{-(L(t_0)+1)}$, hence $D_p(k)\le C_{Dp}D_p(k+1)$. Mark $z\in L_{-k}(v)$
joined to $v$ inside $L_{-\infty,0}(v)$, and let $\pi_z$ be the path of Lemma~\ref{lem:Q1} (down) from $z$
with $t=t_0$, truncated at its first visit $w$ to $L_{-k-1}(v)$; it is nonincreasing, so
$\pi_z\subseteq L_{-k-1,-k}(v)\subseteq L_{-\infty,0}(v)$ for $k\ge0$. For $k\ge1$ its heights are
negative, so $v\notin\pi_z\setminus\{z\}$; for $k=0$ it may start at $z=v$, which is open. The map opens
$\pi_z$, changes at most $L(t_0)+1$ coordinates, does not change the root's state, and maps
$\{z\text{ joined to }v\text{ in }L_{-\infty,0}(v)\}$ into $\{w\text{ joined to }v\text{ in }
L_{-\infty,0}(v)\}$. Lemma~\ref{lem:Q0} is applied per mark, and $z\mapsto w$ is at most
$d^{L(t_0)+1}$-to-one since $\operatorname{dist}(z,w)\le L(t_0)$. The other direction,
$D_p(k+1)\le D_p(k)D_p(1)$, is last-visit submultiplicativity, as written.
\item \tn{5.50}, rechecked. First chain: $D^{\sup}(k)\le B'_p\bar D(k-1)$ by~\eqref{eq:547}, then $\le
C_pe^{t_0(k-1)}\bar U(k-1)$ by the averaged \tn{5.49}, then $\le C_pe^{t_0(k-1)}U^{\sup}(k-1)\le
C_pC_U^2e^{t_0k}U^{\sup}(k+1)$ by the $U$ comparison twice. Reverse chain: $U^{\sup}(k)\le B_p\bar U(k-1)$
by \tn{5.46}, then $\le C_pe^{-t_0(k-1)}\bar D(k-1)$, then $\le C_pe^{-t_0(k-1)}D^{\sup}(k-1)\le
C_pC_{Dp}^2e^{-t_0k}D^{\sup}(k+1)$ by the $D$ comparison twice. Both lines of \tn{5.50} hold with a new
$C_p$, and the deductions after \tn{5.50} are as written.
\item \tn{5.50}--\tn{5.62} are as written; they manipulate suprema and per-$(v,x)$ inequalities. At
\tn{5.56}--\tn{5.58} the comparison becomes $\sup_w\widehat A^s_{p,w}(t_0k)\ge p^{L(t_0)}\sup_{v,x}
\widehat\Pp^{v,x}(\cdots)$, by the second inequality of \tn{5.41}. The lower inequality of \tn{5.41} at fixed
$(v,x)$ gives $\widehat\Pp^{v,x}(\cdots)\ge a(t_0(k+1))\ge p^{M_*+1}\sup_w\widehat A^s_{p,w}(t_0(k+1))$ by
the uniformity in the root, so the lower bound in \tn{5.59} holds at every $(v,x)$, and \tn{5.59}--\tn{5.60}
follow as written. Where~\cite{TN26} uses $\widehat\chi_{p,1/2}<\infty$ to place $p$ in $I^s_h$, it needs
$\sup_v\widehat\chi_{p,1/2}(v)<\infty$, a maximum over orbits finite by Lemma~\ref{lem:Q5}(a); the lower
bounds of \tn{5.51} used there hold at every $(v,x)$ by \tn{5.46}--\eqref{eq:547}. Site sharpness on
quasi-transitive graphs~\cite{AV08} identifies $\widehat\chi_{p,0}(v)<\infty$ with $p<p_c$ at every
root.
\end{itemize}

\paragraph{\tn{5.73}.} As written, except that the tilted symmetry $\widehat\chi_{p,1}=\widehat\chi_{p,0}$
becomes the averaged symmetry together with Lemma~\ref{lem:Q5}(a): $\widehat\chi_{p,1}(v)<\infty$ for
every $v$ when $p<p_c$. Log-convexity in the tilt is pointwise. So $\alpha^s_{p_c}\ge1$, with $\alpha^s$
as above.

\paragraph{Subcritical peaks, \tn{5.63}--\tn{5.72}.}
\begin{itemize}
\item \tn{5.63}--\tn{5.65}, replaced by a first-crossing surgery. Fix $p<p_c$ and $(v,x)$. Explore the open
cluster $K$ of $v$ in $W=L_{-\infty,k}(v)$, which is finite almost surely; let $N=|K\cap L_k(v)|$ and
$H'_k=\{K\text{ has a neighbour in }L_{k+1}(v)\}$. By Lemma~\ref{lem:Q3}(2) and the first-entry argument,
$\{v\lr L_{k+1}(v)\}\subseteq H'_k\subseteq\{v\lr L_k(v)\}$, so by \tn{5.59},
$\widehat\Pp^{v,x}(H'_k)\asymp_pe^{-t_0\beta^s_pk}$ uniformly in $(v,x)$. Since $N\le
X^{-\infty,k}_k(v)$, \tn{5.51} gives $\widehat\E^{v,x}N\le C_pe^{-t_0\beta^s_pk}$, hence
$\widehat\E^{v,x}[N\mid H'_k]\le C'_p$; this replaces \tn{5.63}. On $H'_k$ choose a neighbour $w\in
L_{k+1}(v)$ of $K$ measurably; by Lemma~\ref{lem:Q3}, $w$ and all neighbours of $K$ outside $W$ are
untested, at most $dN$ of them, all in $L_{k+1}(v)$. Prescribe $w$ open, and prescribe closed every other
untested neighbour of $K$ and every untested neighbour of $w$; a tested neighbour of $w$ is in $K$, if
tested open, or closed. So at most $d(N+1)$ sites are prescribed closed, and by \tn{5.36} the conditional
probability is at least $p(1-p)^{d(N+1)}$. On the prescribed event the full cluster is $K\cup\{w\}$, and
since $h_v(w)>t_0(k+R_v)\ge\max_Wh_v$, $w$ is its unique peak. \tn{5.64} is as written with $Z_k$ replaced
by $K\cap L_k$: conditional Jensen gives $c'_p>0$ and $\widehat\Pp^{v,x}(\mathrm{peak}(K_v)\in L_{k+1}(v))\ge
c'_p\widehat\Pp^{v,x}(H'_k)\ge ce^{-t_0\beta^s_pk}$. The upper bound is as written, which gives \tn{5.65}
uniformly in $(v,x)$ at every vertex.
\item TN~Auxiliary Lemma~5.G and \tn{5.67} are replaced by Lemma~\ref{lem:5G}.
\item \tn{5.68}, replaced. Lemma~\ref{lem:Q4} applied to $T_k(a,b)=\1\{P_a,\ b\in K_a\cap L_{-(k+1)}(a)\}$
gives $p\,\widehat\E_\mu\int_0^1F_{-(k+1)}(\rho,y)\,dy=\widehat\E_\mu\E\sum_a\1\{a=\mathrm{peak}(K_\rho),\
a\in L_{k+1}(\rho)\}\Delta(\rho,a)$, with weight $\Delta(\rho,a)\asymp e^{t_0k}$, and \tn{5.65} at every
vertex gives that the average $\sum_O\mu(O)\int F_{-(k+1)}(O,y)\,dy$ is $\asymp_pe^{-t_0(\beta^s_p-1)k}$.
\item \tn{5.69}, replaced. The upper bound holds at every $v$, with $\int F\le\mu_{\min}^{-1}$ times the
average. At a sloped $v_0$, Lemma~\ref{lem:Q6} and Lemma~\ref{lem:5G} iterated $J_6$ times give
$\int F_{-(k+1)}(v_0,y)\,dy\ge c\max_O\int F_{-(k+1)}(O,y)\,dy\ge ce^{-t_0(\beta-1)k}$, and \tn{5.67} at $v_0$
replaces the offset average by any fixed $x$; the case $k=0$ is as written, using $(1-p)^d\le F_0\le
\widehat\chi_{p,0}$. So \tn{5.69} holds at every sloped vertex, uniformly in the offset and over the
finitely many sloped orbits:
\[
\widehat\E^{v_0,x}[X^{-\infty,\infty}_{-k};\ P_{v_0}]\asymp_pe^{-t_0(\beta^s_p-1)k}.
\]
\item \tn{5.70}--\tn{5.72} are as written at a sloped $v_0$, and \tn{5.61} holds at every vertex; so \tn{5.72} holds
at every sloped vertex, uniformly in $x,k,\ell$. This is the site form of~\cite[Lemma~5.17]{HutNU}, which
asserts the existence of a suitable vertex.
\end{itemize}

\paragraph{Reimer, the surgery map, \tn{5.76} and critical peak survival, \tn{5.74}--\tn{5.91}.}
\begin{itemize}
\item \tn{5.74}--\tn{5.75} are as written, with $M=(d+1)s$.
\item \tn{5.76}--\tn{5.83} are replaced by Proposition~\ref{prop:DT}, proved in Section~\ref{app:DT}.
\item Denominator positivity is needed only at a sloped $v_0$: a path of Lemma~\ref{lem:Q1} (down) from
$v_0$ with first step strict, as for $\sigma$ in Lemma~\ref{lem:Q6}, of depth at least $(\ell+1)t_0$,
together with its closed exterior, gives $\widehat\Pp(N_\ell\cap P_{v_0}(S))\ge p^L(1-p)^{d(L+1)}>0$.
\item \tn{5.84} is as written, except that the uniformity in the root becomes a maximum over the finitely
many orbits of sequences tending to zero; each tends to zero since clusters at $p\le p_c$ are finite,
hence of bounded height. The one-layer offset enlargement is as written.
\item \tn{5.85}--\tn{5.91} are as written at a sloped $v_0$: \tn{5.86} is \tn{5.72} at $v_0$ at level $p_-$;
\tn{5.87}--\tn{5.89} are conditional on $A^-_k$ at $v_0$; and the residual-kernel bound uses \tn{5.84}, a supremum
over all roots. The conclusion is~\eqref{eq:591}.
\end{itemize}

\paragraph{TN~Proposition~5.3.} Every offset-averaged quantity in \tn{5.93}, \tn{5.94}--\tn{5.95}
and \tn{5.106} becomes the average over $\rho\sim\mu$ and the offset, $\widehat\E_\mu\int dx\,
\widehat\E^{\rho,x}$, and ``the root is fixed and the offset is averaged'' becomes ``the root
$\rho\sim\mu$ and the offset are averaged''. \tn{5.92}--\tn{5.93} are as written with Lemma~\ref{lem:Q4}; the
H\"older step \tn{5.94}--\tn{5.95} is as written under the joint average; and the up/down recursions
\tn{5.96}--\tn{5.105} are as written, per fixed $(v,x)$, with each entry's cluster bounded by the supremum over
all roots.

\paragraph{TN~Proposition~5.4.}
\begin{itemize}
\item \tn{5.107}, replaced: $\widehat\E^{m,n}_p(k;a)\le\mu_{\min}^{-1}\sum_{j=-1}^1\widehat\E_\mu\int dy\,
\widehat\E^{\rho,y}[(X^{m-1,n+1}_{k+j}(\rho))^a]$, by the per-vertex offset inclusion of~\cite{TN26} and
the last assertion of Lemma~\ref{lem:Q4}. \tn{5.108} is as written with $C_p$ replaced by
$C_p\mu_{\min}^{-1}$.
\item \tn{5.109}, replaced: $\widehat\E^{m+r,n+r}_p(k+r;a)\le C_{sh,0}e^{C_{sh}|r|}\widehat
\E^{m,n}_p(k;a)$. Take $\gamma$ to be the path of Lemma~\ref{lem:Q1} from $v$ (up if $r>0$, down if
$r<0$) with $t=|r|t_0$, truncated at its first visit to $L_r(v)$; its length is at most
$L(|r|t_0)\le(|r|t_0/\delta_0+2)(R_{\mathrm{sl}}+1)$, and it lies in $L_{0,r}(v)$, respectively
$L_{r,0}(v)$, hence in $L_{m+r,n+r}(v)$ under the stated hypotheses. The Harris and endpoint-change
argument \tn{5.110}--\tn{5.111} is as written with $p^{|r|}$ replaced by $p^{|\gamma|}$; here
$C_{sh}=|\log p|(R_{\mathrm{sl}}+1)t_0/\delta_0$ and $C_{sh,0}=p^{-2(R_{\mathrm{sl}}+1)}$.
\item \tn{5.112} is proved in Section~\ref{app:DT}, through Proposition~\ref{prop:DT} and \tn{5.113}--\tn{5.117}
at a sloped $v_0$.
\item \tn{5.118}--\tn{5.125} are as written, with the constant prefactors $C_{sh,0}$ and $\mu_{\min}^{-1}$,
which enter finitely many times, and the choices of $\delta$ in \tn{5.119} and \tn{5.122} with the new $C_{sh}$.
The order of choice of constants, after $\eps$ and $\zeta$ and before $v,x,k$, is unaffected, since every
new constant depends only on $(G,p)$. So \tn{5.34} holds as stated, uniformly in the root and offset.
\end{itemize}

\paragraph{TN~Proposition~5.5.} The statement is as written with the hypotheses
\eqref{eq:526}, \tn{5.34}, \tn{5.59}--\tn{5.60} and \tn{5.73}, all proved above. In the proof, \tn{5.126} is
\eqref{eq:526} at a fixed root $v$, and \tn{5.127} is as written at that $v$, using \tn{5.34}, which is a
supremum over roots; this gives $p_c<p_c(\lambda)$ for $0<\lambda<1/2$. The fixed-root symmetry is
replaced by the averaged symmetry and Lemma~\ref{lem:Q5}(a); Cauchy--Schwarz is pointwise; and the strict
lower bound at $\lambda=1/2$ is as written. The conclusion is $p_c<p_c(\lambda)\le p_{st}=p_c(1/2)$ for
$0<\lambda<1$. The final paragraph of the proof in~\cite{TN26}, which proves
$\alpha^s_{p_c}=\beta^s_{p_c}=1$, is not needed.

\subsection{Proof of Proposition~\ref{prop:DT}}\label{app:DT}

Fix $p,k,\ell,r$ and $(v,x)$, and write $J$ for the residual coordinates. Let $O^*$ be an orbit attaining
$\max_O\sup_y\widehat\E^{O,y}[X^{-k-r,0}_{-k}(O);\ Q_{O;k,\ell+1,r+a_*}]$; the maximum exists because there
are finitely many orbits, the quantity depends only on the orbit by $\Gamma$-invariance of the joint law
of the configuration and the equivariant offsets, and the maximum equals the left side of the
proposition.

\emph{Step 1: exploration}, as in~\cite{TN26} except for the retained event. Expose the open cluster $A$ of
$v$ in $L_{-\ell,\infty}(v)$ with its tested external boundary $\Theta$ in that graph. Retain only
outcomes $(A,\Theta)$ on which $v$ is the peak of $A$ and $A$ has a neighbour in $L_{-\ell-1}(v)$, that is,
on which $N_\ell(v)$ holds; call them admissible. Every site of $L_{-\infty,-\ell-1}(v)$ is untested
(Lemma~\ref{lem:Q3}). Select by a fixed enumeration an edge $\{u,q_1\}$ with $u\in A$ and
$q_1\in L_{-\ell-1}(v)$; since an edge changes height by at most $t_0$, $u\in L_{-\ell}(v)$.

\emph{Step 2: connector}, in place of the maximal-decrement neighbours of~\tn{5.77}. Lemma~\ref{lem:Q2}
(down) with target $O^*$ gives a path $\gamma'=(q_1,\dots,q_m=q)$ with $m\le M_*$ and $q\in O^*$, along
which $h(q_j)\le h(q_1)$, with $h(q_1)-H_*\le h(q)\le h(q_1)-t_0$. Choose $\gamma'$ deterministically from
$(q_1,O^*)$ and loop-erase it. Every site of $\gamma'$ has height at most $h(q_1)$, so
$\gamma'\subset L_{-\infty,-\ell-1}(v)$, and $\gamma'$ is untested and disjoint from $A\cup\Theta$. Since
$h(q)\le h(q_1)-t_0$ and layers have thickness $t_0$, $q\in L_{-\ell-a}(v)$ for some integer
$a\in[2,a_*]$ with $a_*:=2+\lceil H_*/t_0\rceil$, and $L_j(q)=L_{j-\ell-a}(v)$ for every $j$. Put
$\gamma=(u,q_1,\dots,q)$; its non-root sites lie strictly below the exploration domain, which is the
hypothesis of the map \tn{5.75}.

\emph{Step 3: the residual events}, as in~\cite{TN26} with the new indices. Put $\Theta^*=L_{-S,\infty}(v)
\setminus(A\cup\Theta)$. For $w\in L_{-k-1,-k+1}(q)$, let $E^{A,\Theta}_{q,w}$ be the event that $q$ is open,
that $q$ is joined to $w$ in $L_{-S,-\ell-1}(v)\setminus(A\cup\Theta)$, and that the open cluster $C_q$ of
$q$ in $\Theta^*$ does not meet $H^+(v):=\{z:h_v(z)\ge0\}\setminus\{v\}$. The event $B^{A,\Theta}$ is
defined as in~\cite{TN26}: an open path leaves $A$ through an untested site below $L_{-\ell}(v)$, uses no
site of $\Theta$, and returns to $H^+(v)$ inside $\Theta^*$. The slab used for $w$ is $L_{-k-1,-k+1}(q)$,
and the $q$--$w$ path domain is $L_{-k-r-1,1}(q)=L_{-k-r-1-\ell-a,1-\ell-a}(v)$; since $a\ge2$ its top
index is at most $-\ell-1$, and since $a\le a_*$ its bottom index is at least $-S$. So the domain lies in
$L_{-S,-\ell-1}(v)$, strictly below the explored region.

\emph{Step 4: the Reimer step}, \tn{5.78}--\tn{5.79}, as written. TN~Auxiliary Lemma~5.E and its finite exhaustion
use no transitivity; the disjoint-witness argument uses only that a $B$-path meeting $C_q$ would join $q$
to $H^+(v)$ inside $\Theta^*$, and that $\partial_{\Theta^*}C_q$ is closed. All clusters are finite at
$p\le p_c$, by definition for $p<p_c$ and by~\cite[Theorem~1.2]{Pei26b} at $p=p_c$. Hence
$\widehat\Pp(E^{A,\Theta}_{q,w}\cap B^{A,\Theta}\mid A,\Theta)\le\widehat\Pp(E^{A,\Theta}_{q,w}\mid A,\Theta)
\widehat\Pp(B^{A,\Theta}\mid A,\Theta)$, and \tn{5.80} gives $\Pp(R\mid B^c)\ge\Pp(R)$ for
$R=E^{A,\Theta}_{q,w}$.

\emph{Step 5: identification of $B^c$}, as written. Given an admissible $(A,\Theta)$, the event $P_v(S)$
is exactly $B^c$: the set joined to $v$ inside $L_{-S,\infty}(v)$ is $A$ together with whatever is reached
by leaving $A$; every neighbour of $A$ inside $L_{-\ell,\infty}(v)$ is in $\Theta$ and closed, so leaving
$A$ means entering an untested site below $L_{-\ell}(v)$; hence $v$ stays the peak if and only if no such
excursion reaches $H^+(v)$.

\emph{Step 6: the surgery}, \tn{5.75} with $\gamma$ from Step~2. The map $\Phi_\gamma$ opens
$q_1,\dots,q_{m-1}$ ($q$ is already open on $R$), closes every site adjacent to $\gamma\setminus\{u\}$ outside
$A\cup\Theta\cup C_q\cup\gamma$, and changes nothing else. Only coordinates in a set $S_\gamma\subset J$
with $|S_\gamma|\le(d+1)M_*$ change, so $\widehat\Pp(E\mid A,\Theta)\le2^{(d+1)M_*}[p(1-p)]^{-(d+1)M_*}
\widehat\Pp(\Phi_\gamma(E)\mid A,\Theta)$. Preservation is as in~\cite{TN26}, with
$\gamma\setminus\{u\}\subset L_{-\infty,-\ell-1}(v)$ disjoint from $H^+(v)$: opening $\gamma$ only attaches
$A$ to $C_q\cup(\gamma\setminus A)$, and $C_q\cap H^+(v)=\varnothing$ on $R$; every other new exit from
$\gamma$ is closed; and a $B$-path in the image avoiding $\gamma$ was a $B$-path before, because the map
only closes sites off $\gamma$. So $\Phi_\gamma$ maps $R\cap B^c$ into $B^c\cap\{u\text{ joined to }w\text{
through }\gamma\}$. On the image, $A\cup\gamma\cup(\text{the }q\text{--}w\text{ path})$ is an open connected
set in $L_{-S,0}(v)$, since $A\subset L_{-\ell,0}(v)$ ($v$ is its peak) and $\gamma$ and the $q$--$w$ path
lie in $L_{-S,-\ell-1}(v)$. A site of $L_{-k+j}(q)$, $j\in\{-1,0,1\}$, lies in $L_{-k-\ell-(a-j)}(v)$ with
$a-j\in[1,a_*+1]$. Summing over $w$ gives, for every admissible $(A,\Theta)$,
\begin{equation}\label{eq:DT1}
\sum_{i=1}^{a_*+1}\widehat\E^{v,x}\bigl[X^{-S,0}_{-k-\ell-i}(v)\1_{B^c}\bigm|A,\Theta\bigr]\ge
c_{d,p,M_*}\,\widehat\Pp(B^c\mid A,\Theta)\,p\,\E^{q;A,\Theta}_{p,J}[Z_q;\ E_q],
\end{equation}
with $Z_q=\sum_{j=-1}^1X^{-k-r-1,1}_{-k+j}(q)$ counted in the residual domain, $E_q=\{q\nlr H^+(v)\text{
in }\Theta^*\}$, and $\E^{q;A,\Theta}_{p,J}$ the residual product law on $J$ with $q$ conditioned open.
The factor $\widehat\Pp(B^c\mid A,\Theta)$ comes from \tn{5.80} summed over $w$, and~\eqref{eq:DT1} is \tn{5.81}
multiplied by it, with the new index ranges.

\emph{Step 7: removing the residual conditioning}, as in~\cite{TN26} with the new parameters. Fix $y\in
[0,1)$. The half-open layer definition gives $L^y_{-k}(q)\subseteq L^{R_q}_{-k-1,-k+1}(q)$ and
$L^y_{-k-r,0}(q)\subseteq L^{R_q}_{-k-r-1,1}(q)$, which is the first part of \tn{5.82}, so
$X^{-k-r,0}_{-k}(q;y)\le Z_q$ pointwise. For the events: first, $\Theta^*\subseteq
L^{R_q}_{-S+\ell+a,\infty}(q)=L^{R_q}_{-k-r-1-(a_*-a),\infty}(q)\subseteq L^y_{-k-(r+a_*)-2,\infty}(q)$.
Second, every $z\in H^+(v)$ has $h_q(z)=h_v(z)-h_v(q)>t_0(\ell+a-1)\ge t_0(\ell+1)$, using $a\ge2$; a path
from $q$, at normalized height $0$, to normalized height above $\ell+1\ge\ell+y$ moves in steps of at most
$1$, and its first vertex above $\ell+y-1$, which is at least $1>0$, lies in $L^y_\ell(q)$. So every path
from $q$ to $H^+(v)$ meets $L^y_\ell(q)=L^y_{(\ell+1)-1}(q)$. The nonconnection in
$Q^y_{q;k,\ell+1,r+a_*}$ holds in $L^y_{-k-r-a_*-2,\infty}(q)\supseteq\Theta^*$, hence in $\Theta^*$, and
$Q^y_{q;k,\ell+1,r+a_*}\subseteq E_q$. So $X^{-k-r,0}_{-k}(q;y)\1_{Q^y_{q;k,\ell+1,r+a_*}}\le Z_q\1_{E_q}$,
which is \tn{5.83} with the new parameters. The variable $Z_q\1_{E_q}$ uses only $J$-coordinates, since the
slab of $Z_q$ lies in $L_{-S,-\ell-1}(v)$ and $E_q$ is defined in $\Theta^*\subseteq J$. Extending the
residual law by fresh Bernoulli($p$) variables on $A\cup\Theta$, as in~\cite{TN26}, gives
$\E^{q;A,\Theta}_{p,J}[Z_q;\ E_q]\ge\widehat\E^{q,y}[X^{-k-r,0}_{-k}(q);\ Q_{q;k,\ell+1,r+a_*}]$ for every
$y$. In place of the transitivity used at this point in~\cite{TN26}: $q\in O^*$, so the supremum over $y$
of the right side equals the left side of the proposition, by the choice of $O^*$.

\emph{Step 8: averaging}, as written. Sum~\eqref{eq:DT1} against $\widehat\Pp^{v,x}(A,\Theta)$ over
admissible $(A,\Theta)$. By Step~5, $\sum_{(A,\Theta)}\widehat\Pp(A,\Theta)\widehat\Pp(B^c\mid A,\Theta)=
\widehat\Pp^{v,x}(N_\ell(v)\cap P_v(S))$, since $N_\ell(v)\cap P_v(S)$ forces $v$ to be the peak of $A$,
which lies in the set joined inside $L_{-S,\infty}(v)$. This gives
$\sum_i\widehat\E^{v,x}[X^{-S,0}_{-k-\ell-i}(v);\ P_v(S)]\ge c'\widehat\Pp^{v,x}(N_\ell(v)\cap P_v(S))\cdot
\mathrm{LHS}$. Divide by $\widehat\Pp^{v,x}(P_v(S))$, which is at least $(1-p)^d>0$ because it contains the
isolated-root event, and rearrange; this proves the proposition with $C_p=1/c'$.
\qed

\paragraph{Downstream: \tn{5.113}--\tn{5.117}, hence \tn{5.112}.}
\begin{itemize}
\item \emph{\tn{5.113}, with a random root.} For $i\in[1,a_*+1]$ put $K=k+\ell$ and
$F_i(a,b)=\1\{b\in L_{-K-i}(a),\ a\lr b\text{ in }L_{-S,0}(a),\ P_a(S)\}$. It is diagonally invariant with
the equivariant offsets and vanishes unless $a$ and $b$ are open, so Lemma~\ref{lem:Q4} gives
\[
p\sum_O\mu(O)\int_0^1\sum_i\widehat\E^{O,y}[X^{-S,0}_{-K-i}(O);\ P_O(S)]\,dy=\E_\mu\E\sum_i\sum_a
F_i(a,\rho)\Delta(\rho,a).
\] If $F_i(a,v)=1$, then $a\in L_{K+i}(v)$ and $v$ is joined to $a$ in
$L_{K+i-S,K+i}(v)=L_{-(r+a_*+1-i),K+i}(v)$, with lower depth at most $r+a_*$; there is at most one such
$a$, as in~\cite{TN26}, and $\Delta(v,a)\le e^{t_0(K+i+1)}$. The quasi-transitive \tn{5.42}, uniform in
$(v,x)$, bounds the right side by $Ce^{-t_0(\alpha-1)K+C_0r}$. Every orbit has weight at least
$\mu_{\min}$, so for every vertex $v_0$, $\int\sum_i\widehat\E^{v_0,y}[X^{-S,0}_{-K-i}(v_0);\
P_{v_0}(S)]\,dy\le(p\mu_{\min})^{-1}Ce^{-t_0(\alpha-1)(k+\ell)+C_0r}$, and some offset $x_{v_0}$ attains at
most this value.
\item \emph{\tn{5.114}.} Take $v_0$ sloped, so that~\eqref{eq:591} holds for every offset. At
$(v_0,x_{v_0})$ the denominator of Proposition~\ref{prop:DT} is at least $\widehat\Pp^{v_0,x}(v_0\lr
L_{-\ell-1}(v_0),\ P_{v_0})$: a path from $v_0$ to $L_{-\ell-1}(v_0)$, stopped at its first entry, stays in
$L_{-\ell-1,\infty}(v_0)$ and witnesses $N_\ell(v_0)$, and $P_{v_0}$ implies $P_{v_0}(S)$. By~\eqref{eq:591}
this is at least $c_\xi e^{-t_0(\alpha-1+\xi)(\ell+1)}$, and the numerator, divided by
$\widehat\Pp(P_{v_0}(S))\ge(1-p)^d$, is at most $Ce^{-t_0(\alpha-1)(k+\ell)+C_0r}$. Hence, for every
$\xi>0$, $\sup_{v,x}\widehat\E^{v,x}_{p_c}[X^{-k-r,0}_{-k}(v);\ Q_{v;k,\ell+1,r+a_*}]\le C_\xi
e^{C_0r-t_0(\alpha-1)k+t_0\xi\ell}$; the $(\alpha-1)\ell$ terms cancel, as in~\cite{TN26}.
\item \emph{\tn{5.115}--\tn{5.117}.} The complement of $Q_{v;k,\ell+1,r+a_*}$ is $\{v\lr L_\ell(v)\text{ in }
L_{-k-r-a_*-2,\infty}(v)\}$. The quasi-transitive \tn{5.42} and $\alpha^s_{p_c}\ge1$ give
$\sup\widehat\Pp(Q^c)\le Ce^{C_0(k+r)-t_0\ell}$, the factor $e^{C_0a_*}$ being absorbed. \tn{5.116}--\tn{5.117}
are then as written with $\ell=\max\{2,\lceil t_0^{-1}\log N+C_1(k+r)\rceil\}$, where $C_1>C_0/t_0$ is the
constant of~\cite{TN26}; the event is now $Q_{v;k,\ell+1,r+a_*}$, and the shift $\ell\to\ell+1$ is
absorbed into constants. This proves \tn{5.112}.
\end{itemize}

\section{Correspondence with the bond argument}\label{app:table}

Tables~\ref{tab:corr1} and~\ref{tab:corr2} list each numbered statement of~\cite[Sections~2--9]{OAINU}, its
site form here, and the change. ``As stated'' means that the statement of~\cite{OAINU} is used without
change; ``verbatim'' means that its proof carries over with site bits. We use as stated only the graph,
operator and product-measure statements of~\cite{OAINU}, namely the weighted mass transport, the
invariant trace, the walk with a spectral gap, and the decision-tree covariance
bound~\cite[Lemmas~2.7, 2.8, 2.9 and~5.4]{OAINU}, and we check their hypotheses at each use. We have
checked for site percolation every step of the proofs of~\cite{OAINU} that we cite as carrying over.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.54\textwidth}@{}}
\toprule
\cite{OAINU} & Here & Change for sites\\
\midrule
Lemma 2.1 & Section~\ref{sec:conventions} & simplification to $G_s$ instead of subdivision\\
Lemma 2.2 & Lemma~\ref{lem:crit-finite} & Peierls with the closed vertex boundary; \cite[Theorem~1.1(2)]{Pei26b}\\
Lemma 2.3 & Lemma~\ref{lem:tools} & vertex bits; tree bound with $\kappa_p$\\
Lemma 2.4 & Lemma~\ref{lem:threshold-order} & verbatim\\
Proposition 2.5 & Theorem~\ref{thm:b8} & replaced: \cite[Theorem~2.9]{Hut19} is a bond theorem\\
Theorem 2.6 & Theorem~\ref{thm:unimod} & site proof, Sections~\ref{sec:goodness}--\ref{sec:critical}\\
Lemmas 2.7--2.9 & Lemmas~\ref{lem:MTP}--\ref{lem:walk} & as stated\\
Lemma 2.10 & Lemma~\ref{lem:sharpness} & site sharpness~\cite{AV08}; $T_p(x,x)=p$\\
Lemma 2.11 & Lemma~\ref{lem:russo} & closed pivotal sites; remainder $R_p$\\
Lemma 2.12 & Lemma~\ref{lem:sprinkling} & kernels $I+T_p\Adj$ and $\Adj(I+T_p\Adj)$\\
Definition 3.1 & Definition~\ref{def:good} & cut vertices in place of bridges\\
Proposition 3.2 & Proposition~\ref{prop:good} & pruning (Lemma~\ref{lem:pruning}); sequential reconstruction\\
Lemma 3.3 & Lemma~\ref{lem:marked} & root excluded; exterior $(D\setminus\Nb[W])\cup\{v\}$; $\Pp(E)\ge p_ch$\\
Lemma 3.4 & Lemma~\ref{lem:radius} & real range $\kappa\ge\kappa_0$\\
--- & Lemma~\ref{lem:pruning} & new\\
Lemma 4.1 & Lemma~\ref{lem:scales} & new bounds (d)--(e): bins and second moment at record scales\\
Definition 4.2 & Definition~\ref{def:map} & site bits; conventions (i)--(ii)\\
Proposition 4.3 & Proposition~\ref{prop:efficient} & junction costs absorbed in the iteration\\
Lemma 4.4 & Lemma~\ref{lem:initial} & visited vertices, including $x$, open; coin $p_c^{\ell+1-e}$\\
Lemma 4.5 & Lemma~\ref{lem:splicing} & junction rejection; seams are cut vertices\\
Lemma 4.6 & Lemma~\ref{lem:coding} & hanging sets; gap bound $l\le3+KM^\tau$\\
Lemma 4.7 & Lemma~\ref{lem:mean} & factor $c_0^k$\\
Lemma 4.8 & Lemma~\ref{lem:second-moment} & joint restoration at a site obstruction (the jointly restored root set can be disconnected); extra factor $4^d\nu^2$\\
Lemma 4.9 & Lemma~\ref{lem:step} & factors $c_0^{2k}$ and $c_0^{-k}$\\
\bottomrule
\end{tabular}
\caption{Sections~2--4 of~\cite{OAINU}.}\label{tab:corr1}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.54\textwidth}@{}}
\toprule
\cite{OAINU} & Here & Change for sites\\
\midrule
Lemma 5.1 & Lemma~\ref{lem:maxpot} & resampling of $\Nb[B]$; first boundary site\\
Lemma 5.2 & Lemma~\ref{lem:mappot} & deleted domain $V\setminus\Nb[A]$\\
Proposition 5.3 & Proposition~\ref{prop:moments} & factor $d$ in the upper bound\\
Lemma 5.4 & --- & as stated\\
Proposition 5.5 & Proposition~\ref{prop:susceptibility} & revealment $(d+2)C_an^{-a}$\\
Lemma 6.1 & Lemma~\ref{lem:contacts} & score difference $-p\,k_s(A,C_v)$\\
Proposition 6.2 & Proposition~\ref{prop:trace} & remainder at most $Ca_3$; $a_3\ge p^3$\\
Definition 7.1 & Definition~\ref{def:templates} & greedy shortcut; vertex blockers\\
--- & Lemma~\ref{lem:isolation} & new\\
Lemma 7.2 & Lemma~\ref{lem:basic} & monotonicity through Lemma~\ref{lem:isolation}\\
Lemma 7.3 & Lemma~\ref{lem:calibration} & $D_w=V\setminus(I_w\cup B_w)$\\
Proposition 7.4 & Proposition~\ref{prop:norm} & verbatim after calibration\\
Proposition 7.5 & Proposition~\ref{prop:decrease} & factor $e^{-2tc_k}$\\
Lemma 7.6 & Lemma~\ref{lem:deletion} & visits of $\Nb[A']$; constant $C_{\mathrm{del}}$\\
Lemma 7.7 & Lemma~\ref{lem:correlation} & $C'=C_{\mathrm{del}}c_{\mathrm{nb}}\kappa_p$\\
Lemma 7.8 & Lemma~\ref{lem:legs} & new template class of weight $2c_k$\\
Lemma 7.9 & Lemma~\ref{lem:endpoint} & factor $e^{-t(l+1)c_k}$\\
Lemma 8.1 & Lemma~\ref{lem:escapes} & site avoidance; factors $d+1$\\
Lemma 8.2 & Lemma~\ref{lem:smoothing} & $T_0(b,b)=p$\\
Claim 9.1 & Appendix~\ref{app:conclusion}, step (3) & $c_f=e^{-(L_f+1)}p_0^{L_f}$\\
Lemma 9.2 & Lemma~\ref{lem:passage} & verbatim\\
Proposition 9.3 & Proposition~\ref{prop:coupled} & vertex labels; at most $d$ clusters joined per site\\
\bottomrule
\end{tabular}
\caption{Sections~5--9 of~\cite{OAINU}.}\label{tab:corr2}
\end{table}

\end{document}